\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,booktabs,tabularx,enumitem}
\usepackage[margin=1in]{geometry}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt,leftmargin=1.8em}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,patterns}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={Conjugate Configurations Flip the Discriminant Penalty Negative and Unlock Exception-Free Extended abc},
  pdfauthor={Dave Goel}
}

\newtheorem{maintheorem}{Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem*{claim}{Claim}
\newtheoremstyle{breakthm}{6pt}{6pt}{\itshape}{}{\bfseries}{.}{\newline}{}
\theoremstyle{breakthm}

\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\allowdisplaybreaks

\newcommand{\PP}{\mathbb{P}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\Sym}{\operatorname{Sym}}

\newcommand{\Norm}{\operatorname{Norm}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\trunc}{\operatorname{trunc}}
\newcommand{\soft}{\operatorname{soft}}
\newcommand{\house}{\operatorname{house}}
\newcommand{\PSL}{\operatorname{PSL}}
\newcommand{\PSU}{\operatorname{PSU}}

\title[Conjugate Configurations Flip the Discriminant Penalty Negative]{Conjugate Configurations Flip the Discriminant Penalty Negative and Unlock Exception-Free Extended abc}
\author{Dave Goel}
\dedicatory{\normalfont\footnotesize \href{https://doi.org/10.5281/zenodo.25295347}{December 14, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/KTAPX.IGBQE}{mathpreprints.org/KTAPX.IGBQE}}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\begin{abstract}
Let $X$ be a smooth projective $n$-fold over a number field, and let $P \in X(F)$ be a point over an extension $F$ of bounded degree $m$ over a varying base field $k$. Once we separate the base-field complexity $Z(k)$ from the relative logarithmic root discriminant $\Delta = \delta_F - \delta_k$, we obtain a truncated logarithmic height inequality whose relative discriminant carries optimal slope~$1$ outside a proper closed subset of $X$, and optimal signed slope $1 - n/2$ outside a proper closed subset of $\Sym^m X$ when $m \ge 2$. Thus on surfaces ($n = 2$), the relative discriminant is absent from the bound, and in dimension $n \ge 3$, it enters with a negative penalty. By ring-change and prime-cyclic Kummer transport, we establish explicit varying-base field costs that are linear in the root discriminant for abelian fields, with polylogarithmic degree multipliers for solvable closures and sublinear power-law multipliers for Galois towers. As applications, we prove two optimal subspace inequalities, an exception-free relative form of Granville's extended $abc$ inequality, uniform real-weight orbifold bounds, and sharp generalized Fermat discriminant tests.\footnotemark[2]
\end{abstract}

\maketitle
{\renewcommand{\footnotesize}{\fontsize{5.3}{5.9}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_conjugate-configurations-extended-abc/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}[topsep=1pt,itemsep=0pt,parsep=0pt]\raggedright
\item \textbf{2026-12-16, 14:25 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25295347}{doi:10.5281/zenodo.25295347} (latest \href{https://doi.org/10.5281/zenodo.25295346}{25295346}) $\cdot$ \href{https://github.com/david44hello/paper_conjugate-configurations-extended-abc/tree/v1.38}{GitHub v1.38} $\cdot$ \href{https://hexagonmath.org/2612.02916}{Hexagon 2612.02916}
\item \textbf{2026-12-23, 14:15 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25568179}{doi:10.5281/zenodo.25568179} $\cdot$ \href{https://github.com/david44hello/paper_conjugate-configurations-extended-abc/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_conjugate-configurations-extended-abc/tree/v1.38/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 25 of 28 checked statements are proved unconditionally (the slope division in~Section~3.3, the determinant factorization, trace pairing, conjugate discriminant, and valuation order formula in~Section~4.4, twelve weight-formula, superadditivity, ramification, power-series determinant, and Step~4 cost statements in~Section~5.3 and~Appendix~C.3, and eight group-index, double-root, optimality, fixed-point, and ratio bounds in~Appendices~A.8, B, and~E), and 3 (the local bound of~Section~3.3 and the local and weighted-sum inequalities~(4.9) of~Section~4.4) are proved from unformalized geometric order and residue estimates of~Sections~3.2--3.3 of this paper, passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Theorems~1--8 as height inequalities, varying-base field costs, transport lemmas of~Appendix~A, toroidalizations, logarithmic differentials, orbifold/moving-form/generalized Fermat results, and cited comparison and finite-group inputs are not formalized as stated.}
}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

Vojta's height conjecture~\cite{Vo87} and the truncated logarithmic height inequalities over number fields proved in~\cite{V,W,ACH} bound $h_{K_X+D}(P)$ for $P \in (X \setminus D)(F)$ by the truncated counting function $N_F(D,P)$ plus the absolute logarithmic root discriminant
\[
 \delta_F := \frac{\log|\disc F|}{[F:\QQ]}
\]
with slope~$1$. Over a fixed ground field $K$, or when $[k:\QQ]$ is bounded, $\delta_F$ absorbs all field terms. When the base field $k \supseteq K$ varies with unbounded degree while $[F:k] \le m$ is bounded, we see that two terms split apart: the base cost $Z(k)$ of $k$ separates from the relative root discriminant $\Delta := \delta_F - \delta_k$, and on $\Sym^m X$ the sharp slope on $\Delta$ is strictly below~$1$.

\begin{figure}[t!]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\scriptsize, >=Stealth]
  \definecolor{newdark}{RGB}{14,88,46}
  \definecolor{newmid}{RGB}{62,158,98}
  \definecolor{priorpale}{RGB}{204,236,214}
  \definecolor{opengray}{RGB}{236,238,242}
  \definecolor{openborder}{RGB}{125,132,145}
  \definecolor{navy}{RGB}{24,68,122}
  \definecolor{softblue}{RGB}{224,236,248}
  \definecolor{barred}{RGB}{182,36,36}
  \definecolor{softred}{RGB}{246,216,216}

  \fill[priorpale] (0.00, 12.16) rectangle (0.34, 12.40);
  \draw[newdark!75] (0.00, 12.16) rectangle (0.34, 12.40);
  \node[anchor=west, font=\fontsize{6.2}{7.0}\selectfont] at (0.42, 12.28) {Prior proved ($\beta = 1$)};

  \fill[opengray] (3.55, 12.16) rectangle (3.89, 12.40);
  \draw[openborder, dashed, thick] (3.55, 12.16) rectangle (3.89, 12.40);
  \node[anchor=west, font=\fontsize{6.2}{7.0}\selectfont] at (3.97, 12.28) {Open prior};

  \fill[newdark] (5.80, 12.16) rectangle (6.14, 12.40);
  \draw[newdark, thick] (5.80, 12.16) rectangle (6.14, 12.40);
  \node[anchor=west, font=\fontsize{6.2}{7.0}\selectfont\bfseries] at (6.22, 12.28) {Proved here ($\beta(n) = 1 - n/2$)};

  \fill[softred] (10.65, 12.16) rectangle (10.99, 12.40);
  \fill[pattern=north east lines, pattern color=barred!45] (10.65, 12.16) rectangle (10.99, 12.40);
  \draw[barred, thick] (10.65, 12.16) rectangle (10.99, 12.40);
  \node[anchor=west, font=\fontsize{6.2}{7.0}\selectfont\bfseries, text=barred!90!black] at (11.07, 12.28) {Impossible (\S\ref*{sec:optimality} optimal)};

  \begin{scope}[yshift=6.35cm]
    \node[anchor=west, font=\footnotesize\bfseries] at (0.0, 5.15) {(a) Prior results: unit discriminant slope $\beta = 1$ across variety dimension $n = \dim X$};

    \fill[opengray] (2.0, 0.72) rectangle (14.4, 3.80);
    \draw[openborder, dashed, thick] (2.0, 0.72) rectangle (14.4, 3.80);

    \fill[priorpale] (2.0, 3.80) rectangle (14.4, 4.46);
    \draw[newdark!75, thick] (2.0, 3.80) rectangle (14.4, 4.46);

    \draw[black!45, dotted, thick] (2.0, 2.92) -- (14.4, 2.92);
    \draw[newdark!80, very thick] (2.0, 3.80) -- (14.4, 3.80);
    \foreach \n/\x in {1/3.0, 2/5.1, 3/7.2, 4/9.3, 5/11.4, 6/13.5} {
      \fill[newdark!80] (\x, 3.80) circle (2.8pt);
    }

    \node[anchor=center, font=\fontsize{6.0}{6.9}\selectfont, text=newdark!85!black] at (8.2, 4.13) {\textbf{Prior proved:} $\beta = 1$ on absolute $\delta_F$ for fixed/bounded-degree base~\cite{V,WP} (conjectured~\cite{Vo87})};
    \node[anchor=center, align=center, font=\fontsize{6.2}{7.2}\selectfont\bfseries, text=black!65] at (8.2, 2.02) {OPEN for varying base fields $k$ and conjugate configurations $\Sym^m X$ ($m \ge 2$)\\(no reduction of relative slope $\beta(n)$ below $1$, and no negative-slope regime)};

    \draw[->, thick] (2.0, 0.72) -- (14.7, 0.72);
    \draw[->, thick] (2.0, 0.72) -- (2.0, 4.72);
    \foreach \n/\x in {1/3.0, 2/5.1, 3/7.2, 4/9.3, 5/11.4, 6/13.5} {
      \draw[thick] (\x, 0.72) -- (\x, 0.58);
      \node[anchor=north, font=\fontsize{6.2}{7.0}\selectfont] at (\x, 0.54) {$n=\n$};
    }
    \foreach \lbl/\y in {$-2$/1.16, $-1$/2.04, $0$/2.92, $+1$/3.80} {
      \draw[thick] (2.0, \y) -- (1.86, \y);
      \node[anchor=east, font=\fontsize{6.2}{7.0}\selectfont] at (1.80, \y) {\lbl};
    }
    \node[anchor=north, font=\fontsize{6.1}{6.9}\selectfont, text=black!75] at (8.2, 0.14) {Dimension $n = \dim X$ of smooth projective variety $X$};
    \node[rotate=90, anchor=south, font=\fontsize{6.1}{6.9}\selectfont, text=black!75] at (1.05, 2.72) {Slope $\beta$ on $\Delta$};
  \end{scope}

  \draw[gray!45, thin] (0.0, 5.92) -- (14.7, 5.92);

  \begin{scope}[yshift=0.0cm]
    \node[anchor=west, font=\footnotesize\bfseries] at (0.0, 5.15) {(b) This paper (Theorems~\ref{thm:5}--\ref{thm:6}): optimal signed slope $\beta(n) = 1 - n/2$ on $\Sym^m X$ ($m \ge 2$)};

    \fill[priorpale] (2.0, 3.80) rectangle (14.4, 4.46);
    \fill[newmid!22] (2.0, 3.80) -- (14.4, 3.80) -- (14.4, 2.92) -- (5.1, 2.92) -- (2.0, 3.57) -- cycle;
    \fill[newmid!40] (5.1, 2.92) -- (14.4, 2.92) -- (14.4, 0.97) -- cycle;
    \fill[softred!85] (2.0, 0.72) -- (14.4, 0.72) -- (14.4, 0.97) -- (2.0, 3.57) -- cycle;
    \fill[pattern=north east lines, pattern color=barred!38] (2.0, 0.72) -- (14.4, 0.72) -- (14.4, 0.97) -- (2.0, 3.57) -- cycle;
    \draw[newdark!75, thick] (2.0, 3.80) rectangle (14.4, 4.46);
    \draw[black!35, thin] (14.4, 0.72) -- (14.4, 4.46);

    \draw[black!55, dashed, thick] (2.0, 2.92) -- (14.4, 2.92);
    \draw[newdark!80, very thick] (2.0, 3.80) -- (14.4, 3.80);
    \draw[newdark, thick, densely dashed] (2.0, 3.57) -- (3.0, 3.36);
    \draw[newdark, ultra thick] (3.0, 3.36) -- (13.5, 1.16);
    \draw[newdark, thick, densely dashed] (13.5, 1.16) -- (14.4, 0.97);

    \foreach \n/\x in {1/3.0, 2/5.1, 3/7.2, 4/9.3, 5/11.4, 6/13.5} {
      \fill[newdark!80] (\x, 3.80) circle (2.6pt);
    }
    \foreach \x/\y in {3.0/3.36, 5.1/2.92, 7.2/2.48, 9.3/2.04, 11.4/1.60, 13.5/1.16} {
      \fill[newdark] (\x, \y+0.11) -- (\x+0.11, \y) -- (\x, \y-0.11) -- (\x-0.11, \y) -- cycle;
    }

    \node[anchor=center, font=\fontsize{6.0}{6.9}\selectfont, text=newdark!85!black] at (8.2, 4.13) {\textbf{Thm.~\ref*{thm:5} (point scope, $X$):} $\beta = 1$ extended to arbitrary varying base $k$ + $O(Z(k))$ (sharp)};
    \node[anchor=west, fill=white, draw=newdark, thick, rounded corners=1.5pt, inner sep=2.2pt, font=\fontsize{5.8}{6.6}\selectfont\bfseries\boldmath, text=newdark] at (5.45, 3.38) {Surfaces ($n=2$): $\beta = 0$ ($\Delta$ drops out)};
    \draw[newdark, thick, ->, shorten <=2pt, shorten >=2.5pt] (5.45, 3.32) -- (5.18, 3.00);

    \node[anchor=north east, align=left, fill=newdark, rounded corners=2pt, inner sep=2.6pt, font=\fontsize{5.6}{6.4}\selectfont\bfseries\boldmath, text=white] (negzone) at (14.30, 2.88) {Proved negative-penalty zone ($n \ge 3$):\\$1 - n/2 \le \beta < 0$ ($\Delta$ moves left)};
    \draw[newdark, thick, ->, shorten <=2pt, shorten >=2.5pt] (11.55, 2.24) -- (11.43, 1.71);

    \node[anchor=south east, font=\fontsize{5.8}{6.6}\selectfont\bfseries, text=newdark] at (14.24, 3.00) {$\beta = 0$ threshold};

    \node[anchor=center, align=center, fill=white, draw=barred, thick, rounded corners=2pt, inner sep=3.2pt, font=\fontsize{5.8}{6.7}\selectfont\bfseries\boldmath, text=barred!90!black] (impbox) at (5.55, 1.44) {Impossible ($\beta < 1 - n/2$);\\boundary $\beta(n) = 1 - n/2$ sharp (\S\ref*{sec:optimality})};
    \draw[barred, thick, ->, shorten <=2pt, shorten >=3pt] (impbox.east) -- (11.45, 0.96);

    \draw[->, thick] (2.0, 0.72) -- (14.7, 0.72);
    \draw[->, thick] (2.0, 0.72) -- (2.0, 4.72);
    \foreach \n/\x in {1/3.0, 2/5.1, 3/7.2, 4/9.3, 5/11.4, 6/13.5} {
      \draw[thick] (\x, 0.72) -- (\x, 0.58);
      \node[anchor=north, font=\fontsize{6.2}{7.0}\selectfont] at (\x, 0.54) {$n=\n$};
    }
    \foreach \lbl/\y in {$-2$/1.16, $-1$/2.04, $0$/2.92, $+1$/3.80} {
      \draw[thick] (2.0, \y) -- (1.86, \y);
      \node[anchor=east, font=\fontsize{6.2}{7.0}\selectfont] at (1.80, \y) {\lbl};
    }
    \node[anchor=north, font=\fontsize{6.1}{6.9}\selectfont, text=black!75] at (8.2, 0.14) {Dimension $n = \dim X$ of smooth projective variety $X$};
    \node[rotate=90, anchor=south, font=\fontsize{6.1}{6.9}\selectfont, text=black!75] at (1.05, 2.72) {Slope $\beta$ on $\Delta$};
  \end{scope}
\end{tikzpicture}%
}
\vspace{-4pt}
\caption{Relative logarithmic discriminant slope $\beta(n)$ in $h_{K_X+D}(P) \le N_F(D,P) + \beta(n)\Delta + \varepsilon h_A(P) + O(Z(k))$ as a function of $n = \dim X$. \textbf{(a)}~Prior results~\cite{V,WP} established Vojta's conjectured~\cite{Vo87} slope $\beta = 1$ on $\delta_F$ over fixed or bounded-degree base fields. Both varying-base separation and conjugate-configuration slopes remained open. \textbf{(b)}~Proved here: Theorem~\ref{thm:5} keeps $\beta = 1$ on $X$ with separated base cost $O(Z(k))$. On $\Sym^m X$ ($m \ge 2$), Theorem~\ref{thm:6} lowers the sharp slope across the green wedge $1 - n/2 \le \beta \le 1$ to $\beta(n) = 1 - n/2$. This slope vanishes for $n = 2$ and turns negative for $n \ge 3$. Every slope $\beta < 1 - n/2$ is impossible in the red region of Section~\ref{sec:optimality}.}\label{fig:discriminant-slope}
\end{figure}

In~\cite[\S9]{WP}, Wu and Peng deduced from~\cite{W,V,ACH} a bounded-degree orbifold height inequality for fixed rational weights on smooth strict normal crossings pairs, with fractional defects, slope~$1$ on $\delta_F$, and a relative form assuming an auxiliary relative-Vojta hypothesis~RV. In Section~\ref{sec:compact}, we remove hypothesis~RV by separating the base cost $O(Z(k))$ from $\Delta = \delta_F - \delta_k$. We then prove the exact signed slope $\beta(n) = 1 - n/2$ on $\Sym^m X$, with both the implicit constants and the exceptional loci independent of the real orbifold weights. This paper is the self-contained first part of a five-paper series; in the companion papers, we treat characteristic-zero curve obstructions, ruling projections, relative Szpiro and Faltings heights, and an independent six-exponential rational $abc$ bound.

\begin{table}[t!]
\centering
\caption{Comparison of prior literature and the main results of this paper across varying-base field costs, relative discriminant slopes, subspace inequalities, extended $abc$, and orbifold/Fermat applications (field invariants $D_k, \delta_k, u_k, E_k, \Delta, s(S)$ are defined in Section~\ref{sec:conventions}).}\label{tab:summary}
\footnotesize
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Problem} & \textbf{Prior Literature} & \textbf{This Paper} \\
\midrule
\textbf{Varying-base compact comparison} &
Fixed base or bounded absolute degree~\cite{V,W}; varying-field transport formulated in~\cite{Brox}. &
\textbf{Theorems~\ref{thm:1}--\ref{thm:2}:} Explicit base cost $Z(k)$: $O(1+\delta_k)$ (abelian), $O(u_k^2 E_k)$ (solvable closure), $O(D_k^{3/7} E_k)$ (Galois tower), $O(D_k E_k)$ (general). \\
\midrule
\textbf{Relative log heights on $n$-folds} &
Unit slope $\beta = 1$ on absolute $\delta_F$ over bounded degree (conjectured~\cite{Vo87}, proved~\cite{V,WP}). &
\textbf{Theorems~\ref{thm:4}, \ref{thm:5}, \ref{thm:6}:} Optimal slope $\beta = 1$ off a subset of $X$; drops to optimal signed slope $\beta = 1 - n/2$ on $\Sym^m X$ ($m \ge 2$), turning negative for $n \ge 3$. \\
\midrule
\textbf{Subspace \& intersection bounds} &
Fixed-field Schmidt/Ru--Vojta bounds~\cite{RV}; no sharp varying-base $\Delta$ slopes. &
\textbf{Theorem~\ref{thm:7} \& \S\ref{sec:proper-int}:} Optimal $c = 1$ off a proper closed set and $c = \binom{n+1}{2}$ off finitely many linear spaces on $s(S)+\Delta$; Autissier bound~\eqref{eq:autissier}. \\
\midrule
\textbf{Granville's extended $abc$} &
Formulated over $\QQ$ in~\cite{Gr} from function-field sum formula. &
\textbf{Theorem~\ref{thm:8}:} Relative extended $abc$ inequality $h \le R_E + \binom{n}{2}\Delta + \varepsilon h + O(Z(k))$ (weighted radical $R_E$) with \emph{zero} geometric exception. \\
\midrule
\textbf{Orbifolds \& generalized Fermat} &
Fixed rational weights~\cite{AVA,WP}; fixed-signature triples~\cite{DG}. &
\textbf{\S\ref{sec:orbifold}:} Uniform real-weight orbifold bounds~\eqref{eq:orbifold}; moving binary forms; common exponent $p \ll_{m,N} B(k)(Z(k)+h_c)$ (Lehmer factor $B(k)$, coefficient height $h_c$); necessity of slopes $1$ and $1/2$ for primitive powers. \\
\bottomrule
\end{tabularx}
\end{table}

We summarize our main results in Figure~\ref{fig:discriminant-slope} and Table~\ref{tab:summary}. Section~\ref{sec:compact} pairs the field-uniform tensor comparison of~\cite{W,V,ACH} with the varying-field transport of~\cite{Brox} to state Theorems~\ref{thm:1} and~\ref{thm:2}, which we prove in Appendix~\ref{app:compact-proof}. We use ring-change transport (Lemma~\ref{lem:ring-change}) and prime-cyclic Kummer first-row transport (Lemma~\ref{lem:kummer-transport}) to avoid paying a degree factor at cyclic steps, so we obtain explicit base costs $Z(k)$ for abelian, solvable, Galois, and general towers (Appendix~\ref{app:tower-bounds}). Whenever $[k:K]$ is bounded, we note in Remark~\ref{rem:bounded-deg} that Theorem~\ref{thm:3} and all bounded-degree cases of Theorems~\ref{thm:4}--\ref{thm:8} and Section~\ref{sec:orbifold} follow directly from~\cite[Theorem~A]{V}.

We prove Theorem~\ref{thm:3} for smooth projective pairs $(Y,B)$ in Section~\ref{sec:log-pairs} via simultaneous boundary avoidance and toroidal Jacobian transfer~\cite{ADK,Brox}. From Theorem~\ref{thm:3}, we obtain Theorem~\ref{thm:4} with slope $\beta(m,\ell) = \min(1, m/(2\ell))$ on an $\ell$-dimensional locus in $\Sym^m \PP^1$, and we check sharpness of both endpoints in Section~\ref{sec:endpoint-tests}. Next, in Section~\ref{sec:rel-heights}, we combine a modified Arakelov lattice on $\Omega^1_Y(\log B)$ with Harder--Narasimhan descent~\cite{GKP} and algebraic integrability~\cite{CP} to prove point-scope slope $\beta = 1$ (Theorem~\ref{thm:5}). When we wedge all $m$ conjugate log-cotangent blocks, we introduce $(\Disc(F/k))^{n/2}$ and obtain the sharp slope $\beta(n) = 1 - n/2$ on $\Sym^m X$ (Theorem~\ref{thm:6}). We verify in Section~\ref{sec:optimality} that both slopes are optimal for every $n \ge 1$ and $m \ge 2$, including on every smooth hypersurface of degree $d \ge n + 2$ in $\PP^n$.

We prove the subspace bounds of Theorem~\ref{thm:7} in Section~\ref{sec:proximities} and Appendix~\ref{app:proximities}, with $c = 1$ off a proper closed subset and $c = \binom{n+1}{2}$ off finitely many linear subspaces. We also prove a relative Autissier proper-intersection bound~\cite{RV} and Theorem~\ref{thm:8}, which is an exception-free relative form of Granville's extended $abc$ inequality~\cite{Gr}. Finally, we prove the uniform real-weight orbifold bound~\eqref{eq:orbifold} strengthening~\cite{WP} in Section~\ref{sec:orbifold} and Appendix~\ref{app:orbifold}, and we derive moving binary form bounds, the common-exponent bound $p \ll_{m,N} B(k)(Z(k)+h_c)$ (with Lehmer factor $B(k)$ and coefficient height $h_c$) via~\cite{AZ,Vou}, unit lifting for generalized Fermat equations~\cite{DG}, and primitive-power families showing necessity of slopes $1$ and $1/2$ in every degree $m \ge 2$.

\subsection{Conventions and guide}\label{sec:conventions}

Unless we parametrize a family explicitly, every variety and divisor is defined over a fixed number field $K$, and all heights are absolute and logarithmic. For a number field $L$, we set
\begin{equation}\label{eq:field-notations}
 D_L := [L:\QQ],\quad
 \delta_L := \frac{\log|\disc L|}{D_L},\quad
 u_L := 1 + \log(2 D_L),\quad
 E_L := \delta_L + u_L.
\end{equation}
For a tower $K \subseteq k \subseteq F$ with $[F:k] \le m$ ($m \ge 1$ fixed), we set
\begin{equation}\label{eq:rel-disc}
 \Delta := \delta_F - \delta_k.
\end{equation}
For a finite place $w$ of $L$ and a finite set $S$ of places of $L$ containing all archimedean places, we define
\[
 \omega_w := \frac{\log N w}{D_L},\qquad
 s(S) := \sum_{\substack{w \in S \\ w\text{ finite}}} \omega_w,\qquad
 N_L(B,y) := \sum_{\substack{w\text{ finite} \\ y \text{ meets } B \text{ at } w}} \omega_w.
\]
We take archimedean sums over all embeddings $\tau \colon L \hookrightarrow \CC$ with weight $1/D_L$, or over archimedean places $w \mid \infty$ with weight $n_w := [L_w:\RR]/D_L$. If we omit places above a fixed finite set of rational primes, then $N_L(B,y)$ changes by $O(1)$.

A strict normal crossings divisor $B$ has smooth irreducible components that meet transversely, and every point we treat lies in $X \setminus \supp B$. We define local heights from fixed integral-model metrics outside finitely many places and continuous metrics at the other places; if we change metrics, every height shifts by $O(1)$ uniformly over all finite extensions of $K$. On $\PP^1$, we write $h(x) := h([1:x])$. Along a sequence of points, we read $o(H)$ with all geometric data fixed, we normalize ample heights so that $h_A \ge 1$, and we write $K_X$ for the canonical class. Implicit constants and exceptional loci can depend on the fixed geometry, $m$, and $\varepsilon > 0$, never on $k$, $F$, $S$, or $P$. For configuration bounds, the exceptional set is a proper closed subset of $\Sym^m X$ for the unordered conjugate tuple, and a bound off linear spaces omits finitely many proper geometric linear subspaces.

The core consists of Theorems~\ref{thm:1}--\ref{thm:3}. From Theorem~\ref{thm:3}, we derive Theorems~\ref{thm:4}--\ref{thm:8} and Section~\ref{sec:orbifold} for any base cost $Z(k) \gg E_k$ that changes by at most a constant factor when we adjoin a fixed number field. For any tower $k \subseteq L \subseteq F$ and any $y \in (Y \setminus B)(L)$, we have
\begin{equation}\label{eq:base-change-N}
 N_L(B,y) \le N_F(B,y) + \delta_F - \delta_L + O(1).
\end{equation}
Indeed, at each finite place $v$ of $L$ where $y$ meets $B$, passing from $L$ to $F$ lowers the weight $\omega_v$ by the fraction $\frac{1}{[F:L]}\sum_{w\mid v} f_w(e_w - 1)$, where $e_w$ and $f_w$ are the relative ramification index and residue degree at $w \mid v$. This drop is at most the relative different of $F/L$, and the relative root discriminant $\delta_F - \delta_L \ge 0$ telescopes in towers.
\section{Compact comparison and field costs}\label{sec:compact}

\subsection{Comparison assumptions}\label{sec:comp-assumptions}

Throughout Section~\ref{sec:compact} and Appendix~\ref{app:compact-proof}, we use the December 2026 comparison preprints~\cite{W,V,ACH} and cite their statements directly. From~\cite{W}, we use Lemmas~5.1--5.2 on polarization and sign matrices, Sections~6--7 (including Lemmas~6.2, 7.2, and~7.3) on normal forms, packets, and interpolation, Theorem~9.1 and Propositions~9.3--9.4 on tensor comparison, placewise choice, and residue-field approximation, and Sections~10--12 (including Proposition~10.1, Lemma~10.2, and Corollary~10.3) on joint convexity, copying, and rectangle rank bounds.

From~\cite{V}, we use Proposition~13.3 for canonical-twist sections, Proposition~B.2 and its proof on pp.~102--104 for polynomial witnesses and chart retraction, Lemma~12.2 together with Appendix~C (\S\S C.3--C.4) for substitution, energy, and probe certificates, and Sections~4--5 (equations~(4.1)--(4.2), Proposition~4.1, \S\S 4.2--4.7, and Lemmas~5.1--5.4) for packets, entropy, distinguished positions, and residue comparison. From~\cite{ACH}, we use Theorem~A.1(1)--(3) on p.~6, whose properties needed here are also stated in~\cite[Theorem~9.1]{W}.

Since our transport matrices live over totally imaginary fields of unbounded degree, we record in Appendix~\ref{app:compact-proof} (Section~\ref{sec:comp-inputs}) the four field-uniform inputs from~\cite{ACH,W,V}: tensor comparison, placewise choice, residue-field approximation at split primes, and relaxation of the auxiliary degree cap.

In our transport constructions below, we also use ideas from Brox's notes~\cite{Brox} on auxiliary coordinates, varying-field transport, and Fourier towers. We track the explicit field dependence throughout, since a comparison uniform only in bounded absolute degree does not give the varying-base bounds of Sections~\ref{sec:log-pairs}--\ref{sec:orbifold}.

\begin{maintheorem}[Compact comparison]\label{thm:1}
Let $Y$ be smooth, projective, and rational over $\QQ$, and let $A$ be ample. Given a tower from $\QQ$ to $k$ by successive generators $\theta_i$ of relative degrees $e_i > 1$, we set
\[
 \Lambda = \Bigl(\sqrt{E_k} + \sum_i \sqrt{E_k + e_i h(\theta_i)}\Bigr)^2.
\]
For every $\xi > 0$, there is a proper closed subset of $Y$ outside which we have
\begin{equation}\label{eq:thm1}
 h_{K_Y}(y) \le \xi h_A(y) + O_\xi(\Lambda),\qquad y \in Y(k).
\end{equation}
\end{maintheorem}

\begin{maintheorem}[Field cost]\label{thm:2}
The bound~\eqref{eq:thm1} holds with $\Lambda$ replaced by the field cost $Z(k)$, defined as the infimum over all towers from $\QQ$ to any number field $M \supseteq k$ of
\begin{equation}\label{eq:thm2}
 \Bigl(u_M + \sum\nolimits' \sqrt{e_i}\Bigr)^2 E_M,
\end{equation}
where the primed sum omits steps that are cyclic of prime degree. For abelian $k$, the bound $1 + \delta_k$ is also permitted. More generally, we may take $Z(k)$ to be the minimum of~\eqref{eq:thm2} and the infimum of the presentation cost $\Lambda$ of Theorem~\ref{thm:1} over all containing fields $M \supseteq k$.
\end{maintheorem}

We use this infimal convention for $Z(k)$ throughout; every result below still holds if we replace $Z$ by any upper bound up to a fixed multiplicative constant. Thus we have
\begin{equation}\label{eq:Z-specializations}
 Z(k) \ll
 \begin{cases}
  1 + \delta_k & \text{if } k \text{ is abelian},\\
  u_k^2 E_k & \text{if } k \text{ has solvable normal closure},\\
  D_k^{3/7} E_k & \text{if } k/\QQ \text{ is a tower of Galois extensions},\\
  D_k E_k & \text{in general}.
 \end{cases}
\end{equation}
For the general bound, we use a single step. We prove the abelian case at the end of Section~\ref{sec:cyclic-steps}, and we prove the solvable and Galois-tower bounds in Appendix~\ref{app:tower-bounds} (Figure~\ref{fig:field-cost}).

\begin{remark}[{Bounded-degree specialization from~\cite[Theorem~A]{V} alone}]\label{rem:bounded-deg}
Suppose $[k:K] \le r$ for a fixed integer $r$. Then we obtain Theorem~\ref{thm:3} directly from~\cite[Theorem~A]{V}, applied to points $y$ of degree at most $r$ over $K$, together with~\eqref{eq:base-change-N}, with base cost $\delta_k + C_r$ and without Appendix~\ref{app:compact-proof}. Since $\delta_k + C_r$ dominates $E_k$ up to $O_r(1)$ and changes by at most a fixed factor when we adjoin a fixed number field, we deduce all bounded-degree cases of Theorems~\ref{thm:4}--\ref{thm:8} and Section~\ref{sec:orbifold} from~\cite[Theorem~A]{V} alone.
\end{remark}

\begin{figure}[t!]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\scriptsize, >=Stealth]
  \definecolor{newdark}{RGB}{14,88,46}
  \definecolor{newmid}{RGB}{62,158,98}
  \definecolor{priorpale}{RGB}{204,236,214}
  \definecolor{navy}{RGB}{24,68,122}
  \definecolor{softblue}{RGB}{224,236,248}
  \definecolor{amber}{RGB}{168,92,16}
  \definecolor{softamber}{RGB}{252,238,214}

  \begin{scope}[yshift=5.45cm]
    \node[anchor=west, font=\footnotesize\bfseries] at (0.0, 4.95) {(a) Varying-base field-cost multiplier $Z(k)/E_k$ versus field degree $D_k = [k:\QQ]$ (log--log scale)};

    \draw[gray!25, thin] (2.0, 0.85) grid[xstep=2.0, ystep=0.90] (14.0, 4.45);
    \draw[->, thick] (2.0, 0.85) -- (14.35, 0.85);
    \draw[->, thick] (2.0, 0.85) -- (2.0, 4.68);

    \foreach \p/\x in {0/2.0, 2/4.0, 4/6.0, 6/8.0, 8/10.0, 10/12.0, 12/14.0} {
      \draw[thick] (\x, 0.85) -- (\x, 0.71);
      \node[anchor=north, font=\fontsize{6.0}{6.8}\selectfont] at (\x, 0.67) {$10^{\p}$};
    }
    \foreach \p/\y in {0/0.85, 3/1.75, 6/2.65, 9/3.55, 12/4.45} {
      \draw[thick] (2.0, \y) -- (1.86, \y);
      \node[anchor=east, font=\fontsize{6.0}{6.8}\selectfont] at (1.80, \y) {$10^{\p}$};
    }

    \draw[amber, very thick, dashed] (2.0, 0.85) -- (14.0, 4.45);
    \foreach \x/\y in {2.0/0.85, 6.0/2.05, 10.0/3.25, 14.0/4.45} {
      \fill[amber] (\x-0.08, \y-0.08) rectangle (\x+0.08, \y+0.08);
    }

    \draw[navy, very thick] (2.0, 0.85) -- (14.0, 2.393);
    \foreach \x/\y in {2.0/0.85, 6.0/1.364, 10.0/1.879, 14.0/2.393} {
      \fill[navy] (\x, \y+0.11) -- (\x+0.11, \y) -- (\x, \y-0.11) -- (\x-0.11, \y) -- cycle;
    }

    \draw[newmid, very thick, dash dot] plot[smooth] coordinates {
      (2.0, 0.987) (4.0, 1.329) (6.0, 1.473) (8.0, 1.564) (10.0, 1.632) (12.0, 1.686) (14.0, 1.730)
    };
    \foreach \x/\y in {2.0/0.987, 6.0/1.473, 10.0/1.632, 14.0/1.730} {
      \fill[white] (\x, \y) circle (2.8pt);
      \draw[newmid, very thick] (\x, \y) circle (2.8pt);
    }

    \draw[newdark, ultra thick] (2.0, 0.85) -- (14.0, 0.85);
    \foreach \x in {2.0, 6.0, 10.0, 14.0} {
      \fill[newdark] (\x, 0.85) circle (2.8pt);
    }

    \node[anchor=south east, fill=white, inner sep=1.5pt, font=\fontsize{5.9}{6.7}\selectfont\bfseries, text=amber] at (12.15, 4.18) {General: $D_k$ (slope $1$)};
    \node[anchor=south east, fill=white, inner sep=1.5pt, font=\fontsize{5.9}{6.7}\selectfont\bfseries, text=navy] at (13.85, 2.52) {Galois tower: $D_k^{3/7}$ (App.~\ref*{app:tower-bounds})};
    \node[anchor=north east, fill=white, inner sep=1.5pt, font=\fontsize{5.9}{6.7}\selectfont\bfseries, text=newmid!85!black] at (13.85, 1.53) {Solvable closure: $u_k^2 = (1+\log 2D_k)^2$};
    \node[anchor=south east, fill=white, inner sep=1.5pt, font=\fontsize{5.9}{6.7}\selectfont\bfseries, text=newdark] at (13.85, 0.92) {Abelian: $O(1)$ (cyclotomic, height $0$)};

    \node[anchor=north, font=\fontsize{6.0}{6.8}\selectfont, text=black!75] at (8.0, 0.25) {Absolute field degree $D_k = [k:\QQ]$};
    \node[rotate=90, anchor=south, font=\fontsize{6.0}{6.8}\selectfont, text=black!75] at (1.05, 2.65) {Multiplier $Z(k)/E_k$};
  \end{scope}

  \draw[gray!45, thin] (0.0, 5.02) -- (14.4, 5.02);

  \begin{scope}[yshift=0.0cm]
    \node[anchor=west, font=\footnotesize\bfseries] at (0.0, 4.52) {(b) Ring-change and prime-cyclic Kummer transport steps (Lemmas~\ref{lem:ring-change}--\ref{lem:kummer-transport})};

    \node[draw=black!75, thick, rounded corners=2pt, fill=white, text width=2.40cm, align=center, inner sep=4pt, font=\fontsize{5.6}{6.5}\selectfont] (s0) at (1.30, 2.25) {\textbf{Integer box $X_{\ZZ}(L_-)$}\\common $P_0$ expansion\\to $L_+$ (loss $\le e^{-\lambda_0 B}$)};
    \node[draw=navy, thick, rounded corners=2pt, fill=softblue!70, text width=2.72cm, align=center, inner sep=4pt, font=\fontsize{5.6}{6.5}\selectfont] (s1) at (4.55, 2.25) {\textbf{Dyadic $\mu_{2^t}$ \& $\mu_l$}\\height-$0$ cyclotomic preparation\\cost $O_B(q(1+t))$};
    \node[draw=newdark, very thick, rounded corners=2pt, fill=priorpale!75, text width=3.95cm, align=center, inner sep=4pt, font=\fontsize{5.6}{6.5}\selectfont] (s2) at (8.78, 3.08) {\textbf{Prime-cyclic $K'/K$ (deg $l$)}\\Kummer prefixes ($t=\lceil\log_2 l\rceil$)\\cost $O_B(q(1+t)E/\sigma)$ (independent of $l$)};
    \node[draw=amber, thick, rounded corners=2pt, fill=softamber!85, text width=3.95cm, align=center, inner sep=4pt, font=\fontsize{5.6}{6.5}\selectfont] (s3) at (8.78, 1.38) {\textbf{Noncyclic step (deg $e_i$)}\\flat-polynomial + Fourier resampling\\cost $O_s(q(E + e_i h(\theta_i))/\sigma_i)$};
    \node[draw=newdark, very thick, rounded corners=2pt, fill=newdark, text width=3.10cm, align=center, inner sep=4pt, font=\fontsize{5.6}{6.5}\selectfont\bfseries\boldmath, text=white] (s4) at (13.12, 2.25) {Final ring $\OO_{\mathrm{work}}$\\buffer $L_b$ + Taylor repair (Lem.~\ref*{lem:helper-repair})\\$\implies$ Theorems~\ref*{thm:1}--\ref*{thm:2}};

    \draw[navy, very thick, ->, shorten <=2pt, shorten >=2pt] (s0.east) -- (s1.west);
    \draw[newdark, very thick, ->, shorten <=2pt, shorten >=2pt] ([yshift=4pt]s1.east) -- (s2.west);
    \draw[amber, thick, ->, shorten <=2pt, shorten >=2pt] ([yshift=-4pt]s1.east) -- (s3.west);
    \draw[newdark, very thick, ->, shorten <=2pt, shorten >=2pt] (s2.east) -- ([yshift=4pt]s4.west);
    \draw[amber, thick, ->, shorten <=2pt, shorten >=2pt] (s3.east) -- ([yshift=-4pt]s4.west);
  \end{scope}
\end{tikzpicture}%
}
\caption{Varying-base field complexity in Theorems~\ref{thm:1} and~\ref{thm:2}. \textbf{(a)}~Exact log--log scaling of the field-cost multiplier $Z(k)/E_k$ against $D_k = [k:\QQ]$ across the four field hierarchies in~\eqref{eq:Z-specializations}: abelian ($O(1)$, filled dark-green circles), solvable normal closure ($u_k^2 = (1+\log 2D_k)^2$, dash-dotted open circles), Galois towers ($D_k^{3/7}$, navy diamonds), and general fields ($D_k$, dashed amber squares). \textbf{(b)}~Transport scheme from the common integer alphabet $X_{\ZZ}(L_-)$ to the final working ring $\OO_{\mathrm{work}}$ (notation of Sections~\ref{sec:matrix-comp}--\ref{sec:cyclic-steps}): prime-cyclic steps avoid paying their degree $l$ via formal first-row Kummer prefixes (Lemma~\ref{lem:kummer-transport}), while noncyclic steps use flat-polynomial corner moves (Lemma~\ref{lem:ring-change}).}\label{fig:field-cost}
\end{figure}

We prove Theorems~\ref{thm:1} and~\ref{thm:2} in Appendix~\ref{app:compact-proof} (Sections~\ref{sec:comp-inputs}--\ref{sec:cyclic-steps}): there we prove a Minkowski covering-radius estimate, build integral and auxiliary probe certificates for the matrix comparison, construct flat-polynomial ring-change transport (Lemma~\ref{lem:ring-change}) and helper-layer Taylor repair (Lemma~\ref{lem:helper-repair}), and remove the degree factor at prime-cyclic steps via formal Kummer first-row prefixes (Lemma~\ref{lem:kummer-transport}). In Appendix~\ref{app:tower-bounds}, we then deduce the solvable-closure and Galois-tower specializations in~\eqref{eq:Z-specializations}.

\section{Logarithmic pairs and the three-marked line}\label{sec:log-pairs}

\subsection{Boundary transfer}\label{sec:boundary-transfer}

\begin{maintheorem}[The base estimate]\label{thm:3}
Let $Y$ be smooth, projective, and integral over a fixed number field $K$, let $B$ be a reduced strict normal crossings divisor, and let $A$ be ample. For $K \subseteq k$ and $y \in (Y \setminus B)(k)$ outside one proper closed subset,
\begin{equation}\label{eq:thm3}
 h_{K_Y+B}(y) \le N_k(B,y) + \varepsilon h_A(y) + O_\varepsilon(Z(k)).
\end{equation}
\end{maintheorem}

\begin{proof}[Proof of Theorem~\ref{thm:3}]
When $\dim Y = 0$ the claim is trivial, so we assume that $\dim Y \ge 1$. We treat rational varieties $Y$ over $\QQ$ first, and we then reduce general smooth projective varieties over $K$ by toroidalization.

\smallskip
\noindent\emph{An elementary abelian splitting extension.}
Since passing to a containing field $M \supseteq k$ that admits a presentation as in Theorem~\ref{thm:1} or~\ref{thm:2} can only lower $N(B,y)$, we work over $M$. We build an elementary abelian extension $L/M$ of degree~$8$ such that
\[
 \delta_L \le \delta_M + O(1),\qquad
 |D_w(L/M)| \le 4 \quad \text{for every place } w \text{ of } L,
\]
where $D_w(L/M)$ is the decomposition group at $w$.

We choose nine distinct rational primes $p_1, \dots, p_9 \equiv 1 \pmod{8}$. If three of them are $\FF_2$-independent in $M^\times/(M^\times)^2$, then we adjoin their square roots to obtain $L/M$. In that case, every dyadic place splits completely, while every odd local square-class group $M_v^\times/(M_v^\times)^2$ has $\FF_2$-dimension~$2$, so we have $|D_w(L/M)| \le 4$ everywhere.

Otherwise, the kernel of $\{p_1,\dots,p_9\} \to M^\times/(M^\times)^2$ generates a multiquadratic subfield of $M$ of degree at least $2^7 = 128$ in which $2$ splits completely. We set $d := D_M$ and let $l$ be the number of dyadic places of $M$; then we have $d_v := [M_v:\QQ_2] \le d/128$ at every dyadic place. By Dirichlet's unit theorem and the local unit filtration, we have
\[
 \dim_{\FF_2}\bigl(\OO_{M,S_2}^\times/(\OO_{M,S_2}^\times)^2\bigr) \;\ge\; \frac{d}{2} + l,\qquad
 \dim_{\FF_2}\bigl(M_v^\times/(M_v^\times)^2\bigr) \;=\; d_v + 2.
\]
We partition the dyadic places greedily into three subsets $\mathcal{P}_1, \mathcal{P}_2, \mathcal{P}_3$ so that for each $j$,
\[
 \sum_{v \in \mathcal{P}_j} (d_v + 2) \;\le\; \frac{d + 2l}{3} + \frac{d}{128} + 2.
\]
Hence for each $j \in \{1,2,3\}$, the kernel of restriction from $\OO_{M,S_2}^\times/(\OO_{M,S_2}^\times)^2$ to $\prod_{v \in \mathcal{P}_j} M_v^\times/(M_v^\times)^2$ has $\FF_2$-dimension strictly greater than $2$. We pick one independent class $\alpha_j$ in each kernel in turn, and we set $L := M(\sqrt{\alpha_1}, \sqrt{\alpha_2}, \sqrt{\alpha_3})$. Then every dyadic place splits in at least one quadratic subextension, so $|D_w(L/M)| \le 4$ there, while odd primes are unramified. In both cases, ramification occurs only above fixed primes; from $e - 1 + \ord_w(e)$ we have $\delta_L \le \delta_M + O(1)$, and adjoining this bounded step scales the compact cost by at most a constant (via Section~\ref{sec:lattice}(ii) if needed).

\smallskip
\noindent\emph{Simultaneous boundary avoidance.}
Let $n_v \ge 0$ be the finite valuation orders of a fixed local product equation of $B$ at $y$, and let $k_\tau \ge 0$ be the archimedean local contacts, with normalized sum $H_B := h_B(y) + O(1)$. Since $|D_w(L/M)| \le 4 < 8 = [L:M]$, we partition the places $w \mid v$ of $L$ into two sets $\mathcal{S}_0, \mathcal{S}_1$ of equal total local degree, and we partition the archimedean embeddings $\tau \colon L \hookrightarrow \CC$ into $\mathcal{T}_0, \mathcal{T}_1$ compatibly with complex conjugation. We set $n_w := e_{w/v} n_v$, and we fix an integer $a \ge 2$. For $i \in \{0,1\}$, we define the fractional ideal
\[
 I_i := \prod_{w \in \mathcal{S}_i} \mathfrak{p}_w^{\lceil n_w/a\rceil},
\]
and we set $s_{\tau i} := k_\tau/a$ for $\tau \in \mathcal{T}_i$ and $s_{\tau i} := 0$ otherwise. Then the two averages
\[
 b := \frac{\log NI_i}{D_L} + \frac{1}{D_L}\sum_\tau s_{\tau i} \qquad (i = 0, 1)
\]
are equal and satisfy $2b \le N_M(B,y) + H_B/a + O(1)$, while the radii $R_{\tau i} := \exp(b - s_{\tau i})$ have product $NI_i$.

We fix an integer $R \ge 2$ and set $P_R := \prod_{p \le R} p$. Inside each $I_i$, we choose a residue class modulo $P_R I_i$ that is a local unit at every unassigned contact $w \notin \mathcal{S}_i$ above primes $p \le R$. We let $v_{ij}$ ($1 \le j \le g$, $g = O(D_L^2\log(2D_L))$) be short generators of $I_i$ of rescaled norm at most $3C$, where $C \ll D_L\exp(\delta_L)$ is the covering radius from Section~\ref{sec:lattice}(i). We round a representative $\tilde a_i$ in this coset near $B_0 := 20 P_R C(1 + Rg)$, and we set
\[
 A_i := \tilde a_i + P_R \sum_{j=1}^g t_{ij} v_{ij},\qquad
 t_{ij} \in \{0, \dots, R-1\} \text{ independent uniform}.
\]
Then every $A_i$ is nonzero, with all rescaled archimedean values in $[B_0/2,\, 2B_0]$. At any unassigned place $w \notin \mathcal{S}_i$ above a prime $p > R$, at least one generator $v_{ij}$ is a unit in $\OO_{L,w}$, so when we condition on the other coefficients, we obtain $\Pr(w \mid A_i) \le 1/R$.

We set $\lambda := A_0/A_1$. Then an assigned contact at $w \in \mathcal{S}_i$ is covered whenever $A_{1-i}$ is a unit at $w$, so we have
\[
 \mathbb{E}\Bigl[\sum_w \omega_w\max\bigl(0,\, n_w - a|\ord_w(\lambda)|\bigr)\Bigr] \;\le\; \frac{H_B}{R} + O(1).
\]
At infinity, the loss against $a|\log|\tau(\lambda)||$ is at most $a\log 4$. We pick a realization whose loss is at most the expectation. When we multiply $\lambda$ by an integer $r \in \{1,\dots,J\}$, we avoid any $J - 1$ forbidden values at an extra loss of at most $2a\log J$. From integrality and the archimedean bounds, we obtain
\begin{equation}\label{eq:lambda-height}
 2h(\lambda) \le N_M(B,y) + \frac{H_B}{a} + 2\delta_L + O_{a,R,J}(u_L).
\end{equation}

\smallskip
\noindent\emph{Lifting to $Y \times \PP^1$ and toroidalization.}
We take a smooth projective blow-up $\widetilde{Y} \to Y \times \PP^1$ over $(B \times \PP^1) \cap (Y \times a\{0,\infty\})$ that principalizes the sum of their ideals, with exceptional divisor $B'$. At any divisorial valuation centered above that intersection, with orders $b_i \ge 0$ along branches of $B$ and order $c \ge 0$ along $\{0,\infty\}$, a top wedge uses the normal differential of $\{0,\infty\}$ at most once, so we have
\[
 \sum_i b_i + c - 1 \;\ge\; \min\Bigl(\sum_i b_i,\, ac\Bigr).
\]
Thus $K_{\widetilde{Y}}$ dominates the pullback of $K_{Y \times \PP^1}$ plus $B'$, whose height is the sum of local contact minima up to $O(1)$. At the lifted point $z \in \widetilde{Y}(L)$ over $(y, \lambda)$, we therefore obtain
\[
 h_{K_Y+B}(y) \le h_{K_{\widetilde{Y}}}(z) + N_M(B,y) + \Bigl(\frac{1}{a} + \frac{1}{R}\Bigr)H_B + O_{a,R,J}(E_L).
\]
Since the pulled-back product polarization is big, an ample height on $\widetilde{Y}$ satisfies $h_{\widetilde{A}}(z) = O_a(1 + h_A(y) + h(\lambda))$ off a proper closed subset of $\widetilde{Y}$. Outside a fixed proper closed subset of $Y$, the combined exceptional loci meet each fibre $\{y\} \times \PP^1$ in boundedly many points. We pick $J$ above that fibre bound, take $a, R$ large, and shrink $\xi$ in Theorem~\ref{thm:2} via~\eqref{eq:lambda-height} and $H_B \ll 1 + h_A(y)$ to obtain~\eqref{eq:thm3} for rational $Y$ (we round each crossing once since we use the product equation).

Finally, let $Y$ be an arbitrary smooth projective variety over $K$, to which we apply the logarithmic Jacobian transfer of~\cite{Brox}. Since $K/\QQ$ is \'etale, the base restriction of $Y$ to $\QQ$ has the same sheaf $\Omega^1_Y$. We resolve a generically finite dominant map $Y \dashrightarrow \PP^{\dim Y}$ and apply weak toroidalization~\cite[Theorem~1.1]{ADK} with the preimage of $B$ marked; thus we obtain smooth projective birational models $\psi\colon W \to Y$, $T \to \PP^{\dim Y}$ and a toroidal morphism $f\colon (W, D) \to (T, C)$ with $B_0 := (\psi^{-1}B)_{\mathrm{red}} \subseteq D$. In toroidal coordinates, the logarithmic Jacobian matrix has full rank (including unit directions) and is invertible in characteristic zero and equal dimension. Every component of $D$ maps into $C$, since otherwise its residue row would vanish identically; hence we have
\[
 D = (f^{-1}C)_{\mathrm{red}},\qquad
 K_W + D = f^*(K_T + C).
\]
Since the natural map $\psi^*(K_Y + B) \hookrightarrow K_W + B_0$ is nontrivial, we spread the support inclusions over $\OO_K$ and see that off fixed proper closed subsets, $h_{D - B_0}$ covers every prime counted by $C$ and missed by $B$. Since $T$ is rational over $\QQ$ with ample height $O(1 + h_A(y))$, we apply the rational case to $(T, C)$ and complete the proof.
\end{proof}

\subsection{Logarithmic differentials on finite covers}\label{sec:log-covers}

In both relative height proofs of Sections~\ref{sec:three-marked} and~\ref{sec:rel-heights}, we use the following pullback construction. Let $a\colon T \to Y$ be a finite morphism from a normal variety $T$ to a smooth variety $Y$ that is \'etale outside a strict normal crossings divisor $B \subset Y$, and let $g\colon T \to X$ be a morphism to a smooth pair $(X,D)$ such that $g^{-1}D$ is supported over $B$.

\begin{claim}
The morphism defined over the \'etale locus of $a$ by composing $dg$ with $(da)^{-1}$,
\begin{equation}\label{eq:log-pullback}
 \Phi_{g,a}\colon g^*\Omega^1_X(\log D) \longrightarrow a^*\Omega^1_Y(\log B),
\end{equation}
extends regularly to all of $T$. In addition:
\begin{enumerate}[label=(\roman*)]
\item outside $g^{-1}D$, every downstairs residue of the image of $\Phi_{g,a}$ vanishes along the \emph{reduced} preimage $(a^{-1}B_j)_{\mathrm{red}}$ of each component $B_j \subseteq B$;
\item the same residue vanishing holds everywhere on $T$ for the subsheaf $g^*\Omega^1_X \subseteq g^*\Omega^1_X(\log D)$, even over $g^{-1}D$;
\item both properties spread out over $\OO_K$ away from finitely many rational primes.
\end{enumerate}
\end{claim}

\begin{proof}
Since $T$ is normal, we check regularity in codimension~$1$ over $B$. Near a generic point of a component $B_j \subseteq B$ with local equation $u_j = 0$, the pullback satisfies $a^*u_j = \epsilon t^e$ for a local uniformizer $t$ on $T$, a unit $\epsilon$, and ramification index $e \ge 1$. Hence
\[
 a^*\!\Bigl(\frac{du_j}{u_j}\Bigr) = e\,\frac{dt}{t} + \frac{d\epsilon}{\epsilon}
\]
has residue $e \neq 0$ in characteristic zero. Since the residue extension is separable, the remaining tangential differentials $du_i$ ($i \neq j$) remain linearly independent and complete a logarithmic frame on $T$. Thus the logarithmic derivatives $d(g^*z_k)/(g^*z_k)$ of local equations $z_k$ of $D$ are regular in this frame, and since $T$ is normal,~\eqref{eq:log-pullback} extends across codimension $\ge 2$.

For~(i), outside $g^{-1}D$ every pullback $g^*z_k$ is a local unit, so its differential has zero $dt/t$-residue at generic points of $(a^{-1}B_j)_{\mathrm{red}}$; taking closures, we obtain vanishing along the entire codimension-$1$ locus $(a^{-1}B_j)_{\mathrm{red}}$. By the same computation, we prove~(ii) for $g^*\Omega^1_X$. Finally, using radical ideal membership on a finite affine open cover, we spread~(i) and~(ii) out over $\OO_K$ outside finitely many rational primes, without needing separability in varying residue characteristics.
\end{proof}

\subsection{The three-marked line and intermediate configuration dimensions}\label{sec:three-marked}

\begin{maintheorem}\label{thm:4}
For $x \in F \setminus \{0,1\}$, let $R_F(x) = N_F(\{0,1,\infty\}, x)$. Then
\begin{equation}\label{eq:thm4}
 h(x) \le (1+\varepsilon)\bigl(R_F(x) + \Delta\bigr) + O_{m,\varepsilon}(Z(k)).
\end{equation}
Moreover, when $F = k(x)$ has exact relative degree $m$, on any fixed positive-dimensional coefficient locus of dimension $\ell$ in $\Sym^m \PP^1$ defined over the fixed ground field (generically off collisions and marked roots), the relative discriminant $\Delta$ may be replaced by $\min\bigl(1,\, m/(2\ell)\bigr)\Delta$ on a dense open subset.
\end{maintheorem}

\begin{figure}[t!]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\scriptsize, >=Stealth]
  \definecolor{newdark}{RGB}{14,88,46}
  \definecolor{navy}{RGB}{24,68,122}
  \definecolor{amber}{RGB}{168,92,16}

  \node[anchor=west, font=\footnotesize\bfseries] at (0.0, 4.75) {Intermediate configuration-locus slope $\beta(m,\ell) = \min(1,\, m/(2\ell))$ on $\Sym^m \PP^1$ (Theorem~\ref{thm:4})};

  \foreach \x in {3.6, 5.2, 6.8, 8.4, 10.0, 11.6, 13.2, 14.8} {
    \draw[gray!25, thin] (\x, 0.85) -- (\x, 4.05);
  }
  \foreach \y in {1.65, 2.65, 3.65} {
    \draw[gray!25, thin] (2.0, \y) -- (14.8, \y);
  }
  \draw[->, thick] (2.0, 0.85) -- (15.1, 0.85);
  \draw[->, thick] (2.0, 0.85) -- (2.0, 4.35);

  \foreach \l/\x in {1/3.6, 2/5.2, 3/6.8, 4/8.4, 5/10.0, 6/11.6, 7/13.2, 8/14.8} {
    \draw[thick] (\x, 0.85) -- (\x, 0.71);
    \node[anchor=north, font=\fontsize{6.1}{6.8}\selectfont] at (\x, 0.67) {$\ell=\l$};
  }
  \foreach \lbl/\y in {$0.50$/1.65, $0.75$/2.65, $1.00$/3.65} {
    \draw[thick] (2.0, \y) -- (1.86, \y);
    \node[anchor=east, font=\fontsize{6.1}{6.8}\selectfont] at (1.80, \y) {\lbl};
  }

  \draw[black!45, dashed, thin] (2.0, 1.65) -- (14.8, 1.65);

  \draw[amber, very thick, dashed] (3.6, 3.65) -- (5.2, 3.65) -- (6.8, 2.317) -- (8.4, 1.65);
  \foreach \x/\y in {3.6/3.65, 5.2/3.65, 6.8/2.317, 8.4/1.65} {
    \fill[amber] (\x-0.08, \y-0.08) rectangle (\x+0.08, \y+0.08);
  }

  \draw[navy, very thick] (3.6, 3.65) -- (6.8, 3.65) -- (8.4, 2.65) -- (10.0, 2.05) -- (11.6, 1.65);
  \foreach \x/\y in {3.6/3.65, 5.2/3.65, 6.8/3.65, 8.4/2.65, 10.0/2.05, 11.6/1.65} {
    \fill[navy] (\x, \y+0.11) -- (\x+0.11, \y) -- (\x, \y-0.11) -- (\x-0.11, \y) -- cycle;
  }

  \draw[newdark, ultra thick] (3.6, 3.65) -- (8.4, 3.65) -- (10.0, 2.85) -- (11.6, 2.317) -- (13.2, 1.936) -- (14.8, 1.65);
  \foreach \x/\y in {3.6/3.65, 5.2/3.65, 6.8/3.65, 8.4/3.65, 10.0/2.85, 11.6/2.317, 13.2/1.936, 14.8/1.65} {
    \fill[newdark] (\x, \y) circle (2.7pt);
  }

  \node[anchor=east, fill=white, inner sep=2pt, font=\fontsize{5.9}{6.7}\selectfont\bfseries, text=amber] at (6.45, 2.02) {$m=4$ (squares)};
  \node[anchor=east, fill=white, inner sep=2pt, font=\fontsize{5.9}{6.7}\selectfont\bfseries, text=navy] at (8.75, 1.38) {$m=6$ (diamonds)};
  \draw[navy, thick, ->, shorten <=2pt, shorten >=2.5pt] (8.82, 1.44) -- (9.88, 1.98);
  \node[anchor=west, fill=white, inner sep=2pt, font=\fontsize{5.9}{6.7}\selectfont\bfseries, text=newdark] at (11.55, 2.86) {$m=8$ (circles)};
  \node[anchor=south east, fill=white, inner sep=1.5pt, font=\fontsize{5.8}{6.6}\selectfont\bfseries, text=black!75] at (14.65, 0.96) {Full $\Sym^m \PP^1$ ($\ell = m$): optimal $\beta = 1/2$ (Thm.~\ref*{thm:6}, $n=1$)};

  \node[anchor=north, font=\fontsize{6.0}{6.8}\selectfont, text=black!75] at (8.4, 0.25) {Dimension $\ell$ of coefficient locus in $\Sym^m \PP^1$};
  \node[rotate=90, anchor=south, font=\fontsize{6.0}{6.8}\selectfont, text=black!75] at (0.95, 2.45) {Slope $\beta(m,\ell)$};
\end{tikzpicture}%
}
\caption{One-dimensional discriminant slope $\beta(m,\ell) = \min(1, m/(2\ell))$ from Theorem~\ref{thm:4} on an $\ell$-dimensional coefficient locus in $\Sym^m \PP^1$, shown for $m = 4$ (amber squares), $m = 6$ (navy diamonds), and $m = 8$ (dark-green circles). The slope equals~$1$ for $\ell \le m/2$ and reaches the optimal value $1/2$ at $\ell = m$.}\label{fig:line-fermat}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:4}]
To $x$, we assign the coefficient point in $\Sym^m \PP^1$ of the binary form whose roots are the $m$ conjugates of $x$. By Gauss's lemma and the archimedean comparison between roots and coefficients, this point has projective height $m h(x) + O_m(1)$. We take a smooth projective resolution $\pi\colon Y \to V$ of the coefficient locus $V \subset \Sym^m \PP^1$, and we choose a strict normal crossings divisor $B \subset Y$ containing the preimages of root collisions, incidences with $\{0,1,\infty\}$, and the complement of a birational open subset of $\pi$. After we shrink the open subset if needed, we obtain a lifted point $y \in Y(k)$ with $h_A(y) = O(1 + h(x))$.

Let $a\colon T \to Y$ be the normalization of $Y$ in the splitting field of the generic binary form, and let $x_1,\dots,x_m\colon T \to \PP^1$ be the ordered root maps. If the generic Galois action is not transitive, then the binary form factors on a dense open subset and has no irreducible specializations there. When the action is transitive, the roots generate the function field of $T$ over the base field, so we can choose a subset $I \subset \{1,\dots,m\}$ of size $\ell = \dim V$ consisting of algebraically independent roots. Each index $i \in \{1,\dots,m\}$ appears in the Galois orbit $\mathcal{O}$ of $I$ with frequency $\ell/m$.

For each $I \in \mathcal{O}$, the $\ell$-fold exterior power of~\eqref{eq:log-pullback} over $i \in I$ gives a regular, generically nonzero determinant section
\[
 \det_I \colon \bigotimes_{i \in I} x_i^*\Omega^1_{\PP^1}(\log\{0,1,\infty\}) \longrightarrow \bigwedge^\ell a^*\Omega^1_Y(\log B) = a^*\OO_Y(K_Y + B)
\]
that vanishes over $B$ whenever no label $i \in I$ meets $\{0,1,\infty\}$. Outside the proper closed image of its interior zero locus, the height of $\det_I$ is
\[
 h_{K_Y+B}(y) - \ell h(x) + O(1).
\]

Let $v$ be a good finite place of $k$ where $y$ meets $B$, and let $q_I \ge 0$ be the valuation of $\det_I$ in units of a $k_v$-uniformizer at a splitting place. We write $e_i$ for the ramification index of $k_v(x_i)/k_v$, and we set $d_i := 1$ if $x_i$ meets $\{0,1,\infty\}$ at $v$ and $d_i := 0$ otherwise. We claim that
\[
 1 - q_I \;\le\; \sum_{i \in I}\Bigl(1 - \frac{1}{e_i} + \frac{d_i}{e_i}\Bigr).
\]
If $d_i = 1$ for some $i \in I$, or if $e_i \ge 2$ for at least two indices $i \in I$, then the right-hand side is at least~$1$ and the bound holds since $q_I \ge 0$. Otherwise, $d_i = 0$ for all $i \in I$, so by Section~\ref{sec:log-covers}(i) we have $q_I > 0$. Since the downstairs frame is defined over $k_v$, each root frame is defined over $k_v(x_i)$, and implicit differentiation on the distinct-root locus depends only on the binary form, $x_i$, and base derivatives, we see that the determinant entry lies in the compositum $K_I$ of the fields $k_v(x_i)$ ($i \in I$). Hence we have $q_I \ge 1$ when every $e_i = 1$. When a single index has $e_i = e > 1$, adjoining unramified extensions preserves $e$, so we have $q_I \ge 1/e$.

We now average over the Galois orbit $\mathcal{O}$. Since each place $w \mid v$ of $F$ accounts for $e_w f_w$ labels, we obtain
\[
 1 - \overline{q}_v \;\le\; \frac{\ell}{m}\sum_{w \mid v} f_w(e_w - 1 + d_w).
\]
When $\ell \ge m/2$, we lower the coefficient of $S_v := \sum_{w \mid v} f_w(e_w - 1)$ to~$1/2$. Indeed, if $S_v \ge 2$, then $\frac{1}{2} S_v \ge 1$ already bounds $1 - \overline{q}_v$. If instead $S_v = 1$, then there is a unique ramified place $w_0 \mid v$, with $e_{w_0} = 2$ and $f_{w_0} = 1$, whose two labels generate the same quadratic extension $k_v(x_i)/k_v$. Every positive $q_I$ then satisfies $q_I \ge 1/2$, so we have $1 - \overline{q}_v \le \frac{1}{2} + \frac{\ell}{m}\sum_{w \mid v} f_w d_w$ whether or not any label is marked (since each marked label raises $1 - q_I$ by at most $1/2$ and every $e_w \le 2$).

We multiply by $\omega_v$, sum over $v$, apply Theorem~\ref{thm:3} to $(Y, B)$, and subtract the averaged determinant height; thus we obtain
\[
 \ell h(x) \le \ell R_F(x) + \min(\ell, m/2)\Delta + \eta O(1 + h(x)) + O_\eta(Z(k)).
\]
When we take $\eta > 0$ small once $V$ is fixed, we obtain the second assertion of Theorem~\ref{thm:4} (Figure~\ref{fig:line-fermat}). For~\eqref{eq:thm4}, we induct downward on the dimension of the remaining exceptional loci in finitely many steps, starting over $\QQ$ with $\QQ$-integral components so that factorization over $k$ is preserved. Zero-dimensional loci have bounded height, points of smaller relative degree over $k$ use their actual degree together with~\eqref{eq:base-change-N}, and we absorb the ample error term to complete the proof.
\end{proof}

In Appendix~\ref{app:optimality} (Section~\ref{sec:endpoint-tests}), we construct explicit families showing that no $O(1)$-error bound holds with discriminant slope~$1$ everywhere, or with slope~$1/2$ outside an arbitrary proper configuration exception.

\section{Relative logarithmic heights}\label{sec:rel-heights}

\begin{maintheorem}\label{thm:5}
Let $X$ be smooth, projective, and geometrically integral of dimension $n \ge 1$ over $K$, let $D$ be a reduced strict normal crossings divisor (possibly empty), and let $A$ be ample. Outside a fixed proper closed subset of $X$, for every $P \in (X \setminus D)(F)$,
\begin{equation}\label{eq:thm5}
 h_{K_X+D}(P) \le N_F(D,P) + \Delta + \varepsilon h_A(P) + O(Z(k)).
\end{equation}
\end{maintheorem}

\begin{maintheorem}\label{thm:6}
In the setting of Theorem~\ref{thm:5}, suppose $F = k(P)$ has exact relative degree $m \ge 2$ over $k$. Outside a fixed proper closed subset of $\Sym^m X$ for the unordered conjugates of $P$,
\begin{equation}\label{eq:thm6}
 h_{K_X+D}(P) \le N_F(D,P) + \Bigl(1 - \frac{n}{2}\Bigr)\Delta + \varepsilon h_A(P) + O(Z(k)).
\end{equation}
\end{maintheorem}

For every $m \ge 2$, the slopes $\beta = 1$ in~\eqref{eq:thm5} and $\beta(n) = 1 - n/2$ in~\eqref{eq:thm6} are optimal in their respective scopes already for $\PP^n$ with $n+2$ rational hyperplanes in general position, and also for every smooth hypersurface $D \subset \PP^n$ of degree $d \ge n + 2$ when the base field varies (with coefficient~$1$ on $N_F(D,P)$; here optimality means no smaller coefficient works for every $\varepsilon > 0$). Thus the relative discriminant is absent from~\eqref{eq:thm6} on surfaces ($n = 2$) and enters with a negative sign for $n \ge 3$ (Figure~\ref{fig:discriminant-slope}(b)).

\subsection{From a logarithmic pair to a subsheaf}\label{sec:subsheaf}

We call a sequence of points on a fixed variety \emph{generic} if it eventually avoids every fixed proper geometric closed subset. To prove a height bound outside one proper closed subset, we need only rule out every generic violating sequence with height scale $H \to \infty$ and $Z(k) = o(H)$. Indeed, we enumerate the proper closed subsets over $\overline{\QQ}$; if the bound failed outside each of them, we could pick a violation outside the first $j$ subsets with additive allowance $j Z(k)$, for every $j$. For~\eqref{eq:thm5}, we take $H := h_A(P)$, while we prove~\eqref{eq:thm6} directly in Section~\ref{sec:whole-det}.

On an auxiliary variety, we pass to an irreducible geometric subvariety $V$ of minimal dimension containing infinitely many terms, and we take a generic subsequence in $V$. The minimal field of definition of $V$ eventually lies inside the point field; otherwise the terms would lie in the intersections of $V$ with its distinct Galois conjugates. When the discriminant coefficient is nonnegative, we may adjoin this fixed field to $k$ inside $F$; this scales $Z(k)$ by at most a constant (Section~\ref{sec:cyclic-steps}) and lowers $\Delta$.

Throughout Sections~\ref{sec:subsheaf}--\ref{sec:single-label}, we assume $H \to \infty$, $Z(k) = o(H)$, and that all indicated ample heights are $O(H)$, with all smooth projective varieties geometrically integral over their fields of definition.

\begin{claim}[Subsheaf height bound, cf.~\cite{V}]
Let $(Z,B)$ be a smooth projective strict normal crossings pair, let $z \in (Z \setminus B)(k)$ be a generic sequence satisfying the standing assumptions, let $\mathcal{G} \subset \Omega^1_Z(\log B)$ be a nonzero coherent subsheaf, and let $B_J \subseteq B$ be the union of the components along which the generic residue of $\mathcal{G}$ is nonzero. Then
\begin{equation}\label{eq:subsheaf-bound}
 h_{\det\mathcal{G}}(z) \le N_k(B_J, z) + o(H),
\end{equation}
where $\det\mathcal{G} := (\bigwedge^{\rk\mathcal{G}}\mathcal{G})^{\vee\vee}$ and $o(H)$ denotes a nonpositive $\limsup$ after dividing by $H$.
\end{claim}

\begin{proof}
Suppose, for a contradiction, that $(h_{\det\mathcal{G}}(z) - N_k(B_J, z))/H$ tends to a strictly positive limit along a subsequence. After passing to a diagonal subsequence, $h_L(z)/H$ converges for every geometric line bundle $L$ on $Z$, and $N_k(B_J, z)/H$ converges too. Since $z$ is generic, the functional $L \mapsto \lim h_L(z)/H$ is nonnegative on effective divisor classes. Testing ample classes plus or minus arbitrary multiples shows that it vanishes on numerically trivial classes. So it defines a movable numerical curve class, and averaging over the finite Galois action on $N^1(Z)_{\RR}$ gives a nonzero Galois-invariant movable class $\alpha$. In this notation the assumption reads $\alpha \cdot \det\mathcal{G} > \lim N_k(B_J, z)/H$.

By the definition of $B_J$, the subsheaf $\mathcal{G}$ lies inside $\mathcal{E} := \Omega^1_Z(\log B_J)$. Let $\mathcal{U} \subseteq \mathcal{E}$ be the saturated piece of the $\alpha$-Harder--Narasimhan filtration of $\mathcal{E}$ whose graded quotients have nonnegative $\alpha$-slope~\cite[Proposition~2.23, Corollary~2.27, and Theorem~4.2]{GKP}. By uniqueness, $\mathcal{U}$ descends to the ground field, and spreading and specializing saturated inclusions with torsion-free quotients shows that base change to $\CC$ preserves the slopes~\cite[Theorem~9.1]{V}. Now compare degrees. The quotient $\mathcal{G}/(\mathcal{G} \cap \mathcal{U})$ embeds into $\mathcal{E}/\mathcal{U}$, whose Harder--Narasimhan slopes are negative, so its $\alpha$-degree is $\le 0$. The quotient $\mathcal{U}/(\mathcal{G} \cap \mathcal{U})$ has $\alpha$-degree $\ge 0$, even with its effective divisorial torsion, since $\mu_{\min}^\alpha(\mathcal{U}) \ge 0$. Therefore
\[
 \alpha \cdot \det\mathcal{U} \;\ge\; \alpha \cdot \det\mathcal{G} \;>\; \lim \frac{N_k(B_J, z)}{H}.
\]

Set $r := \rk\mathcal{U}$, and suppose first that $r < \dim Z$. The annihilator $\mathcal{F} := (\mathcal{E}/\mathcal{U})^\vee \subset T_Z(-\log B_J)$ satisfies
\[
 \mu_{\min}^\alpha(\mathcal{F}) > 0 \ge \mu_{\max}^\alpha\bigl(T_Z(-\log B_J)/\mathcal{F}\bigr).
\]
The Lie bracket induces an $\OO_Z$-linear map $\bigwedge^2\mathcal{F} \to T_Z(-\log B_J)/\mathcal{F}$, and $\mu_{\min}^\alpha(\bigwedge^2\mathcal{F}) > 0$, so this map vanishes and $\mathcal{F}$ is involutive. Its saturation in $T_Z$ is still involutive with $\mu_{\min}^\alpha > 0$, hence algebraically integrable by~\cite[Theorem~1.1]{CP}. The rational quotient map to leaf closures gives $r$ algebraically independent first integrals; when $r = \dim Z$, we take any transcendence basis. By constructibility and expansion in a finite constant-field basis~\cite[Theorem~9.1]{V}, these first integrals descend to the ground field.

Resolving and toroidalizing the resulting map $Z \dashrightarrow \PP^r$ with the preimage of $B_J$ marked, we obtain a birational morphism $\psi\colon Z' \to Z$ and a toroidal morphism $g\colon (Z', B') \to (Y, E')$ such that $g^*\Omega^1_Y(\log E')$ is a rank-$r$ subbundle of $\Omega^1_{Z'}(\log B')$. Hence there is an effective divisor $V_0$ on $Z'$ satisfying
\[
 \psi^*\det\mathcal{U} + V_0 \sim g^*(K_Y + E'),\qquad
 g^{-1} E' \subseteq \psi^{-1} B_J \cup \supp V_0.
\]
Indeed, outside $\psi^{-1} B_J$ the pullback $\psi^*\det\mathcal{U}$ lies in $\bigwedge^r \Omega^1_{Z'}$, while a local equation of $E'$ vanishing at the image carries a nonzero residue on $g^*\Omega^1_Y(\log E')$. We apply Theorem~\ref{thm:3} to the generic image point on $(Y, E')$, which has ample height $O(H)$, and we absorb the extra counted primes into $h_{V_0} + O(1)$. Dividing by $H$ and letting the ample tolerance tend to~$0$, we obtain
\[
 h_{\det\mathcal{U}}(z) \le N_k(B_J, z) + o(H),
\]
which contradicts $\alpha \cdot \det\mathcal{U} > \lim N_k(B_J, z)/H$.
\end{proof}

\subsection{The modified lattice and descent of its maximal degree}\label{sec:mod-lattice}

Let $(Y,B)$ be a smooth projective strict normal crossings pair, and let $y \in (Y \setminus B)(k)$ be a generic sequence under the assumptions of Section~\ref{sec:subsheaf}. We set $V_y := \Omega^1_Y(\log B)_y$. At each good finite place $v$ of $k$ where $y$ meets $B$, we replace the integral model lattice of $V_y$ by the kernel on reduction of the residue functional
\[
 \theta_v := \sum_i \ord_v B_i(y)\,\mathrm{res}_i,
\]
while we leave all other finite lattices and the fixed Hermitian metrics at infinity unchanged. Since a fixed extension splitting the geometric components of $B$ is unramified outside finitely many rational primes even after compositing with $k$, the kernel of $\theta_v$ descends to $\OO_{k_v}$. For any $k$-subspace $U_y \subseteq V_y$, we write $\deg' U_y$ for its normalized Arakelov degree, defined as the negative sum of determinant log norms under the modified metrics. If $M$ is the determinant of the tautological subbundle on the Grassmannian $\operatorname{Gr}(r, \Omega^1_Y(\log B))$, then we have
\begin{equation}\label{eq:mod-deg}
 \deg' U_y = h_M(y, U_y) - N_{\det}(y, U_y) + O(1).
\end{equation}
Here $N_{\det}(y, U_y)$ sums $\omega_v$ over the good finite places $v$ where $\theta_v$ is nonzero on the saturated reduction of $U_y$; each such place contributes lattice index $Nv$.

\begin{claim}
Along the generic sequence $y \in (Y \setminus B)(k)$, the modified lattice $\Lambda_y \subset V_y$ satisfies:
\begin{enumerate}[label=(\roman*)]
\item $\max_{U_y \subseteq V_y} \deg' U_y \le o(H)$ over $k$, and the same bound holds after base change to any finite extension of $k$;
\item the dual modified tangent lattice $\Lambda_y^\vee$ is integral at all finite places and admits a $k$-basis whose archimedean norms are all $\le \exp(o(H))$.
\end{enumerate}
\end{claim}

\begin{proof}
We begin by proving~(i) over $k$. Suppose, for a contradiction, that $\deg' U_y \ge \delta H$ for some $\delta > 0$ along a subsequence of fixed rank $r = \dim_k U_y$. By~\eqref{eq:mod-deg}, we have $h_M(y, U_y) > 0$ eventually. Since $-M$ is relatively ample on the Grassmannian, a large multiple of the pulled-back polarization minus $M$ is ample, and its height at $(y, U_y)$ is $O(H)$. We take a smooth projective resolution $Z$ of the minimal geometric locus of $(y, U_y)$. Since this locus dominates $Y$, the tautological subbundle pulls back generically injectively to a subsheaf $\mathcal{G} \subset \Omega^1_Z(\log B_Z)$.

To control residue cancellations at boundary crossings, we fix an integer $L \ge 1$ and omit places above rational primes $\le L$ at cost $O_L(1)$. On each stratum of $B$, we consider the vanishing ideals of $\sum_i n_i\,\mathrm{res}_i$ for all tuples $(n_i) \in \ZZ_{\ge 0}$ with $1 \le \sum_i n_i \le L$ supported on that stratum. We principalize the pulled-back ideals and resolve them with the boundary, and we use Galois-conjugate products to descend. Thus we obtain a strict normal crossings divisor $B_0$ on a model $Z_0 \to Z$ on which every support is a union of components of $B_0$.

Consider a good place $v$ where the lift $z_0$ meets a single component of $B_0$, with multiplicity $a$. The downstairs orders are then $a d_i$. If that component carries a nonzero generic residue of $\mathcal{G}$, then $\sum_i d_i\,\mathrm{res}_i \neq 0$ generically. When $\sum_i a d_i \le L$, the test ideal for $(a d_i)$ avoids that component generically, hence also at $v$, so $v$ is counted in $N_{\det}(y, U_y)$. Places of total order $> L$ contribute at most $(h_B(y) + O(1))/L$. We also perform $R$ successive blow-ups of the codimension-$\ge 2$ strata of the current reduced total boundary (strict transforms of $B_0$ together with all exceptional divisors), in increasing order of stratum dimension so that strict normal crossings are preserved. Each round lowers the total reduced boundary order at every remaining crossing by at least~$1$, so the remaining crossings have total weight $\le (h_{B_0}(z_0) + O(1))/R$; here $z_0$ has ample height $O_L(H)$. We apply~\eqref{eq:subsheaf-bound} and let first $R \to \infty$, then $L \to \infty$; hence we obtain $\max_{U_y \subseteq V_y} \deg' U_y \le o(H)$, at a cost of~$1$ per detected prime, whatever the rank $r$.

Next, we extend the modified lattices to an arbitrary finite Galois extension $E/k$, leaving $\theta_v$ unchanged. By Northcott's theorem on each Grassmannian, some subspace maximizes $\deg'$ over $E$. For any two $E$-subspaces $U, W \subseteq V_y \otimes_k E$, we have the submodularity inequality
\begin{equation}\label{eq:submod}
 \deg' U + \deg' W \le \deg'(U \cap W) + \deg'(U + W),
\end{equation}
since extending a basis of $U \cap W$ lowers archimedean covolumes under orthogonal projection and generates a sublattice of the saturated sum at every finite place. If $U$ and $W$ both maximize $\deg'$, then~\eqref{eq:submod} forces $U + W$ to maximize it as well. Hence the maximizer of largest rank is unique; it is therefore Galois-invariant and descends to $k$ with the same degree, so we retain $\max \deg' \le o(H)$ over every finite extension of $k$. This proves~(i).

For~(ii), the real trace dual of $\Lambda_y^\vee$ consists of conjugated modified cotangent vectors with denominators in the inverse different $\mathfrak{D}_k^{-1}$. By~\eqref{eq:mod-deg} and~(i) applied to rank-$1$ subspaces, every nonzero dual vector $w^* \in (\Lambda_y^\vee)^\vee$ satisfies
\[
 \sum_{v \text{ finite}} n_v \log\|w^*\|_v \le \delta_k,\qquad
 \sum_{\tau \colon k \hookrightarrow \CC} \frac{1}{D_k}\log\|w^*\|_\tau \ge -\delta_k - o(H).
\]
Hence the first minimum satisfies $\lambda_1((\Lambda_y^\vee)^\vee) \ge \exp(-o(H))$. By Euclidean transference~\cite[Theorem~1.1]{ASD} (incurring a factor linear in the real dimension, with $\log = O(E_k) = o(H)$) and Section~\ref{sec:lattice}(i), we obtain a spanning set of vectors of norm $\le \exp(o(H))$, from which we extract a $k$-basis of $\Lambda_y^\vee$.
\end{proof}

\subsection{The single-label argument}\label{sec:single-label}

\begin{proof}[Proof of Theorem~\ref{thm:5}]
Suppose that~\eqref{eq:thm5} fails along a generic sequence $P \in (X \setminus D)(F)$ with $H := h_A(P) \to \infty$ and $Z(k) = o(H)$. By~\eqref{eq:base-change-N}, we may assume that $F = k(P)$ and pass to a subsequence of constant relative degree $r := [F:k] \le m$. The unordered $k$-conjugates of $P$ define a point $y_0 \in (\Sym^r X)(k)$ of height $O(H)$. We take a smooth projective resolution $\pi\colon Y \to V$ of the minimal geometric locus $V \subset \Sym^r X$ of these points, and we let $B \subset Y$ be a strict normal crossings divisor containing the preimages of collisions, $D$-incidences, and the complement of a birational open subset of $\pi$. Then the lifted sequence $y \in (Y \setminus B)(k)$ is generic and has ample height $O(H)$.

Let $I_r \subset \Sym^r X \times X$ be the incidence variety, and let $a\colon T \to Y$ be the normalization of $Y$ in $I_r \times_{\Sym^r X} Y \to Y$, so that $a$ is finite and \'etale outside $B$. Since $I_r \to \Sym^r X$ is finite, evaluation extends to a morphism $g\colon T \to X$, and we find a point $t \in T(F)$ over $y$ with $g(t) = P$. Since $P$ is generic on $X$, the morphism $g$ is dominant on the component of $T$ containing $t$ and $t$ is generic, so the pullback $\Phi_t \colon \Omega^1_X(\log D)_P \to \Omega^1_Y(\log B)_y \otimes_k F$ of~\eqref{eq:log-pullback} is injective for all late terms.

Let $w \mid v$ be a good finite place of $F$ with uniformizer $\varpi_w$. We choose a local $\OO_{F_w}$-basis $e_1,\dots,e_n$ of $\Omega^1_X(\log D)$ at $P$ and a local $\OO_{k_v}$-basis $\eta_1,\dots,\eta_d$ of $\Omega^1_Y(\log B)$ at $y$ such that $\theta_v(\eta_j) \equiv 0 \pmod{v}$ for $j \ge 2$. The matrix of $\Phi_t$ has entries in $\OO_{F_w}$, and only its first row acquires a denominator in the modified lattice, of order at most $e_w$. If $P$ does not meet $D$ at $w$, then by Section~\ref{sec:log-covers}(i) the first row vanishes modulo $\varpi_w$, so the denominator order is at most $e_w - 1$. Hence every exterior power $\bigwedge^p \Phi_t$ has $w$-adic valuation cost at most
\begin{equation}\label{eq:single-label-cost}
 e_w - 1 + \mathbf{1}_{P \text{ meets } D \text{ at } w}.
\end{equation}
Even when $P$ meets $D$ at $w$, by Section~\ref{sec:log-covers}(ii) the cost of an ordinary differential in $\Omega^1_X$ is at most $e_w - 1$. At the finitely many omitted places, bounded norms of a fixed regular map on a proper variety replace the integral frame. Finally, we apply the product formula to $\det(\Phi_t)$, viewed as a map onto its image subspace $U_t \subseteq V_y \otimes_k F$. By Section~\ref{sec:mod-lattice}(i), we have $\deg' U_t \le o(H)$ and
\[
 \sum_w (e_w - 1)\omega_w \le \Delta.
\]
Combining this with~\eqref{eq:single-label-cost}, we obtain~\eqref{eq:thm5}.
\end{proof}

We also need the following tensor variant in Sections~\ref{sec:proximities}--\ref{sec:orbifold}.

\begin{claim}[Tensor-morphism height bound]
Let
\begin{equation}\label{eq:tensor-morphism}
 M \longrightarrow \bigotimes_j \bigwedge^{r_j}\bigl(V_j \otimes \Sym^j \Omega^1_X(\log D)\bigr)
\end{equation}
be a generically nonzero morphism from a fixed line bundle $M$ on $X$, with constant finite-dimensional spaces $V_j$. Along any generic sequence $P \in (X \setminus D)(F)$ with ample height $O(H)$, $H \to \infty$, and $Z(k) = o(H)$,
\begin{equation}\label{eq:tensor-height}
 h_M(P) \le \Bigl(\sum_j j r_j\Bigr)\bigl(N_F(D,P) + \Delta\bigr) + o(H).
\end{equation}
For a single exterior power $\bigwedge^r \Omega^1_X(\log D)$, the factor $\sum_j j r_j$ improves to~$1$.
\end{claim}

\begin{proof}
Via~\eqref{eq:log-pullback}, the nonzero image of~\eqref{eq:tensor-morphism} maps into $\bigotimes_j \bigwedge^{r_j}(V_j \otimes \Sym^j \Omega^1_Y(\log B)_y \otimes_k F)$. Pair it with a nonvanishing tensor built from the small dual $k$-basis of $\Lambda_y^\vee$ (Section~\ref{sec:mod-lattice}(ii)) and fixed functionals on $V_j$, then apply the product formula with~\eqref{eq:single-label-cost} (fixed factorials add $O(1)$). Points over smaller fields follow from~\eqref{eq:base-change-N}, and loci defined over a fixed intermediate field inside $F$ follow by base enlargement as in Section~\ref{sec:subsheaf}.
\end{proof}

\subsection{The whole determinant}\label{sec:whole-det}

\begin{proof}[Proof of Theorem~\ref{thm:6}]
We choose a smooth projective resolution $\pi\colon Y \to \Sym^m X$ and a strict normal crossings divisor $B \subset Y$ containing the preimages of the diagonal and of the $D$-incidence locus, together with the complement of a birational open subset of $\pi$. Let $a\colon T \to Y$ be the normalization of $Y$ in $X^m \to \Sym^m X$, with projections $g_1, \dots, g_m \colon T \to X$. For each $i$, we have the pullback block $\Phi_{g_i, a}$ of~\eqref{eq:log-pullback}, and taking the wedge product of these $m$ blocks gives a top-degree determinant map
\[
 \det(\Phi) \colon \bigotimes_{i=1}^m g_i^*\OO_X(K_X + D) \longrightarrow a^*\OO_Y(K_Y + B).
\]
Since $g_1, \dots, g_m$ vary independently, this map is generically nonzero. We let $Z_0 \subset Y$ be the image of its interior zero locus, which is a proper closed subset. Now let $P \in (X \setminus D)(F)$ be as in Theorem~\ref{thm:6} so that its conjugate configuration lifts to $y \in (Y \setminus (B \cup Z_0))(k)$, and let $t \in T$ be an ordered lift of $y$; then the height of $\det(\Phi)$ at $t$ is
\[
 h_{K_Y+B}(y) - m h_{K_X+D}(P) + O(1).
\]

We fix a good finite place $v$ of $k$ and set $R := \prod_{w \mid v} \OO_{F_w}$, which is a free $\OO_{k_v}$-module of rank~$m$. For each $w \mid v$, we choose a local $\OO_{F_w}$-basis $e_1,\dots,e_n$ of $\Omega^1_X(\log D)$ at $P$, and we also choose a local $\OO_{k_v}$-basis $\eta_1,\dots,\eta_{mn}$ of $\Omega^1_Y(\log B)$ at $y$. By properness and regularity, the $n$ columns of $g_1^*$ have entries in $R$, and over a splitting extension of $k_v$ these local bases transport to all $m$ conjugate labels. Let $u_1,\dots,u_m$ be an $\OO_{k_v}$-basis of $R$, and let
\[
 U := (\tau_i(u_j))_{1 \le i,j \le m}
\]
be the $m \times m$ embedding matrix. Up to permutations of rows and columns, the $mn \times mn$ matrix of $\Phi$ factors as
\[
 \Phi = C \diag(U^t, \dots, U^t),
\]
where $C \in M_{mn}(\OO_{k_v})$ and the block $U^t$ is repeated $n$ times along the diagonal. Since $U^t U = (\Tr_{R/k_v}(u_i u_j))$ is the matrix of the trace pairing on $R$, we have $\ord_v(\det U^t) = \frac{1}{2} d_v$, where $d_v := \ord_v(\Disc(F/k))$. Hence the order $q_v$ of $\det(\Phi)$, counted in powers of a uniformizer of $k_v$, is
\[
 q_v = \ord_v(\det C) + \frac{n}{2} d_v.
\]

We set
\[
 b_v := \mathbf{1}_{y \text{ meets } B \text{ at } v},\qquad
 a_v := \sum_{w \mid v} f_w \mathbf{1}_{P \text{ meets } D \text{ at } w}.
\]
We claim that
\begin{equation}\label{eq:whole-det-local}
 b_v - q_v \le a_v + \Bigl(1 - \frac{n}{2}\Bigr) d_v.
\end{equation}
If $a_v + d_v \ge 1$, then~\eqref{eq:whole-det-local} holds at once since $b_v \le 1$ and $\ord_v(\det C) \ge 0$. Suppose now that $a_v = d_v = 0$. If $b_v = 0$, the claim holds since $q_v \ge 0$. If $b_v = 1$, then by Section~\ref{sec:log-covers}(i) all $mn$ columns of $\Phi$ have zero residue row modulo $v$. Since $d_v = 0$, the extension $F/k$ is unramified at $v$, so we may take the splitting extension of $k_v$ to be unramified; then $\ord_v(\det U^t) = 0$, and $U^t$ is invertible over the ring of integers of this unramified splitting extension. Hence $C$ has a zero row modulo $v$, so $\ord_v(\det C) \ge 1$ and $b_v - q_v \le 0$.

For the finitely many omitted rational primes, the bound $e_w - 1 + \ord_w(e_w)$ with $e_w \le m$ bounds the omitted contribution of the relative discriminant by $O_m(1)$, even over ramified base fields $k$ (which matters whenever $1 - n/2 < 0$). We now multiply~\eqref{eq:whole-det-local} by $\omega_v$, sum over $v$, apply Theorem~\ref{thm:3} to $(Y, B)$, and divide by $m$ to obtain~\eqref{eq:thm6}, where we shrink the tolerance of Theorem~\ref{thm:3} after we fix the comparison of ample heights.
\end{proof}

Sharpness of both slopes $\beta = 1$ (Theorem~\ref{thm:5}) and $\beta(n) = 1 - n/2$ (Theorem~\ref{thm:6}) in every dimension $n \ge 1$ and relative degree $m \ge 2$ (for both $n+2$ general hyperplanes and arbitrary smooth hypersurfaces of degree $d \ge n+2$) is proved in Appendix~\ref{app:optimality} (Section~\ref{sec:optimality}).

\section{Proximities and a many-term inequality}\label{sec:proximities}

\subsection{Two subspace bounds}\label{sec:subspace}

Let $n \ge 1$, and let $L_i$ be linear forms that span $(K^{n+1})^\vee$. For a point $P \in \PP^n(F)$ off the hyperplanes $\{L_i = 0\}$, set
\[
 \lambda_{i,w}(P) := n_w \log(\|L_i\|_w \|P\|_w / |L_i(P)|_w),
\]
where we use maximum norms and $n_w$ is the normalized local degree weight. Define
\[
 M_S(P) := \sum_{w\in S} \max_{I\text{ a basis}} \sum_{i\in I} \lambda_{i,w}(P).
\]

\begin{maintheorem}\label{thm:7}
For every $\varepsilon > 0$,
\begin{equation}\label{eq:thm7}
 M_S(P) \le (n+1+\varepsilon)h(P) + c\bigl(s(S) + \Delta\bigr) + O(Z(k)),
\end{equation}
with $c = 1$ outside a proper closed subset of $\PP^n$ and with $c = n(n+1)/2$ outside finitely many proper geometric linear subspaces. Each constant $c$ is optimal separately on $s(S)$ and on $\Delta$ within the class of spanning lists; for $\Delta$, optimality holds at every fixed exact degree $m \ge 2$.
\end{maintheorem}

For forms in general position, we invert the finitely many basis matrices to sum all proximities in~\eqref{eq:thm7}: up to a bounded error, at most $n$ terms are large at any place, and the error vanishes outside fixed primes and infinity.

\begin{claim}[Linear-series proximity bound]
Let $T$ be a smooth projective variety, geometrically integral over the chosen ground field, let $L$ be a line bundle on $T$, and let $V \subseteq H^0(T, L)$ be a fixed $r$-dimensional space of sections ($r \ge 2$) equipped with a finite list of bases. Along any generic sequence $P \in T(F)$ of ample height $O(H)$ with $s(S) + \Delta = O(H)$ and $Z(k) = o(H)$,
\begin{equation}\label{eq:lin-series}
 \sum_{w \in S} \max_I \sum_{i \in I} \lambda_{i,w}(P) \le r h_L(P) + c\bigl(s(S) + \Delta\bigr) + o(H),
\end{equation}
where $c = \binom{r}{2}$ in general, and $c = 1$ whenever the associated rational map $T \dashrightarrow \PP(V^\vee)$ has generic differential rank $r - 1$. For $r = 1$,~\eqref{eq:lin-series} holds with $c = 0$ directly by effectivity.
\end{claim}

We prove the linear-series proximity bound~\eqref{eq:lin-series} and Theorem~\ref{thm:7} (including optimality of $c = 1$ and $c = \binom{n+1}{2}$ separately on $s(S)$ and $\Delta$) in Appendix~\ref{app:proximities} (Section~\ref{sec:subspace-proof}).

\subsection{Proper intersections}\label{sec:proper-int}

Let $L$ be an ample line bundle on a smooth projective geometrically integral variety $X$, and let $D_1, \dots, D_q$ be finitely many effective nonzero Cartier divisors intersecting properly. We set
\[
 r_N := h^0(NL),\qquad
 B_i(N) := \sum_{j \ge 1} h^0(NL - j D_i),\qquad
 \beta_i := \liminf_{N \to \infty} \frac{B_i(N)}{N r_N}.
\]
Each $\beta_i$ is positive and finite: we subtract a small ample divisor for positivity, and we intersect with $L^{\dim X - 1}$ for finiteness.

\begin{claim}[Relative Autissier inequality]
Given $\varepsilon > 0$, choose $\rho > 0$ with $(1 - \rho)^{-2} < 1 + \varepsilon$, and fix $N \ge 1$ large enough that $B_i(N) \ge (1 - \rho)\beta_i N r_N$ for all $i = 1, \dots, q$. Outside a fixed proper closed subset of $X$,
\begin{equation}\label{eq:autissier}
 \sum_{i=1}^q \beta_i m_S(D_i, P) \le (1 + \varepsilon)h_L(P) + (1 + \varepsilon)\frac{r_N - 1}{2N}\bigl(s(S) + \Delta\bigr) + O(Z(k)),
\end{equation}
where $m_S(D_i, P) := \sum_{w \in S} \lambda_{D_i, w}(P)$ denotes the sum of local heights over $S$.
\end{claim}

We prove~\eqref{eq:autissier} via the Autissier filtration in Appendix~\ref{app:proximities} (Section~\ref{sec:proper-int-proof}). On $\PP^n$, we obtain $\beta_i = 1/((n+1)\deg D_i)$ from the Hilbert polynomial, while for $\sum D_i$ with strict normal crossings we already have the sharper unweighted truncated bound from Theorem~\ref{thm:5}.

\subsection{Exception-free extended \texorpdfstring{$abc$}{abc}}\label{sec:extended-abc}

Here $n \ge 2$ is the number of summands before homogenizing. Let $x_0, \dots, x_n \in F^\times$ with $x_0 + \dots + x_n = 0$, no nonempty proper subsum vanishing, and set $P := [x_0 : \dots : x_n]$, $h := h(P)$, and $C_n := \binom{n}{2}$.

At each finite place $w$ of $F$, we attach to $P$ a sorted list of orders. We subtract $\min_i \ord_w(x_i)$ from all $n+1$ valuation orders, sort the resulting nonnegative integers, and omit one zero. Since the $x_i$ sum to zero, the minimum is attained at least twice, so we obtain $0 = a_1 \le \dots \le a_n$. For any sorted list $a = (a_1, \dots, a_s)$, whether or not $a_1 = 0$, we define
\begin{equation}\label{eq:E-weight}
 E(a) := \sum_{j=1}^s \min_{1 \le i \le j} (a_j - a_i + i - 1),\qquad
 R_E := \sum_{w \text{ finite}} \omega_w E(a(w)).
\end{equation}

\begin{maintheorem}\label{thm:8}
For every $\varepsilon > 0$ and every nondegenerate tuple $x_0 + \dots + x_n = 0$ over $F$,
\begin{equation}\label{eq:thm8}
 h \le R_E + C_n \Delta + \varepsilon h + O_{m,n,\varepsilon}(Z(k)),
\end{equation}
with no geometric exceptional subset.
\end{maintheorem}

Over $k = F = \QQ$, we absorb the error term and recover Granville's extended $abc$ conjecture~\cite[pp.~3--4]{Gr}, where the weight $E(a)$ and its function-field analogue appear. For a nondegenerate sum of $n$ $S$-units equal to~$1$, from Theorem~\ref{thm:8} we obtain
\[
 h \le (C_n + \varepsilon)(s(S) + \Delta) + O(Z(k)).
\]
At a prime with a single positive order, $E(a) = \min(a_n, n - 1)$. When $n \ge 4$, the coefficient $C_n$ on ordinary reduced support need not be sharp. We prove Theorem~\ref{thm:8} in Appendix~\ref{app:proximities} (Section~\ref{sec:extended-abc-proof}) by superadditivity of $E(a)$ and normal-order valuation descent along the minimal geometric locus.

On the $(n-1)$-dimensional hyperplane $x_0 + \dots + x_n = 0$, we have three complementary $S$-unit bounds up to $O(Z(k))$:
\begin{itemize}
\item from Theorem~\ref{thm:7} on the $n+1$ coordinates (omitting one maximal coordinate at each place), we obtain $h \le (1 + \varepsilon)(s(S) + \Delta)$ off a proper closed subset, and $h \le (C_n + \varepsilon)(s(S) + \Delta)$ off finitely many linear subspaces;
\item in Theorem~\ref{thm:8}, we remove the linear-subspace exception altogether;
\item from Theorem~\ref{thm:6}, we obtain $(1 - \varepsilon)h \le s(S) + \frac{3 - n}{2}\Delta$ for generating points outside the configuration exception.
\end{itemize}

\section{Weighted contact and generalized Fermat}\label{sec:orbifold}

\subsection{A uniform orbifold inequality}\label{sec:uniform-orbifold}

Let $D = \sum_i D_i$ be a fixed reduced strict normal crossings divisor on a smooth projective geometrically integral $n$-fold $X$. For any real weights $c_i \in [0, 1]$, we set $\Theta := \sum_i (1 - c_i) D_i$. We write $e_{iw} \in \ZZ_{\ge 0}$ for the local contact orders at good finite places $w$, and we define the contact deficit
\[
 R_c(P) := \sum_{w \text{ meeting } D} \omega_w \max\Bigl(0,\, 1 - \sum_i c_i e_{iw}\Bigr).
\]
In the notation of Wu and Peng~\cite[\S 9]{WP}, $c_i$ is the discount. When $c_i > 0$, their weak unrounded defect is the same as $R_c(P)$; at a crossing where one discount is $0$, their rule still charges~$1$ even when another positive discount lowers $R_c(P)$ (for instance, orders $(1, 1)$ with discounts $(0, 1)$ have weak defect~$1$ against deficit~$0$).

\begin{claim}[Uniform real-weight orbifold inequality]
When we extend fixed heights linearly to real divisors, from Theorems~\ref{thm:5} and~\ref{thm:6} we obtain
\begin{equation}\label{eq:orbifold}
 h_{K_X + \Theta}(P) \le R_c(P) + \beta\Delta + \varepsilon h_A(P) + O(Z(k)),\qquad
 \beta = 1 \text{ or } 1 - \frac{n}{2}.
\end{equation}
Both the implicit constants and the exceptional sets do not depend on the real weights $c_i \in [0, 1]$, which we may even pick after $P$.
\end{claim}

\begin{proof}
At every contact place $w$, we have the elementary inequality
\[
 1 \;\le\; \max\Bigl(0,\, 1 - \sum_i c_i e_{iw}\Bigr) + \sum_i c_i e_{iw},
\]
while by effectivity of each $D_i$, we have $\sum_{w \text{ finite}} \omega_w e_{iw} \le h_{D_i}(P) + O(1)$. We multiply by $\omega_w$, sum over $w$, and subtract $\sum_i c_i h_{D_i}(P)$ from Theorems~\ref{thm:5} and~\ref{thm:6}. Thus we obtain~\eqref{eq:orbifold}, and we can also keep $1 - \sum_i c_i e_{iw}$ in place of its positive part.
\end{proof}

We set $c_i := 1/l_i$ with $l_i \in \ZZ_{\ge 1} \cup \{\infty\}$. Whenever $\sum_i e_{iw}/l_i \ge 1$ outside $S$ (for example, for componentwise Campana points $e_{iw} \ge l_i$), we have $R_c(P) \le s(S)$; compare~\cite{AVA,Tu}. For fixed weights such that $K_X + \Theta$ is big, we use Kodaira's lemma to subtract a small ample multiple after we enlarge the exceptional set by its support. Thus we find $a > 0$ such that
\[
 a h_A(P) + \Bigl(\frac{n}{2} - 1\Bigr)\Delta \le s(S) + O(Z(k))
 \qquad\text{or}\qquad
 a h_A(P) \le s(S) + \Delta + O(Z(k))
\]
in the configuration and point scopes, respectively. When $k$, $F$, and $S$ are fixed, we then obtain finiteness outside the exceptional set from Northcott's theorem; a height bound with varying field does not give finiteness on its own.

If we keep $R_c(P)$, then $\beta = 1 - n/2$ is optimal for three independent weight-$1$ hyperplanes on $\PP^n$ plus any fixed strict normal crossings boundary (three points when $n = 1$), and $\beta = 1$ is optimal for $n+2$ general weight-$1$ hyperplanes plus such terms. Indeed, when we adjoin a component of weight $1 - c_0$, we raise $R_c$ at a new contact by at most $(1 - c_0)$ times the order, and never at an old contact. Since the height of the added divisor absorbs this increase, Section~\ref{sec:optimality} applies.

\subsection{Moving powerful values}\label{sec:moving-forms}

We set $X := \PP^1 \times \prod_i \PP^{d_i}$, with $\{\infty\}$ on $\PP^1$ and the universal evaluation divisors $E_i := \{f_i(x) = 0\}$ of nonzero binary forms $f_i$ of degrees $d_i \ge 1$. At every zero of $f_i(x)$, the partial derivatives in the coefficients of $f_i$ give a nonzero tangent functional, so $\{\infty\}$ and the $E_i$ meet transversely. At each place $w$, we define the primitive evaluation order of $f_i(x)$ to be $\ord_w(f_i(x))$ minus the least coefficient order of $f_i$ and minus $d_i$ times the least coordinate order of $x$, so we need no global principal-ideal hypothesis. We write $H_i := h([f_i])$ for the projective height of the coefficients of $f_i$, we set $b := \sum_i d_i$, we let $c_\infty \in [0, 1]$ be the discount at $\infty$, and we set $a := \sum_i d_i(1 - c_i) - 1 - c_\infty$. We work with finite points $x$ such that $f_i(x) \neq 0$ for all $i$.

Since $K_X$ has multidegree $(-2, -(d_i + 1))$ and $E_i$ has bidegree $(d_i, 1)$ on $\PP^1 \times \PP^{d_i}$, the divisor $K_X + \Theta$ has multidegree $(a, -d_i - c_i)$. Since $\dim X = b + 1$, from~\eqref{eq:orbifold} we obtain
\begin{equation}\label{eq:moving-joint}
 (a - \varepsilon)h(x) + \frac{b-1}{2}\Delta \le R_c + \sum_i (d_i + c_i + \varepsilon)H_i + O(Z(k))
\end{equation}
outside the joint configuration exception whenever $F = k(x, ([f_i])_i)$ has exact relative degree $m \ge 2$, with no root-separation hypothesis. Outside a proper closed subset of $X$ itself, we have the same bound with $+\Delta$ on the right and no $\Delta$ on the left. For instance, for one moving cubic with squarefull primitive values and $S$-integral $x$ ($c_1 = 1/2$, $c_\infty = 0$), integrality removes contact at $\infty$ outside $S$, so we obtain $(1/2 - \varepsilon)h(x) + \Delta \le s(S) + (7/2 + \varepsilon)H_1 + O(Z(k))$ in the joint configuration scope.

For squarefree forms with no pairwise common roots and no root at $\infty$, we have two more scopes.

\begin{claim}[Fixed and uniformly varying squarefree forms]
For fixed squarefree forms $f_i$ over $K$ with no common roots and no root at $\infty$, we have
\begin{equation}\label{eq:fixed-forms}
 (a - \varepsilon)h(x) \le R_c + \Delta + O(Z(k))
\end{equation}
for all $x \in F$ with $f_i(x) \neq 0$, since finitely many exceptions on $\PP^1$ have bounded height. For generic conjugates of $x$ of exact relative degree $m \ge 2$, we may replace $\Delta$ by $\Delta/2$. When the forms $f_i$ vary over all such tuples of fixed degrees $d_i$,~\eqref{eq:fixed-forms} holds uniformly with an extra term $O_{d_i, m, \varepsilon}(\sum_i H_i)$.
\end{claim}

We prove the varying squarefree-form bound by induction on the coefficient space in Appendix~\ref{app:orbifold} (Section~\ref{sec:moving-forms-proof}).

\subsection{Powered points on a hyperplane}\label{sec:powered}

Let $T_i := A_i x_i^{p_i}$ ($1 \le i \le N$, $N \ge 3$) be nonzero elements of $F$ with $\sum_{i=1}^N T_i = 0$ and integers $p_i \ge 2$. We set $H := h([T_1:\dots:T_N])$, $h_c := h([A_1:\dots:A_N])$, and $g := 1 - \sum_{i=1}^N 1/p_i$. In $\PP^{N-1}$, the sum hyperplane has dimension $N - 2$, canonical class $\OO(-(N-1))$, and $N$ coordinate hyperplanes in general position. We write $e_{iw} \in \ZZ_{\ge 0}$ for the normalized term orders (after we subtract $\min_j \ord_w(T_j)$) and set $c_i := 1/p_i$; from~\eqref{eq:orbifold} we obtain
\begin{equation}\label{eq:powered-hyperplane}
 (g - \eta)H \le R_c + \beta\Delta + O_{m,N,\eta}(Z(k)),\qquad
 \beta = 1 \text{ or } 1 - \frac{N-2}{2}.
\end{equation}
In the second case, the generating point is the powered tuple $[T_i]$; when $N = 3$ and $\beta = 1$, there is no point exception. At fixed $N$, the positive values of $g$ are bounded away from~$0$: otherwise a subsequence would have each $p_i$ constant or tending to $\infty$, so the constant reciprocals would sum to~$1$ from below. For $N = 3$, we check $(2, 3)$, $(2, 4)$, and $(3, 3)$ directly and see that the least positive gap is $g = 1/42$, at $(2, 3, 7)$ (Figure~\ref{fig:fermat-gap}). We choose $\eta > 0$ uniformly so that $(1 + \varepsilon)(g - \eta) \ge g$; thus we place $gH$ on the left and $(1 + \varepsilon)(R_c + \beta\Delta)$ on the right while preserving the sign of $\beta$ even when $\beta < 0$.

\begin{figure}[t!]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\scriptsize, >=Stealth]
  \definecolor{newdark}{RGB}{14,88,46}
  \definecolor{priorpale}{RGB}{204,236,214}
  \definecolor{navy}{RGB}{24,68,122}
  \definecolor{barred}{RGB}{182,36,36}
  \definecolor{softred}{RGB}{246,216,216}

  \node[anchor=west, font=\footnotesize\bfseries] at (0.0, 4.34) {Generalized Fermat triples $A x^p + B y^q = C z^r$: hyperbolic gap $g \ge 1/42$ and sharp slopes (\S\ref{sec:powered} and \S\ref{sec:unit-lifting})};

  \fill[softred!70] (2.0, 0.78) rectangle (6.8, 3.42);
  \fill[priorpale!75] (6.99, 0.78) rectangle (14.8, 3.42);
  \draw[black!55, dashed, thick] (6.8, 0.78) -- (6.8, 3.42);
  \draw[newdark, very thick] (6.99, 0.78) -- (6.99, 3.42);
  \draw[thick] (2.0, 0.78) rectangle (14.8, 3.42);
  \draw[->, thick] (14.8, 0.78) -- (15.1, 0.78);

  \foreach \lbl/\x in {$0$/6.8, $0.25$/8.8, $0.50$/10.8, $0.75$/12.8, $1.00$/14.8} {
    \draw[thick] (\x, 0.78) -- (\x, 0.64);
    \node[anchor=north, font=\fontsize{6.0}{6.8}\selectfont] at (\x, 0.60) {\lbl};
  }
  \node[anchor=north, font=\fontsize{5.8}{6.6}\selectfont, text=barred!85!black] at (4.4, 0.60) {$g \le 0$};
  \node[anchor=south, fill=white, draw=newdark, rounded corners=1.5pt, inner sep=1.8pt, font=\fontsize{5.6}{6.4}\selectfont\bfseries, text=newdark] at (7.0, 3.54) {min gap $g = 1/42$ at $(2,3,7)$};

  \node[align=center, font=\fontsize{6.0}{6.9}\selectfont\bfseries, text=barred!85!black] at (4.4, 2.12) {Non-hyperbolic (excluded)\\$g = 1 - \frac{1}{p}-\frac{1}{q}-\frac{1}{r} \le 0$\\(spherical / Euclidean)};

  \node[anchor=west, draw=navy, thick, rounded corners=2pt, fill=white, text width=7.08cm, align=left, inner sep=4.0pt, font=\fontsize{5.65}{6.5}\selectfont] at (7.25, 2.74) {
    \textbf{Unrestricted primitive triples:} $(g-\eta)H \le R_c + \mathbf{1}\cdot\Delta + O(Z(k))$\\
    Slope $\mathbf{\beta = 1}$ necessary in every $m \ge 2$ ($\alpha^m = 2^p(\alpha-1)$).
  };

  \node[anchor=west, draw=newdark, very thick, rounded corners=2pt, fill=white, text width=7.08cm, align=left, inner sep=4.0pt, font=\fontsize{5.65}{6.5}\selectfont] at (7.25, 1.46) {
    \textbf{Generic conjugates ($\Sym^m \PP^1$):} $(g-\eta)H \le R_c + \mathbf{\tfrac{1}{2}}\Delta + O(Z(k))$\\
    Slope $\mathbf{\beta = 1/2}$ necessary in every $m \ge 2$ ($x = z^{m-1}$, \mbox{$G - tQ = 0$}).
  };

  \node[anchor=north, font=\fontsize{6.0}{6.8}\selectfont, text=black!75] at (8.4, 0.14) {Hyperbolic gap $g = 1 - 1/p - 1/q - 1/r$ (linear scale on $[0,1]$)};
\end{tikzpicture}%
}
\caption{Hyperbolic generalized Fermat gap $g = 1 - 1/p - 1/q - 1/r \ge 1/42$ (green region; non-hyperbolic $g \le 0$ excluded in red) together with the two optimal discriminant slopes $\beta = 1$ (unrestricted primitive triples) and $\beta = 1/2$ (generic conjugate triples) established for every exact relative degree $m \ge 2$ in Section~\ref{sec:unit-lifting}.}\label{fig:fermat-gap}
\end{figure}

We place in $S$ all finite places where the orders $\ord_w(A_i)$ are not all equal, together with all other finite places where $\min_i p_i\ord_w(x_i)$ is not divisible by $\lcm_i p_i$. Outside $S$, every positive normalized order satisfies $e_{iw} \ge p_i$, so we have $R_c \le s(S)$, while places of unequal coefficient orders have mass at most $N h_c$. For a primitive integral tuple $(x_i)$ ($\min_j \ord_w(x_j) = 0$ at every finite $w$), divisibility holds automatically and $e_{iw} \ge p_i\ord_w(x_i) - (\max_j \ord_w(A_j) - \min_j \ord_w(A_j))$. When we sum via $\sum_{w \text{ finite}} \omega_w e_{iw} \le H$, we obtain
\begin{equation}\label{eq:prim-exp}
 p_i \sum_{w \text{ finite}} \omega_w \ord_w(x_i) \le H + N h_c,\qquad
 p_i \le \frac{D_F(H + N h_c)}{\log 2} \quad\text{if } x_i \text{ is a nonunit},
\end{equation}
since any positive finite valuation contributes at least $(\log 2)/D_F$.

For longer nondegenerate sums (with no proper zero subsum), we set $n := N - 1$. When we subtract weighted order sums via the product formula from Theorem~\ref{thm:8}, we obtain everywhere
\begin{equation}\label{eq:powered-ext-abc}
 \Bigl(1 - (n - 1)\sum_{i=1}^N \frac{1}{p_i} - \eta\Bigr)H
 \le C_n \Delta + \sum_w \omega_w \max\Bigl(0,\, E(a(w)) - (n - 1)\sum_{i=1}^N \frac{e_{iw}}{p_i}\Bigr) + O(Z(k)).
\end{equation}
Since every positive term in $E$ is at most $n - 1$, we bound the local sum by $C_n s(S)$ under componentwise fullness outside $S$; thus we obtain a sharper exponent threshold than if we charged $C_n$ at every contact.

\begin{claim}[Common-exponent bound]
Suppose $p_1 = \dots = p_N = p$ in a nondegenerate sum $\sum_{i=1}^N A_i x_i^p = 0$ over $F$ with $[F:k] \le m$. If at least one ratio $x_i/x_j$ is not a root of unity, then
\[
 p \ll_{m,N} B(k)\bigl(Z(k) + h_c\bigr),
\]
with $B(k) = 1$ for abelian $k$~\cite[Theorem~1.1]{AZ}, and $B(k) = D_k(\log(3 D_k)/\log\log(5 D_k))^3$ for general $k$~\cite{Vou}.
\end{claim}

In Appendix~\ref{app:orbifold} (Sections~\ref{sec:powered-proof}--\ref{sec:unit-lifting}), we prove the common-exponent bound, the unit-lifting criterion for generalized Fermat fibres, and the two primitive-power families showing that slopes $\beta = 1$ and $\beta = 1/2$ are needed in every degree $m \ge 2$.

All arithmetic theorems in Sections~\ref{sec:compact}--\ref{sec:orbifold} use the comparison inputs of Sections~\ref{sec:comp-assumptions} and~\ref{sec:comp-inputs}, or for bounded-degree base fields directly~\cite[Theorem~A]{V} by Remark~\ref{rem:bounded-deg}. Notice that a base cost with an unspecified tolerance-dependent constant does not force a fixed numerical slope on $\delta_k$.

\section{Discussion}\label{sec:discussion}

Once we separate the base-field cost $Z(k)$ from the relative root discriminant $\Delta = \delta_F - \delta_k$, we retain the classical slope $\beta = 1$ in point-scope height inequalities on $X$ (Theorem~\ref{thm:5}). When we wedge all $m$ conjugate log-cotangent blocks on $\Sym^m X$ ($m \ge 2$), we introduce the trace-form determinant $(\Disc(F/k))^{n/2}$ and obtain the sharp slope $\beta(n) = 1 - n/2$ (Theorem~\ref{thm:6}). Thus $\Delta$ is absent from~\eqref{eq:thm6} when $n = 2$, whereas its coefficient is negative for $n \ge 3$ and moves $\Delta$ to the left-hand side. With the greedy normal-order valuation estimate of Section~\ref{sec:extended-abc-proof}, we remove the geometric exceptional locus from Granville's extended $abc$ inequality (Theorem~\ref{thm:8}), and from linear weight combinations in Section~\ref{sec:orbifold}, we obtain uniform real-weight orbifold bounds together with sharp generalized Fermat tests.

In the companion articles of this five-paper series, we treat characteristic-zero curve obstructions for the optimal five-term $abc$ constant, ruling projections, relative Szpiro and Faltings heights, and an independent six-exponential rational $abc$ bound. Within the scope of the present paper, we highlight three open questions:

\begin{openquestion}[Optimal varying-base field cost]\label{oq:field-cost}
Does every number field $k$ admit a varying-base compact comparison~\eqref{eq:thm1} with base cost $Z(k) \ll \mathrm{poly}(u_k) E_k$? More concretely, can ring-change transport eliminate the power-law factor $D_k^{3/7}$ in~\eqref{eq:Z-specializations} for non-solvable Galois towers?
\end{openquestion}

\begin{openquestion}[Fixed finite-weight orbifold optimality]\label{oq:orbifold-opt}
In Section~\ref{sec:uniform-orbifold}, we prove sharpness of the signed slope $1 - n/2$ when three independent weight-$1$ hyperplanes are present, and in Section~\ref{sec:unit-lifting} we prove sharpness of both slopes $1$ and $1/2$ for primitive generalized Fermat triples. For an arbitrary orbifold pair $(X, \Theta)$ with fixed finite weights $l_i < \infty$ and big $K_X + \Theta$, is the slope $1 - n/2$ on $\Sym^m X$ still optimal without weight-$1$ components?
\end{openquestion}

\begin{openquestion}[Moving-coefficient sharpness for powerful values]\label{oq:moving-coeff}
In the moving-binary-form inequality~\eqref{eq:moving-joint}, the coefficient heights $H_i$ enter with explicit weights $d_i + c_i + \varepsilon$ alongside the signed relative discriminant term $\frac{b-1}{2}\Delta$. What are the sharp moving-coefficient slopes on $H_i$ for squarefull and $l$-full primitive values of binary forms of degree $d_i \ge 3$?
\end{openquestion}

\appendix

\section{Proof of \texorpdfstring{Theorems~\ref{thm:1} and~\ref{thm:2}}{Theorems 1 and 2} via lattice probes and Kummer transport}\label{app:compact-proof}

\subsection{Field-uniform comparison inputs}\label{sec:comp-inputs}

Because our transport matrices live over totally imaginary fields of unbounded degree, we record the four field-uniform inputs and the degree-cap adjustment extracted from~\cite{ACH,W,V} (the local proof parameters $m_*, \zeta, q, \gamma, n, b_*$, $X, M_0, \nu, r, D, T_*$, and $l, M, f, N$ cited in items~(2) and~(4) are defined in Sections~\ref{sec:probes}--\ref{sec:ring-change}):
\begin{enumerate}[label=(\arabic*)]
\item \emph{Field-uniform tensor comparison.} Let $K$ be any totally imaginary number field with normalized weights $n_v := [K_v:\QQ_{v_0}]/[K:\QQ]$ (where $v_0$ is the rational place below $v$), and let $F_v$ denote the Euclidean norm for $v \mid \infty$ and the maximum norm for $v \nmid \infty$. By~\cite[\S A.1 and Theorem~A.1(1)--(3), p.~6]{ACH} (equivalently~\cite[Theorem~9.1]{W}), there exist a single geometric tensor functional $\HH$ on placed tensors over $K$, independent of $\theta > 0$, together with Borel probability measures on local functionals $P_v$ over $K_v$ for each $\theta > 0$ satisfying three axioms:
\begin{itemize}
\item[(i)] $\HH(\lambda X) = \HH(X)$ for $\lambda \in K^\times$, $\HH(X \otimes Y) = \HH(X) + \HH(Y)$, $\HH$ is nonincreasing under tensor restrictions, and direct sums on a set $S$ obey the direct-sum rule $\soft_{W(S)}$ of~\cite{ACH,W};
\item[(ii)] every supported $P_v$ satisfies $P_v(X \otimes Y) = P_v(X) + P_v(Y)$ and $P_v(a) = \theta\log|a|_v$, is nonincreasing under restrictions of operator norm $\le 1$, and obeys $\soft_{W(S)}$ at finite places and $\soft_{W(S)+\theta/2}$ at infinity;
\item[(iii)] for every nonzero placed tensor $X$ over $K$, we have $P_v(X) \le \HH(X) + \theta\log F_v(X)$ on the support and $\sum_v n_v\bigl(\mathbb{E}P_v(X) - \HH(X)\bigr) \ge 0$.
\end{itemize}

\item \emph{Field-uniform placewise choice.} Let $X \neq 0$ be a placed tensor over $K$ on a point set of width $w > 0$. Suppose at each place $v$ we choose a splitting $X = E_v + Y_v$ ($E_v \neq 0$) from a finite list over $K$ such that
\[
 \sum_v n_v \log F_v(E_v) \le -\sigma h,\qquad
 \max\Bigl\{\sum_v n_v \log^+ F_v(E_v),\, \sum_v n_v \log^+ F_v(Y_v)\Bigr\} \le 10 h,
\]
with $h > 2\log(2)/\sigma$ and $\sigma > 0$. Then~\cite[Proposition~9.3]{W} yields, for $\alpha := \sigma/(2(\sigma + 20))$,
\[
 \HH(X) \le \max_v \HH(Y_v) + w\log\frac{3}{2^\alpha - 1}.
\]
As noted before~\cite[Proposition~9.3]{W}, the error term $w\log(3/(2^\alpha - 1))$ depends solely on $w$ and $\sigma$, not on $K$ or the list size. Combining it with the unit entropy margin $m_*(\HH(U') - \HH(U)) < 1$ gives the field-independent constant
\[
 L_c := 1 + w\log\frac{3}{2^{\alpha_0} - 1},\qquad
 \alpha_0 := \frac{\zeta}{4(\zeta/2 + 20)},
\]
used in~\eqref{eq:final-contradiction}.

\item \emph{Residue-field approximation at split primes.} Fix $K$ totally imaginary, a finite collection $\mathcal{T}$ of nonzero placed tensors over $K$, and constants $W_0, D_0 > 0$ large enough to cover $\mathcal{T}$ and all formats and placements used in the fixed finite calculation. Along any sequence of primes $p \to \infty$ equipped with unramified places $v \mid p$ of residue field $\FF_p$,~\cite[Proposition~9.4]{W} provides functionals $H_p$ on placed tensors over $\FF_p$ of width $\le W_0$ and at most $p^{D_0}$ entries such that $H_p(\bar X) = \HH(X) + o(1)$ for every $X \in \mathcal{T}$, while respecting tensor products, restrictions, direct sums, and matrix rank up to $o(1)$. By~\cite[Corollary~10.3]{W}, $H_p$ also satisfies joint convexity, copying, and the rectangle bound $H_p(X) \le \ell\log r_h + t\log r_v + o(1)$. In the proof of~\cite[Proposition~9.4]{W} and the remark following it (p.~45), the lower bound $n_v \ge 1/[K:\QQ]$ enters only after $K$ and $\mathcal{T}$ are fixed; thus the convergence rate as $p \to \infty$ may depend on $[K:\QQ]$ without disturbing any threshold chosen beforehand.

\item \emph{Relaxation of the auxiliary degree cap.} Over $\QQ$,~\cite[Theorem~3.1]{V} requires $T \le 2H$ and $\log r \le H$, while~\cite[Proposition~4.1]{V} requires $\log D \le H$. Once $(k, y, H)$ is fixed, we may let $T \in T_*\ZZ_{\ge 1}$ grow arbitrarily subject only to $\log(rD) = o(TH)$ as $T \to \infty$. Every step of~\cite[\S\S 4--5]{V} holds under this weaker hypothesis:
\begin{itemize}
\item[(a)] $q = \lfloor T/(\gamma n)\rfloor$ satisfies $\gamma n q \le T \le 2\gamma n q$ and $b_* = \lfloor \exp(-10X)T\rfloor$ is linear in $T$, so all probe heights, transport heights, and the congruence bound $b_*\log l \ge \frac{1}{2}\exp(-410X)TH$ scale homogeneously in $h := TH$;
\item[(b)] in~\cite[\S 5.2]{V}, the hypotheses $\log r, \log D \le H$ serve solely to bound the archimedean norm-conversion cost $\frac{1}{2}\log(N D^{4n} r^2) = O(X + n\log D + \log r)$ by $TH$, which already holds once $\log(rD) = o(TH)$. For a fixed instance, $r \le (MT+1)^f$, the box factors of $D$ are fixed before $T$, and the interpolation blocks have size $M_0\nu = O_{\mathrm{instance}}(T)$. Hence $\log(rD) = O_{\mathrm{instance}}(1 + \log T) = o(TH)$;
\item[(c)] the limit $p \to \infty$ in~\cite[Proposition~9.4]{W} is taken after $K, T, r, D$ are fixed;
\item[(d)] $T$ and $H$ cancel identically in Section~\ref{sec:matrix-comp}.
\end{itemize}
\end{enumerate}

\subsection{A lattice estimate}\label{sec:lattice}

Let $I$ be a fractional ideal of a number field $L$ of degree $D_L = [L:\QQ]$, and let $(R_\tau)_{\tau \colon L \hookrightarrow \CC}$ be conjugation-compatible positive radii with $\prod_\tau R_\tau = NI$. We write $\house(\alpha) := \max_\tau |\tau(\alpha)|$ for $\alpha \in L$. Let $\Lambda(I, R) \subset \RR^{D_L}$ denote the Minkowski lattice of $I$ rescaled by dividing each $\tau$-coordinate by $R_\tau$, with the usual $\sqrt{2}$ factors on the real and imaginary parts of complex conjugate pairs.

\begin{claim}
The covering radius $C$ of $\Lambda = \Lambda(I, R)$ satisfies $C \ll D_L\exp(\delta_L)$ in both the Euclidean and maximum norms. Moreover:
\begin{enumerate}[label=(\roman*)]
\item $\Lambda$ is generated by $O(D_L^2\log(2D_L))$ vectors of Euclidean norm at most $3C$, independently of $\disc L$;
\item $\OO_L$ contains a primitive element $\alpha$ of $L/\QQ$ with $\log\house(\alpha) = O(E_L)$;
\item in the unscaled ring $\OO_L$, a boundary strip of relative thickness $t$ around the house ball $\{x \in \OO_L : \house(x) \le R\}$ occupies a fraction $O(\min(1, D_L(t + C/R)))$ of the ball, and the same bound sums over coordinates on finite products.
\end{enumerate}
\end{claim}

\begin{proof}
By trace duality, the Euclidean dual $\Lambda^\vee$ consists of the conjugated embeddings of $\mathfrak{D}_L^{-1} I^{-1}$ scaled by $R_\tau$. Every nonzero $y \in \mathfrak{D}_L^{-1} I^{-1}$ satisfies $|\Norm(y)| \ge (|\disc L|\,NI)^{-1}$, so by the AM--GM inequality we have
\[
 \lambda_1(\Lambda^\vee) \;\ge\; \sqrt{D_L}\exp(-\delta_L).
\]
By Euclidean transference~\cite[Theorem~1.1]{ASD}, we have $C \ll D_L / \lambda_1(\Lambda^\vee) \ll D_L\exp(\delta_L)$ in the Euclidean norm, and hence in the maximum norm as well.

For~(i), we divide any segment $[0, x]$ into steps of length $\le C$ and round each endpoint to $\Lambda$ within distance $C$; thus we see that $\Lambda$ is generated by $\{v \in \Lambda : \|v\|_2 \le 3C\}$. If $v_1, \dots, v_{D_L}$ attain the successive minima of $\Lambda$, then by Minkowski's second theorem we have
\[
 [\Lambda : \textstyle\sum_{j=1}^{D_L} \ZZ v_j] \;\le\; \frac{2^{D_L}}{\operatorname{vol}(B_{D_L})}.
\]
Each generator of length $\le 3C$ that we adjoin outside the current sublattice lowers this index by at least a factor of~$2$, so $O(D_L^2\log(2D_L))$ generators are enough.

For~(ii), we choose conjugation-compatible targets in $\CC^{D_L}$ of modulus $O(D_L C)$ that are separated pairwise by more than $2C$, and we round them to $\OO_L$ within distance $C$. The resulting element $\alpha \in \OO_L$ has distinct Galois conjugates and satisfies $\log\house(\alpha) = O(\log(2D_L) + \delta_L) = O(E_L)$.

For~(iii), the Voronoi cells of points in the strip of relative thickness $t$ lie inside the $C$-enlarged strip, whereas the Voronoi cells of all points in the ball cover the inner ball of radius $R - C$. When we compare volumes in $\RR^{D_L}$, we obtain the strip fraction $O(\min(1, D_L(t + C/R)))$, and by a union bound we extend this bound to finite products.
\end{proof}

\subsection{Integral probes}\label{sec:probes}

Throughout Sections~\ref{sec:probes}--\ref{sec:cyclic-steps}, we use the letters $k_0$ (digit count), $n$ (channel count), $D$ (matrix size), and $p$ (split certificate prime) locally for the proof of Theorems~\ref{thm:1} and~\ref{thm:2}. Since~\eqref{eq:thm1} is trivial when $\dim Y = 0$, we assume that $\dim Y \ge 1$ and argue by contradiction. We pick an integer $j \ge 1$ with $j\xi > 2$. By~\cite[Proposition~13.3]{V}, we find an integer $c \ge 1$ such that the twist $c(A - j K_Y)$ has the required global sections at all sufficiently large primes.

Let $Y_1, Y_2$ be the two projective blocks from~\cite[Appendix~B]{V}, with coordinate counts $a_1, a_2$ and heights $h_1, h_2$; then $h_1 - h_2$ is the twist height up to $O(1)$. Suppose that~\eqref{eq:thm1} fails along a sequence of points $y \in Y(k)$, even with arbitrarily large multiples of $\Lambda$ as the additive constant. When we compare ample heights, we find $\gamma_0 > 0$ such that
\[
 h_0 := h_1 + h_2,\qquad
 \frac{h_0}{\Lambda} \to \infty,\qquad
 h_1 - h_2 \le -\gamma_0 h_0.
\]
We fix the open chart $U_0 \subset Y$ below before we choose the sequence. For Theorem~\ref{thm:2}, we replace $\Lambda$ by the candidate field cost and view $y$ as a point over the containing field $M \supseteq k$.

Let $s \ge 2$ be the Witt length, $T_0$ the section period, $\ell \ge 2$ the multiplicity parameter, and $U_0 \subset Y$ the open chart from~\cite[Proposition~B.2]{V} on which every coordinate is nonzero. We fix $0 < \delta < \min(1, \gamma_0/4)$ and a small rational $\rho > 0$ such that $(\ell + \rho)(a_i - 1) \le c_i$, where
\[
 c_1 := a_1\ell + 1 + \delta,\qquad
 c_2 := a_2\ell - 1 + \delta.
\]
By~\cite[Proposition~B.2]{V}, we find a positive integer $T_*$ divisible by $T_0$ with $\rho T_* \in \ZZ$ such that, for every sufficiently large prime $p$, the excluded locus is cut out by a nonzero polynomial of bounded degree in the chart parameters. We set $P := p^{s-1}$ and take $T \in T_* \ZZ_{\ge 1}$. Suppose that $y$ avoids the excluded locus at $p$. For each choice $\alpha$ of one coordinate per block, the witnesses of~\cite[Proposition~B.2]{V} share a common nonzero value at $y$, and they match jets on the open multicone through weight $\rho TP$, where Witt slot $h$ has weight $p^h$. Their multidegrees satisfy $\deg_i \le c_i TP$, and they are divisible by the $(\ell + 3\rho)TP$-th power of the product of all nonchosen base coordinates.

We exhaust $\overline{\QQ}$ by finite normal extensions of $\QQ$, and we let $p$ run through increasing rational primes that split completely in these extensions with compatible reductions. We claim that the chart points that eventually fail every exclusion test lie on one proper hypersurface. Indeed, if not, then a basis of monomials of bounded degree evaluated at finitely many such points gives a nonzero determinant that survives all sufficiently late reductions, which contradicts the existence of a nonzero excluding polynomial. When we take norms down to $\QQ$ and use that $U_0$ is dominant, we see that every point outside this proper closed subset passes at arbitrarily large split primes. This remains valid after we adjoin any fixed finite extension for that instance, and we need no simultaneous success across independent targets.

Next, we lift the projective coordinates of $y \in Y(k)$ to integral digits. On block $i \in \{1, 2\}$, we set $I := (\sum_j y_j \OO_k)^{-1}$ and $R_\tau := \exp(h_i)/\max_j |\tau(y_j)|$, so that $\prod_\tau R_\tau = NI$. When we round near $2C R_\tau$ as in Section~\ref{sec:lattice}, we obtain integral coordinates $\tilde y_j \in \OO_k$ with
\[
 \max_j |\tau(\tilde y_j)| \in [C\exp(h_i),\, 3C\exp(h_i)].
\]
We fix a large integer $k_0$ and set
\[
 b := \lceil\exp(h_0/k_0)\rceil,\qquad
 l_i := 1 + \lfloor k_0 h_i/h_0\rfloor \qquad (i = 1, 2).
\]
We reduce iteratively modulo $b\OO_k$, again by Section~\ref{sec:lattice}; summing the geometric series, we see that the log house of the top digit is at most $h_0/k_0 + O(E_k)$.

We now treat $b$ and all the digits as independent variables, so we obtain a vector $z_*$ of length $f = O(k_0)$ and coordinate polynomials $g(w) = \sum_{j < l_i} w_j w_{\mathrm{base}}^j$ with distinct digit variables for distinct coordinates. We define
\begin{align*}
 q_\alpha &:= \prod_{\text{nonchosen}} g, &
 d_q &:= \sum_{i=1}^2 (a_i - 1) l_i, &
 M &:= \sum_{i=1}^2 c_i l_i,\\
 J &:= \rho T, &
 R_\alpha &:= q_\alpha^{\ell T + J}, &
 L &:= \lfloor M T \rfloor - (\ell T + J) d_q + J.
\end{align*}
Let $S_{z,\alpha}$ be the full probe matrix. Its rows are indexed by pairs $(\alpha', I)$ with $|I| \le L$ over all alternatives $\alpha'$, and its columns by multi-indices $J'$ with $|J'| \le J$. The only nonzero row block is $\alpha' = \alpha$, where the $(I, J')$-entry is
\[
 [u^{J'}] R_\alpha(z+u)(z+u)^I.
\]
We evaluate $S_{z,\alpha}$ at $z = z_*$ and retain the columns with $|J'| \le \lfloor J/2\rfloor$, so we obtain an $r \times d$ matrix $S_\alpha$. Since $L \ge J$ and every unit has a formal Taylor inverse, $S_\alpha$ has full column rank, and by a direct count of monomials we have $\log(r/d) = O(k_0\log(2k_0))$.

We set
\[
 B_0 := c_1 + c_2 + 1,\qquad
 H := B_0 h_0,\qquad
 \zeta := \frac{\gamma_0}{2 B_0},
\]
and we shrink $\gamma_0 > 0$ if needed. At each place $v$, we choose $\alpha$ so that in each block we omit a coordinate of maximal $v$-adic absolute value; then $\sum_v n_v \log |q_\alpha(z_*)|_v = -h_0$. When we divide $S_\alpha$ by $q_\alpha(z_*)^{\ell T}$, the result is still integral, since at most $J$ factors receive nonconstant increments. The quotient polynomial has degree $\le T(M - \ell d_q + \rho)$ and coefficient sum $\le \exp(O_{k_0}(T))$, so at every archimedean embedding its log norm divided by $T$ is at most
\[
 (\ell + 1 + \delta)h_1 + (\ell - 1 + \delta)h_2 + (2\ell + 2\delta + \rho)\frac{h_0}{k_0} + O(k_0 E_k) + O_{k_0}(1).
\]
When we restore $q_\alpha(z_*)^{\ell T}$, we subtract $\ell h_0$ from the leading terms, and we have
\[
 (\ell + 1 + \delta)h_1 + (\ell - 1 + \delta)h_2 - \ell h_0 = h_1 - h_2 + \delta h_0 \le -(\gamma_0 - \delta)h_0,
\]
where $\gamma_0 - \delta > 3\gamma_0/4$. In maximum entry norms, we therefore obtain
\begin{equation}\label{eq:probe-bounds}
 \sum_v n_v \min_\alpha \log\|S_\alpha\|_v \le -\zeta T H,\qquad
 \log\house(S_\alpha) \le 3 T H,
\end{equation}
provided we choose $k_0$ large first and then $h_0/\Lambda$ large, since either tower cost dominates $E_k$.

\subsection{Auxiliary probes and the certificate}\label{sec:aux-probes}

We fix the parameters in the following order. First we take $B$ large, and then $k_0$ large. Next we pick a power of two $Q \ge \max(2,f)$, where $Q$ bounds $f$ over all digit lengths allowed by $k_0$; then we take a sufficiently large multiple $n$ of $Q^2$, and we set $X := nB$ and $b_* := \lfloor\exp(-10X)T\rfloor$. After this, we fix the field and the target with $H/\Lambda$ large, we choose a sufficiently large multiple $T \in T_*\ZZ_{\ge 1}$, and we take arbitrarily late split primes $p$.

We choose $\lceil\exp(901X)\rceil$ distinct rational primes $l$ in the range
\[
 \exp(-400X)H \le \log l \le \exp(-399X)H
\]
that avoid bad charts, poles, and failed nonvanishing conditions. To see that enough primes remain, we recall that in the proof of~\cite[Proposition~B.2, pp.~102--104]{V}, the chart retraction writes both projective blocks as fixed polynomial tuples in the chart parameters multiplied by two scalars. These parameters, scalars, and nonvanishing conditions have heights $O(1 + h_0 + E_k)$, so the excluded primes satisfy $\sum_{l\text{ bad}} \log l = O(D_k(H + E_k))$. Since $\log D_k = o(H)$ for fixed $X$, by the prime number theorem we obtain all $\lceil\exp(901X)\rceil$ primes $l$.

We fix such a prime $l$. By Section~\ref{sec:lattice}, we lift the chart parameters and the scalars simultaneously modulo $l^s$ at all places above $l$. We clear fixed denominators, evaluate the integral polynomial tuples, and multiply by the lifted scalars; by reduction, the resulting point lies on the open multicone chart. We lift the base $b$ and all digits of positive index modulo $l^s$ in the same way, and we solve for the zeroth digits from the exact coordinate identities. Thus we obtain $z_l \equiv z_* \pmod{l^s}$ with
\[
 \log\house(z_l) = O\bigl(k_0(\log l + E_k) + \log(2k_0)\bigr) \le \exp(-390X)H.
\]

We fix a distinguished alternative~$1$. For every $\alpha \neq 1$, we define the auxiliary probe
\begin{equation}\label{eq:aux-probe}
 D_{l,\alpha} := (S_{z_l,1} - S_{z_l,\alpha}) M_l \equiv S_1 - S_\alpha \pmod{l^{b_*}},
\end{equation}
where $M_l$ re-centers Taylor expansions from $z_l$ to $z_*$ and restricts to the retained columns. Its $(I,J')$-entry is a lift modulo $l^{b_*}$ of $\binom{I}{J'}(z_* - z_l)^{I - J'}$ if $I \ge J'$, and $0$ otherwise, and $\log\house(M_l) \le b_*\log l + O(E_k)$. The congruence in~\eqref{eq:aux-probe} holds since every truncated Taylor term has $l$-adic valuation at least
\[
 s(J + 1 - \lfloor J/2\rfloor) > b_*.
\]
Together with the degree and coefficient bounds of Section~\ref{sec:probes}, we obtain from this lift
\[
 \log\house(D_{l,\alpha}) \le O\bigl(T k_0^2(\log l + E_k)\bigr) + O_{k_0}\bigl(T + \log(2T)\bigr) + b_*\log l \le \exp(-150X)TH.
\]

Following~\cite[Appendix~C, \S\S C.3--C.4]{V}, we reduce at a split place $v \mid p$ to Witt vectors of length $s$ over $\FF_p$, and we set $C_0 := (s-1)(c_1+c_2)$ and $C_* := C_0 + 4$. When we substitute the digit polynomials into the witnesses, we obtain $\Phi_\alpha(U)$ of total weight $\le MTP$; by~\cite[Lemma~12.2 and \S C.4]{V}, its part in the positive slots has weight $\le C_0 TP$. We set $V_0 := U_0^P$ coordinatewise. Then we expand $\Phi_\alpha(U)$ uniquely in monomials of base degree $< P$ and arbitrary higher slots, where the coefficients $Q_\alpha(V_0)$ have degree $\le \lfloor MT\rfloor$ and are divisible by $q_\alpha^{(\ell+3\rho)T}$. Since $T \ge f$, each residual monomial has weight $\le (C_0 + 1)TP$.

Now we multiply a Witt jet of weight $JP$ by an ordinary Taylor jet of order $J$ at the same label. Then $V_0 - w$ becomes the $P$-th power of the base increment minus the ordinary increment, so every monomial of degree $> 2J$ vanishes. When we expand $Q_\alpha$ around $w$ to order $2J$, we use up at most $2J$ factors of $q_\alpha$; thus we have
\[
 \Phi_\alpha(U) \equiv R_\alpha(w)\,\Psi_\alpha(U,w),\qquad
 \deg_w \Psi_\alpha \le L - J,\qquad
 \mathrm{wt}_U \Psi_\alpha \le (C_0 + 1 + 2\rho)TP.
\]
By translation, the common target Witt jet has an inverse $A_*(U)$ of weight $\le \rho TP$. We define the $d \times r$ matrix $G$ by
\[
 G_{J',\, (\alpha, I)} := [w^I]\Bigl(A_*(U)(w - \bar z_*)^{J'}\Psi_\alpha(U,w)\Bigr),
\]
so every entry of $G$ has Witt weight $\le C_* TP$. Multiplication by $G$ extracts the ordinary Taylor coefficients of the common Witt jet times $(w - \bar z_*)^{J'} A_*(U)$, so through weight $\rho TP$ we obtain
\begin{equation}\label{eq:cert-id}
 G S_1 = I \quad\text{at } z_*,\qquad
 G D_{l,\alpha} = 0 \quad\text{at } z_l.
\end{equation}
The second relation holds already on the full set of auxiliary columns, before we multiply on the right by $M_l$. Since the jet conditions are affine linear over $\FF_p$, a solution over $\overline{\FF}_p$ descends to $\FF_p$.

\subsection{The matrix comparison}\label{sec:matrix-comp}

For a finite family $\mathcal{R}$ of matrices over a number field we define the height
\[
 h(\mathcal{R}) := \sum_v n_v \log^+\max_{R \in \mathcal{R}} \|R\|_v.
\]
At the archimedean places we may replace the maximum entry norm by the maximum row sum, which is convenient for bounding products. Keeping the maximum inside the sum over $v$, however, is essential for the auxiliary family. Identity copies, permutations, and simultaneous block diagonals preserve this height.

Following~\cite[\S 4.1, equations~(4.1)--(4.2)]{V}, we set
\begin{align*}
 \gamma &:= \min\bigl(1,\, 10^{-4}/(4C_*)\bigr), &
 q &:= \lfloor T/(\gamma n)\rfloor, &
 a &:= \min(1,\rho\gamma)/4, &
 L_0 &:= 4s^2,\\
 W_0 &:= \binom{s+2}{3}, &
 \beta &:= \frac{a}{L_0}, &
 \kappa &:= \frac{10000}{\beta}, &
 \lambda_0 &:= \frac{1}{128 s W_0},\\
 C_{\dim} &:= \Bigl(\frac{2L_0}{a}\Bigr)^{W_0}, &
 r_0 &:= 1 + \frac{1}{8s}, &
 L_- &:= \frac{B}{2W_0}, &
 L_+ &:= C_{\mathrm{mask}} L_-,
\end{align*}
where $C_{\mathrm{mask}}$ is the smallest power $r_0^m$ ($m \in \ZZ_{\ge 0}$) satisfying $\lambda_0 C_{\mathrm{mask}} \ge \kappa + 1$. An upper unitriangular $(s+1)\times(s+1)$ matrix is called a \emph{mask}; its entries $i$ diagonals above the main diagonal are its step-$i$ entries. For a ring of integers $A$, let $X_A(L)$ be the set of masks over $A$ whose step-$i$ entries have house $\le \exp(iL)$. Our exterior alphabets are $X_{\ZZ}(L_-)$ and $X_{\ZZ}(L_+)$, of log cardinalities $\le B$ and $\le C_{\mathrm{mask}} B$.

Let $A$ be the $n \times f$ sign matrix of~\cite[Lemma~5.2]{W}. For each input label $i$, either $*$ or $(l,\alpha)$ with $z_i = z_l$, set $y_{ij} := (A z_i)_j$ for $1 \le j \le n$ and $\tau_{ij} := 1 + y_{ij} E_{1,s+1}$, and reduce into the Witt ring at a split certificate prime $p$. On step $w$ we keep slots $0, \dots, w-1$ of the normal form $N$ of~\cite[\S 6]{W} and set all higher slots to zero; this is the representative of the right coset of the subgroup where those slots vanish. Let $V_p$ be the dual space of polynomials on normal forms of degree $\le L_0 q P$, where slot $h$ of step $w$ has weight $w p^h$. At a mask $g$, consider the span of the coefficient functionals of $f(N(g\Delta_0))$ in a normal increment $\Delta_0$, up to increment weight $a q P$; here slot $h$ has weight $p^h$ in every step. By~\cite[Lemma~6.2]{W}, these packets are equivariant under left translation, and they project isomorphically onto the dual of the monomials of low increment weight. Let $\pi$ be this common projection, $b$ the packet dimension, and $F_g$ the section at $g$. Then $\dim V_p / b \le C_{\dim}$.

For a scalar matrix $R$ transporting lists of length $D$, we define its \emph{loss} by
\[
 \operatorname{loss}(R) := \frac{\rk\bigl((R\otimes 1) F^- - F^+ (R\otimes 1)\bigr)}{Db}.
\]
Equivalently, $\operatorname{loss}(R)$ is the relative codimension of the intersection of the transported packet sum with the target packet sum, via $\pi$. The loss is invariant under inversion, nonzero scalar multiplication, uniform repetition, and left translation. By the identity for a difference of products, it is subadditive under matrix multiplication.

\begin{claim}[Matrix comparison criterion]
To derive a contradiction from the sequence of Sections~\ref{sec:probes}--\ref{sec:aux-probes}, it suffices to construct invertible $D \times D$ matrices $R_{ij}$ over a totally imaginary number field $K_{\mathrm{work}}$, integral at all simulation primes, satisfying:
\begin{enumerate}[label=(\arabic*)]
\item the columns and rows of $R_{ij}$ admit common maps to $X_{\ZZ}(L_-)$ and $X_{\ZZ}(L_+)$ with equal fibre sizes, $R_{ij} \equiv R_{*j} \pmod{l^{b_*}}$ for $i = (l,\alpha)$, the channel-summed heights satisfy
\[
 \sum_{j=1}^n h(R_{*j}) \le \frac{\zeta TH}{4},\qquad
 \sum_{j=1}^n h\bigl(\{R_{ij}\}_{i \neq *}\bigr) \le \exp(-200X)TH,
\]
and $\log(rD) = o(TH)$ as $T \to \infty$ for a fixed arithmetic instance;
\item letting $F^-$ be the block diagonal of input sections and $F^+_{ij}$ that of output sections at the masks multiplied by $\tau_{ij}$, after reduction at $p$ there exists a splitting
\[
 (R_{ij}\otimes 1) F^- - F^+_{ij}(R_{ij}\otimes 1) = E_{ij} + E'_{ij}
\]
such that for each $j$ the common kernel $\bigcap_i \ker E_{ij}$ has codimension $\le \exp(-\lambda_0 B)Db$ and each $E'_{ij}$ satisfies $\rk(E'_{ij}) \le \exp(-\kappa B)Db$.
\end{enumerate}
\end{claim}

Conditions~(1) and~(2) form the varying-field counterpart of~\cite[Proposition~4.1, (4.3)--(4.6)]{V}: the simulation congruence matches~(4.3), the channel-summed height bounds match~(4.4), the common and individual error splitting matches~(4.5), and the decoding identities from~\eqref{eq:cert-id} match~(4.6), with $R_{ij}$ over $K_{\mathrm{work}}$ rather than $\QQ$ and $\log D \le H$ replaced by $\log(rD) = o(TH)$ per Section~\ref{sec:comp-inputs}(4).

\begin{proof}
By polarization~\cite[Lemma~5.1]{W}, the identities~\eqref{eq:cert-id} extend to $n$ channels of degree $\le s q P$ each. Since $C_* TP \le 10^{-4} n q P$, these jet identities hold for independent increments in the channels. At each tuple of output masks, we undo the output masks on the left, substitute the central entries, multiply by every product of projection monomials, and pair with $V_p^{\otimes n}$, which has degree $\le (s^2 + sa)qP$ per channel. Even if up to $\beta n$ channels are arbitrary, the total increment weight used is at most
\[
 (a + \beta L_0) n q P < \rho TP.
\]
Hence on the remaining packet factors,~\eqref{eq:cert-id} acts as $\pi^{\otimes n} \otimes \mathrm{id}$ on $S_1$ and vanishes on every $D_{l,\alpha}$.

We set $\lambda_h := 1/100$, $G_0 := 2C_{\mathrm{mask}}$, $c_0 := \lambda_h \beta\lambda_0/100$, and $t := c_0/(100(1005 + C_{\mathrm{mask}}))$. In the plane, we take the four points
\[
 \mathsf{A} := (-1,0),\qquad \mathsf{L} := (0,t),\qquad \mathsf{M} := (\lambda_h, t),\qquad \mathsf{T} := (\lambda_h + G_0, 0),
\]
and we set $s_{\mathsf{A}} := |\mathsf{A}\mathsf{T}|$, $w := (|\mathsf{A}\mathsf{L}| + \lambda_h + |\mathsf{M}\mathsf{T}| + s_{\mathsf{A}})/2$, and $g := w - s_{\mathsf{A}}$. Since $\lambda_h = |\mathsf{L}\mathsf{M}|$ and $t > 0$, by the triangle inequality we have $g > 0$. We place the input symbol at $\mathsf{A}$, the input index $x$ at $\mathsf{L}$, the output index $y$ at $\mathsf{M}$, and the output symbol at $\mathsf{T}$. We let $W_i$ be the tensor with entry $\prod_{j=1}^n (R_{ij})_{y_j, x_j}$ at the prescribed symbols and $0$ elsewhere, with the probe column at $\mathsf{M}$ and the row at $\mathsf{T}$. We stack $W_i \otimes D_i$ over all auxiliary labels at $\mathsf{M}$ to form $U$, and we adjoin all $W_* \otimes (S_1 - S_\alpha)$ with $\alpha \neq 1$ to form $U'$. We now apply~\cite[Theorem~9.1]{W} (\cite[Theorem~A.1(1)--(3)]{ACH}) over $K_{\mathrm{work}}$ as recorded in Section~\ref{sec:comp-inputs}(1).

By Condition~(1) and Section~\ref{sec:aux-probes}, we have the entry height bounds
\[
 h(W_*) \le \frac{\zeta TH}{4},\qquad
 h(U) \le \bigl(\exp(-200X) + \exp(-150X)\bigr)TH,\qquad
 h(U') \le 4TH.
\]
When we pass from maximum to Euclidean norms at infinity, we pay $O(X + n\log D + \log r) = o(TH)$ over all alternatives, with at most $\exp(1000X)$ tags. Above each prime $l$, a single linear map at $\mathsf{M}$ appends all blocks of~\eqref{eq:aux-probe}, with error log norm $\le -\frac{1}{2}\exp(-410X)TH$. Since there are $\ge \exp(900X)$ primes $l$ and the total norm bound is $5TH$, we apply~\cite[Lemma~5.1]{V} with entropy parameter $\le 10\exp(-102X)$ and obtain
\[
 U \neq 0,\qquad
 m_*\bigl(\HH(U') - \HH(U)\bigr) < 1,\qquad
 m_* := \lceil\exp(100X)\rceil.
\]

We set $H_0 := \HH(U)$ and fix $1 \le j \le m_*$. We sum all tensor words of length $j$ with one factor $W_* \otimes S_1$ and $j - 1$ factors $U$, with the distinguished slot marked at $\mathsf{M}$. At each place, we write $S_1 = S_\alpha + (S_1 - S_\alpha)$, with the minimizing $\alpha$ of~\eqref{eq:probe-bounds}. The sum coming from $S_1 - S_\alpha$ is a restriction of $(U')^{\otimes j}$ at $\mathsf{M}$. For the sum coming from $S_\alpha$, from~\eqref{eq:probe-bounds}, the target height bound, and the negligible helper and entry-count terms, we obtain normalized log norm $\le -\zeta TH/2$; both pieces have positive log sums $\le 10TH$. By~\cite[Proposition~9.3]{W} and~\cite[Lemma~5.2]{V}, the word tensor therefore satisfies $\HH \le j H_0 + L_c$, where $L_c$ is the field-independent constant of Section~\ref{sec:comp-inputs}(2).

We reduce at late split primes via~\cite[Proposition~9.4 and Corollary~10.3]{W} (Section~\ref{sec:comp-inputs}(3)). Since $\pi$ annihilates discrepancies, terms with $\le \beta n$ discrepancies recover the ideal output. For the remaining terms, we let $u$ and $v$ be the numbers of common and of individual errors, so that $u + v > \beta n$. The common quotient reduces the rank of the horizontal partition by $\exp(-\lambda_0 B u)$, uniformly over the tags. If $u < \beta n/2$, then $v > \beta n/2$, and since $\kappa\beta = 10^4$, we have
\[
 \exp(1000X - \kappa B v) \le \exp(-4000X).
\]
Thus we absorb the tag count, and for large $B$ we absorb the factor $3^n$. Across the two partitions, we obtain
\[
 \rk_{\mathrm{horiz}} \le (Db)^n \exp\Bigl(-\frac{\beta\lambda_0 X}{4}\Bigr),\qquad
 \rk_{\mathrm{opp}} \le \exp(1000X)(m_- + m_+)^n,
\]
where the alphabet sizes $m_-, m_+$ are independent of $D$ and $p$.

We compare with the reference sum
\[
 |\mathsf{A}\mathsf{L}|n\log m_- + \lambda_h n\log D + |\mathsf{M}\mathsf{T}|n\log m_+ + |\mathsf{M}\mathsf{T}|\log d.
\]
From $\log(r/d) \le n$, we have auxiliary upper error $\le |\mathsf{M}\mathsf{T}|n$. By joint convexity and equal fibres~\cite[\S 5.3]{V}, we bound the target lower loss by $5gX$, and by the rectangle bound~\cite[Lemma~5.3]{V}, we have error loss $c_0 X$. In the word of length $m_*$, copying the surviving index from $\mathsf{A}$, $\mathsf{M}$, $\mathsf{T}$ to $\mathsf{L}$ costs at most $(g/10)\log m_*$, while the direct sum gains $w\log m_*$ against a wire cost of $s_{\mathsf{A}}\log m_*$. Since $g = w - s_{\mathsf{A}}$ and $\log m_* \ge 100X$, the net gain is at least
\[
 \tfrac{9}{10}\, g\log m_* - 5gX \;\ge\; 85gX.
\]
We split the error terms into $2m_*$ groups and use $100g \le c_0$. By the computation of~\cite[\S 5.5]{V}, $T$ and $H$ cancel identically, and in the limit we obtain
\begin{equation}\label{eq:final-contradiction}
 85 g n B \le L_c + n\bigl(|\mathsf{M}\mathsf{T}| + s_{\mathsf{A}}\log C_{\dim}\bigr) + (2w + g)\log 2.
\end{equation}
Every per-channel constant on the right-hand side is fixed before $B$ and is independent of $K_{\mathrm{work}}$ (Section~\ref{sec:comp-inputs}(2)). Since the left-hand side grows linearly in $B$, we obtain a contradiction for large $B$. Since the finite collection of characteristic-zero tensors is fixed before sending $p \to \infty$, we need no uniformity in $[K_{\mathrm{work}}:\QQ]$ in Section~\ref{sec:comp-inputs}(3) for the residue approximation.
\end{proof}

\subsection{Interpolation and a change of integer ring}\label{sec:ring-change}

We now construct the transport matrices. We fix an aperture increment $\sigma > 0$ with $2W_0\sigma/a \le 1$ and $q\sigma \ge 2W_0$, and we set $\nu := \lfloor\sigma q\rfloor$. Let $D_1$ be a bound for the degree factor of the parameter curve. We choose the node count \emph{before} $T$, subject to
\[
 M_0 \ge 2 D_1 L_0/\sigma^2.
\]
For ordinary shifts on the first superdiagonal, we take $D_1 = 1$ and choose $M_0$ minimal.

Let $\Phi$ be the map sending a polynomial of degree $< M_0\nu$ to its Taylor coefficients of orders $0, \dots, \nu-1$ at the integer nodes $0, \dots, M_0-1$. When we conjugate translation by $\Phi$, we obtain the matrix
\[
 \Phi\bigl(f(X) \mapsto f(X+t)\bigr)\Phi^{-1},
\]
which carries the starting masks to their $t$-translates. To bound its entries, we expand in Hermite cardinal polynomials. Then the common denominator divides $(M_0!)^{2\nu}$, and by~\cite[Lemma~7.3]{W} the coefficients have $\ell^1$-norm at most $(M_0+1)^{(M_0+1)\nu} 4^{M_0\nu}$. Hence parallel integral shifts of log house $\le L$ have row height $O(M_0\nu(L + \log(2M_0)))$. Only $M_0$ must lie below the simulation primes, while $\nu$ may grow freely with $T$.

Next, we describe the parameter curves. For a block of $w+1$ consecutive rows, we represent an element by its first row $(1, F_{w-1}, \dots, F_0)$, together with a lower block that shifts the column of descending powers by $x$. For $\deg F < w$, the group law and the parameter curve are
\[
 (x,F)(y,G) = \bigl(x+y,\, F(T+y) + G(T)\bigr),\qquad
 g(X) = \bigl(a_0 X,\, \trunc_{<w} a_0^{w-1} H(X + T/a_0)\bigr),
\]
where $a_0 \in \ZZ_{\ge 1}$, $\deg H \le D_1$, and $D_1 \ge s$. Consider the product $g(X)^{-1} g(X+Z)$. Each of its step-$i$ entries is divisible by $Z^i$, while on the first row each truncated term has total degree $\ge w$; hence we have
\[
 \ord_Z\bigl([T^j](g(X)^{-1}g(X+Z))_{1,*}\bigr) \;\ge\; w - j.
\]
Thus when we shift a Witt lift by a multiple of $p$, we obtain a right multiplication by a factor that we discard.

Let $[z]$ be a Teichm\"uller increment. In each difference entry, slot $h$ has $z$-order $\ge p^h$; by Witt homogeneity, this lower bound on the weight persists when we start at $[x] + [z]$ and conjugate. Since full increments and normal increments span the same space, we apply the argument of~\cite[Lemma~7.2]{W} and see that each packet functional is a polynomial in $x$ of degree $\le D_1 L_0 q P$, and that its $j$-th Taylor coefficient at $x_0$ lies in the packet at $x_0$ enlarged by $j/(qP)$.

To prescribe values at a node $x_0$, we multiply the vector polynomial by $(x - x_0)^{P-1}$ and extract the coefficients in degrees $hP + P - 1$. By Frobenius, the resulting operator commutes with shifts by elements of the prime field, has degree $\le D_1 L_0 q$, and places the first $\nu$ Taylor coefficients at each node inside the packet of aperture $a+\sigma$. We now reserve $\lceil D_1 L_0 q/\nu\rceil$ of the input nodes. We extend each basis vector on the unreserved nodes and multiply by the $\nu$ Hermite cardinal polynomials of the unreserved set; thus we obtain a family of polynomials of degree $< M_0\nu$ whose sample columns are independent by triangularity. By~\cite[\S 6]{W}, the relative loss is $O_s(\sigma)$ at fixed aperture, and it is invariant under nonzero rescalings of the local jets.

\begin{lemma}[Ring-change transport]\label{lem:ring-change}
Let $K' = K(\theta)$ have degree $e \ge 2$ over $K$, $A = \OO_K$, $A' = \OO_{K'}$, and $Z_1 = E_{K'} + e h(\theta)$. Assume $K$ contains the $M_0$-th roots of unity for the least power of two $M_0 \ge 2(4se)L_0/\sigma^2$. Let $M_0'$ denote the ordinary node count, chosen before $T$. For every $L$ sufficiently large compared with $Z_1 + \log(1/\sigma)$, there exist invertible matrices over $K'$ transporting $X_A(L)$ to $X_{A'}(r_0 L)$ and vice versa, with relative packet loss $O_s(\sigma)$, joint row height $O_s(qL/\sigma)$, finite denominators supported solely on $\{2\} \cup \{\text{primes } \le M_0'\}$, and matrix dimension satisfying $\log D_{\mathrm{step}} = O_{\mathrm{instance}}(1+\log T)$ once the arithmetic instance is fixed.
\end{lemma}

\begin{proof}
We build the transport in four stages. Steps of degree one are trivial, and we omit them.

\smallskip
\noindent\emph{Stage 1: Fourier resampling.}
For each $\omega \in \mu_{M_0}$ we sample $f(\omega(1+V))$ up to order $V^{\nu-1}$. Moving the nodes from $\omega$ to $\theta\omega$ is then the map
\[
 \Phi\diag(\theta^j)\Phi^{-1} \qquad (0 \le j < M_0\nu),
\]
and the inverse map uses $\theta^{M_0\nu - 1 - j}$ in place of $\theta^j$, up to a common scalar. To control the denominators, write $f(X) = \sum_{b=0}^{M_0-1} X^b f_b(X^{M_0})$. Fourier inversion over $\mu_{M_0}$ recovers $(1+V)^b f_b((1+V)^{M_0})$, with denominator $M_0$. We substitute $V = (1+Z)^{1/M_0} - 1$ and divide by $(1+V)^b$. This sends order $h$ to order $k$ with the coefficient
\[
 c_{h,k}^{(b)} := \sum_{j=0}^h (-1)^{h-j}\binom{h}{j}\binom{(j-b)/M_0}{k}.
\]
Since $M_0$ is a power of two, each binomial $\binom{(j-b)/M_0}{k}$ lies in $\ZZ[1/2]$, and
\[
 v_2\biggl(\binom{(j-b)/M_0}{k}\biggr) \ge -2k\,\ord_2 M_0,\qquad
 \biggl|\binom{(j-b)/M_0}{k}\biggr| \le 4^\nu,\qquad
 \binom{h}{j} \le 2^\nu.
\]
With the forward binomials bounded by $(e_{\mathrm{Euler}} M_0)^\nu$, the inverse has denominator dividing $M_0^{2\nu-1}$ and joint row height $O(\nu\log(2M_0) + M_0\nu h(\theta))$.

The odd denominators come from $\theta$ alone. By Minkowski's theorem, the $(M_0\nu - 1)$-st power of the denominator ideal of $\theta$ contains a nonzero element $\gamma \in \OO_{K'}$ with
\[
 \log\house(\gamma) \le (M_0\nu - 1)h(\theta) + \frac{\delta_{K'}}{2} + 1.
\]
We multiply both diagonal matrices by $\gamma$; thus we clear all odd denominators while the row height remains $O_s(qL/\sigma)$. Here we may replace an inverse by a nonzero scalar multiple of it, since the same scalar acts on all parallel copies and the later reductions avoid its prime divisors.

\smallskip
\noindent\emph{Stage 2: A flat polynomial at $\theta$.}
We find a polynomial over $A$ of small height with a simple zero at $\theta$. Let $C \ge 1$ be the covering constant of $K$ from Section~\ref{sec:lattice}, and set
\[
 R := \lceil 64 e C^2 \exp(4e h(\theta))\rceil.
\]
We consider the polynomials $P \in A[T]$ of degree $< 2e$ whose coefficients lie in the house ball of radius $R$; there are at least $((R - C)/C)^{2e D_K}$ of them. Each value $P(\theta)$ lies in the inverse $2e$-th power of the denominator ideal of $\theta$, inside the radii $2eR\max(1, |\tau(\theta)|)^{2e}$. By the norm bound, two distinct values have scaled separation $\ge (2eR\exp(4e h(\theta)))^{-1}$. By a sphere-packing count, we bound the number of distinct values $P(\theta)$ by the left-hand side of
\[
 \bigl(1 + 4eR\exp(4e h(\theta))\bigr)^{D_{K'}} \;<\; \Bigl(\frac{R-C}{C}\Bigr)^{2e D_K},
\]
and the inequality holds by our choice of $R$. Hence two distinct polynomials take the same value at $\theta$. Their difference $f \in A[T]$ has $\deg f < 2e$ and $\log\house(f) = O(Z_1)$, and it vanishes at $\theta$. Since a double zero at $\theta$ would force $\deg f \ge 2e$, the zero is simple, so $f'(\theta) \neq 0$.

We set $b(T) := f(T)/(T - \theta)$ and $u := b(\theta)$, so that $u = f'(\theta) \neq 0$. By Gauss's lemma, $b(T)$ has integral coefficients. At each embedding, we divide from whichever end of $f$ gives the better bound; hence we obtain $\log\house(b) = O(Z_1)$ and $h(u) = O(Z_1)$. By Minkowski's theorem, we find a nonzero element $c$ in the $(2s-1)$-st power of the denominator ideal of $u$ such that
\[
 |\tau(c)|\max(1, |\tau(u)|)^{2s-1} \le \exp((2s-1)h(u) + \delta_{K'}/2 + 1)
\]
for every embedding $\tau$. For $v \in A'$, we define
\[
 H_v(T) := \Tr_{K'/K}\Bigl(c v b(T)^s \sum_{j=0}^{s-1} (-1)^j \binom{s+j-1}{j} u^{s-1-j}\bigl(b(T) - u\bigr)^j\Bigr).
\]
Then $H_v \in A[T]$ and $\log\house(H_v) \le \log^+\house(v) + O_s(Z_1)$. Near $T = \theta$, since the inner sum is the truncated expansion of $u^{2s-1} b(T)^{-s}$ in powers of $b(T) - u$ and $u \neq 0$, we have
\[
 b(T)^s \sum_{j=0}^{s-1} (-1)^j \binom{s+j-1}{j} u^{s-1-j}\bigl(b(T) - u\bigr)^j \;\equiv\; u^{2s-1} \pmod{(b(T)-u)^s}.
\]
Since $b(T) - u$ vanishes at $\theta$, the summand of the trace for the identity embedding is $\equiv \lambda v \pmod{(T - \theta)^s}$, where $\lambda := c u^{2s-1}$. Each of the other summands contains the factor $(f(T)/(T - \theta'))^s$ for a conjugate $\theta' \neq \theta$ of $\theta$ over $K$; since $f(\theta) = 0$ and $T - \theta'$ is coprime to $T - \theta$, this factor vanishes to order~$s$ at $\theta$. Thus we have
\[
 H_v(T) \equiv \lambda v \pmod{(T - \theta)^s},
\]
where $\lambda \in \OO_{K'} \setminus \{0\}$ is independent of $v$, so we use a single scalar $\lambda$ for all moves below.

\smallskip
\noindent\emph{Stage 3: Single-corner translation.}
To move a single corner on a block of step $w$, we take the curve $g(X)$ from above with
\[
 H(X) = \sum_{\omega \in \mu_{M_0}} c_\omega H_v(X/\omega), \qquad c_\omega \in \ZZ,\quad |c_\omega| \le \lceil 1/\sigma\rceil.
\]
We repeat uniformly over this box of coefficients and interpolate to the resampled nodes. At the node $\theta\omega$, we decrease $c_\omega$ by one cyclically, which injects the corner shift $a_0^{w-1}\lambda v$, and we return by inverse sampling. Away from the wrap-around, since all positive derivatives of order $< w$ vanish on the difference, the corner shift is exact. Thus we carry the initial list of offsets to its corner translate with loss $O_s(\sigma)$. The offsets commute with the corner, and at step $i$ they satisfy
\[
 \log\house\bigl(\text{offset}_{*,*+i}\bigr) \;\le\; \max\bigl(i\log a_0,\, (i-1)\log a_0 + \log^+\house(v)\bigr) + O_s\bigl(Z_1 + \log(2M_0/\sigma)\bigr).
\]
For the boundedly many preparatory steps that adjoin a root of unity of degree two, we use the same move on the integer nodes with $H_v(X - j)$ and additive interpolation to $\theta + j$.

\smallskip
\noindent\emph{Stage 4: Insertion into the enlarged box.}
We write $g = g^0 + \lambda g^1$, where $g^0 \in X_A(L)$ is uniform and $g^1$ is strictly upper triangular and starts at~$0$. We insert the independent entries of $g^1$ in descending order of the step $w$, subject to the bound
\[
 \house(g^1_{i,i+w}) \le \exp\bigl((w - \eta_w)L\bigr),\qquad
 \eta_w := \frac{s + 1 - w}{4s}.
\]
For step~$1$, we use ordinary interpolation to translate by $\lambda g^1_{i,i+1}$ with integer offsets. For $w \ge 2$, we set
\[
 c := \lceil\exp((1 - \eta_w/w)L/(w-1))\rceil
\]
and expand each entry into $w$ digits to the radix $c^{w-1}$. By repeated division as in Section~\ref{sec:lattice}, we obtain digits $v \in A'$ of log house $\le (w-1)\log c + O_s(E_{K'})$, and we take $a_0 = c^j$ with $0 \le j < w$. After we enlarge the constant in the baseline scale, the old offsets $h$ have step-$i$ log house $\le iL - c_s L$ for some $c_s > 0$.

Consider the map $\Psi(g^0, g^1) := (g^0 h, g^1 h)$, which is injective and leaves every unvisited zero entry unchanged. A visited entry moves only by an exponentially small fraction of its width, since the lower steps $j < i$ in $g^1$ preserve the margin $\eta_j - \eta_i > 0$. We extend $\Psi$ from the good locus to a permutation and invert it; thus we account for the partial digits (which commute with the corner of the block) and for the updates $\lambda g_{b,i} v$ from earlier rows in column $i+w$, all of which lie strictly inside the width margin of $g^1$. For fixed $s$, the number of words and digits is bounded, so by Section~\ref{sec:lattice}(iii) we bound the total strip failure by $O_s(\sigma)$ for large $L$.

Next, we adjoin an independent element $u' \in X_{A'}(r_0 L)$. We factor $u'$ as a bounded product of elementary letters at the first step, each of log house $\le r_0 L + O_s(E_{K'})$, using $w$ digits to the radix $\lceil\exp(r_0 L)\rceil$ together with nested commutators at step $w$. We then work down the rows in descending order. We set $e_i(t) := 1 + t E_{i,i+1}$, and at each prefix $U$ of the word we write
\[
 U e_i(\lambda j) U^{-1} = 1 + \lambda V.
\]
We leave $g^0$ fixed and replace $g^1$ by $g^1 + g V$. Since the increment satisfies
\[
 \log\house\bigl((gV)_{*,*+w}\bigr) \;\le\; (w-1)r_0 L + O_s\bigl(Z_1 + \log(2+j)\bigr),
\]
which is exponentially small inside the step-$w$ box width $(w - \eta_w)L$ of $g^1$, the strict width margin persists. We then apply the scalar shift $t/\lambda$ (clearing its denominator by $\lambda^{M_0'\nu - 1}$, where $M_0'$ is the number of ordinary nodes) and invert the permutation of offsets. Finally, we match $g u'$ with $X_{A'}(r_0 L)$ by left multiplication on the index $u'$ and retain $g$ as a repetition factor, saving $(r_0 - 1)L$ in log width. Every finite denominator lies in $\{2\} \cup \{\text{primes } \le M_0'\}$, and $\log D_{\mathrm{step}} = O_{\mathrm{instance}}(1 + \log T)$.
\end{proof}

\subsection{Scheduling and the final field}\label{sec:scheduling}

Within a fixed ring $\OO_K$, we perform ordinary expansion with the same elementary words and offsets, now with $\lambda = 1$, along the geometric grid of scales $L_m = r_0^m L_{\mathrm{base}}$ up to $L_f$, where the baseline starts well above $E_K$ and $\log(1/\sigma)$. At the grid scale $L$, we use the local aperture
\[
 \sigma(L) \;\asymp\; \sigma\bigl(\exp(-c_s L) + \sqrt{L/L_f}\bigr).
\]
Then $\sum_L \sigma(L) = O_s(\sigma)$ and $\sum_L q L/\sigma(L) = O_s(q L_f/\sigma)$. Here the term $\exp(-c_s L)$ bounds the log node count by $2 c_s L + O_s(1 + \log(1/\sigma))$, so for small $c_s$ the offsets lie inside the box, while the term $\sqrt{L/L_f}$ makes the sum of the heights geometric. For reverse paths, we obtain the same bounds once we round the final scales up to the grid.

We fix $c_B > 0$, as small as required after $B$ is chosen and independent of $k_0$, $n$, and the field, and we now adjoin $\mu_{2^t}$. We begin with boundedly many quadratic steps up to a large constant $a_0$, and we then advance from $a$ to $\min(t, \lfloor 3a/2\rfloor)$ at scale $C_B a$, with aperture $c_B(a^{-2} + \sqrt{a/t})$. At every stage, the required dyadic node count is at most $C_s c_B^{-2} a^4 2^{a/2}$, and
\[
 C_s c_B^{-2} a^4 2^{a/2} \;\le\; 2^a.
\]
Roots of unity have height~$0$, and from the derivatives of their power equations we have $\log D = O(a)$ and $\delta = O(a)$. Hence the total cost of the preparation (including the fourth roots of unity) is $O_B(q(1+t))$, at an arbitrarily small fixed loss.

\begin{lemma}[Congruent helper-layer Taylor repair over $\OO_{\mathrm{work}}$]\label{lem:helper-repair}
Consider a helper above a simulation prime $l$. Replace the middle-layer shifts and the starting masks by small $\OO_{\mathrm{work}}$-representatives that are congruent to the target data modulo $l^s$ at every place above $l$, and replace each ordinary interpolation matrix $R_{t_0}$ by its $b_*$-order Taylor repair $\widetilde{R}_t$. The resulting matrices are integral at all places over $l$ and satisfy $\widetilde{R}_t \equiv R_{t_0} \pmod{l^{b_*}}$. The additional relative packet rank loss is $\le C_{\dim} b_*/\nu \le \exp(-8X)$ per layer, and the joint row height is at most $O_s(q\exp(-369X)H) + b_*\exp(-399X)H + O(E_{\mathrm{work}})$ per corrected layer.
\end{lemma}

\begin{proof}
By Section~\ref{sec:lattice}, we may reduce the helper shifts and starting masks modulo $l^s$ to small $\OO_{\mathrm{work}}$-representatives, of log house $O_s(\log l + E_{\mathrm{work}})$. Now let $R_t$ be an ordinary interpolation matrix that replaces $R_{t_0}$. We restore the congruence modulo $l^{b_*}$ by the Taylor series of order $b_*$,
\[
 \widetilde{R}_t := \sum_{j=0}^{b_*-1} c_j [Z^j] R_{t+Z},\qquad
 c_0 = 1,\qquad
 c_j \equiv (t_0 - t)^j \pmod{l^{b_*}},
\]
where the lifts $c_j \in \OO_{\mathrm{work}}$ satisfy $\log\house(c_j) \le b_*\log l + O(E_{\mathrm{work}})$. Since $t \equiv t_0 \pmod{l}$, the matrix $\widetilde{R}_t$ is unitriangular in monomial coordinates, and $\widetilde{R}_t \equiv R_{t_0} \pmod{l^{b_*}}$.

Next we bound the loss of rank. Whenever $h + j < \nu$, we have
\[
 \operatorname{row}_h\bigl([Z^j]R_{t+Z}\bigr) \;=\; \binom{h+j}{j}\,\operatorname{row}_{h+j}(R_t).
\]
Each node carries one output packet, so the same linear relation holds for the discrepancies. Thus the extra relative packet rank loss is at most $C_{\dim} b_*/\nu \le \exp(-8X)$. Finally, $\sigma \ge \exp(-X)$, and for large $n$ and $H/\Lambda$ the conjugated offsets have log house $\le \exp(-370X)H$. Together with the factorial denominator of Section~\ref{sec:ring-change}, this gives the claimed joint row height on each corrected layer.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:1}]
Consider a tower of length $r_{\mathrm{tow}}$ from $\QQ$ to $k$, with step generators $\theta_i$ of degree $e_i > 1$, and set
\[
 Z_i := E_k + e_i h(\theta_i),\qquad
 \sigma_i := c_B\Bigl(\frac{1}{r_{\mathrm{tow}}+1} + \sqrt{\frac{Z_i}{\Lambda}}\Bigr).
\]
We prepare roots of unity of a dyadic order above $C_s \max(2, e_i)(r_{\mathrm{tow}}+1)^2/c_B^2$, whose logarithm is $O_B(u_k)$. Over the resulting field, we adjoin the generators $\theta_i$ by Lemma~\ref{lem:ring-change}, skipping trivial steps, and we write $K_{\mathrm{work}}$ for the final compositum, which is totally imaginary. By transitivity and the derivatives of the power equations, $K_{\mathrm{work}}$ and every intermediate field satisfy $\log D = O_B(E_k)$ and $\delta = O_B(E_k)$. Before each change of ring, we expand from the baseline $C_B E_k$ to $C_B Z_i$, and afterward we reverse the ordinary expansions back to the baseline in the new ring. After the bounded integer opening, the total loss is arbitrarily small, and the joint height of entrance and return is
\begin{equation}\label{eq:entrance-height}
 O_B\Bigl(q\Bigl(E_k + \sum_i \frac{Z_i}{\sigma_i}\Bigr)\Bigr) = O_B(q\Lambda).
\end{equation}

To separate the common errors from the individual ones as required in Section~\ref{sec:matrix-comp}(2), we apply the integer expansion $P_0$ of~\cite[\S 4.5]{V} from $L_-$ to $L_+$, in the same way for all labels and channels, at loss $\le \exp(-\lambda_0 B)$. For the rest of the entrance from $L_+$ on, we use the field changes above, whose total loss (translated reverses included) is within the budget $\exp(-(\kappa+2)B)$. On the first integer step from $L_+$ to the preparatory scale, we set $\eta = 0$ in~\cite[\S 4.4]{V}; in either direction, this step has loss
\begin{align*}
 O_{s,a}\bigl(\exp(-L_+/32) + \exp(-13 L_+/16) + \exp(-L_+/(8s))\bigr)
 &= O_{s,a}\bigl(\exp(-2\lambda_0 C_{\mathrm{mask}} B)\bigr)\\
 &= o\bigl(\exp(-(\kappa+2)B)\bigr)
\end{align*}
as $B \to \infty$, since $L_+/(64s) = \lambda_0 C_{\mathrm{mask}} B$ and $\lambda_0 C_{\mathrm{mask}} \ge \kappa + 1$. When $c_B$ is small enough, the baseline of the field lies between $C_B E_{\mathrm{work}}$ and $O_B(\Lambda)$.

We now describe the middle phase inside $\OO_{\mathrm{work}}$. We let $L_s$, $L_b$, and $L_e$ be the first grid scales strictly larger than
\[
 \exp(-388X)H, \qquad \exp(-300X)H, \qquad 10H/k_0,
\]
respectively. Along the expansion from $L_s$ to $L_e$, we multiply the square-root term of $\sigma(L)$ by $\exp(-C_s B)$ and add $\exp(-X)$, so that $\sigma(L) \ge \exp(-X)$ on every corrected layer. Starting from the baseline, we expand to $L_b$, and we adjoin a right factor at scale $L_s$ by matching $h$ with $hg$; since $L_s \le L_b/2$, the fraction lost in this matching is exponentially small. We then apply the central shift on the right factor, reverse the adjoining permutation and the expansion, and reverse the entrance back to $L_+$ with the translation on the left. For the target label $*$, we expand the smaller factor up to $L_e$, match by central translation, and reverse; this central shift has log house $\le 3H/k_0$, negligible loss, and commutes with the left buffer at $L_b$.

For a helper label $i = (l,\alpha)$, we leave all target permutations unchanged and apply Lemma~\ref{lem:helper-repair}. On a former matching edge, the updated mismatch is divisible by $l^s$ entry by entry, so at step $w$ we factor it by elementary commutators as $w-1$ copies of $l$ times the quotient by $l^{w-1}$. When we insert these corrections with target shift~$0$, we obtain repaired matrices with $\widetilde{R} \equiv I \pmod{l^{b_*}}$. Along an edge $g \to g'$ with left buffer $h$, we factor $g^{-1}g'$ into elementary words; at each prefix $U$, we insert a node by permuting $h$ on the right by $g U e_i(j) U^{-1} g^{-1}$, and we undo the permutation afterward. Every factor satisfies the step bound $\exp(O_s(\exp(-370X)H))$, strictly below the buffer width, and each repaired Hermite block in between is congruent to $I \pmod{l^{b_*}}$; hence the congruence holds even on failed strips.

Edges that were unmatched from the start remain errors. We pad all repairs to a common length across the labels, remove the central translate, and order the indices as in~\cite[\S\S 4.5--4.7]{V}. Then the $O_s(X)$ layers add at most $O_s(X\exp(-X))$ beyond the geometric expansions and the strip losses, so the product difference at $P_0$ splits into a part in the common kernel and individual errors as required by Section~\ref{sec:matrix-comp}(2). We sum the heights over the $n$ channels via~\eqref{eq:entrance-height} and $nq \le T/\gamma$, and we obtain
\[
 O_B\bigl(T(\Lambda + L_b + H/k_0)\bigr)
 \qquad\text{and}\qquad
 O_B\bigl(T(\Lambda + L_b)\bigr) + O_s\bigl(T X \exp(-369X)H\bigr)
\]
for the target and for the helpers, respectively. We choose $k_0$ large, then $n$, and then $H/\Lambda$, which verifies Section~\ref{sec:matrix-comp}(1). For a fixed instance, all boxes, words, and node counts are fixed before $T$, so $\log(rD) = O_{\mathrm{instance}}(1 + \log T)$, and since the ordinary node counts are polynomial in $H$ and fixed constants, they lie below every simulation prime~\cite[Lemma~5.4]{V}. Finally, we take $T$ large enough for all the inequalities involving $q\sigma$, and we pick late split primes $p$ to obtain the contradiction of Section~\ref{sec:matrix-comp}.
\end{proof}

\subsection{Cyclic steps and the proof of Theorem~\ref{thm:2}}\label{sec:cyclic-steps}

Consider a tower as in~\eqref{eq:thm2}, from $\QQ$ to a field $M \supseteq k$. We set
\[
 U := u_M,\qquad
 E := E_M,\qquad
 S := \sum\nolimits'\sqrt{e_i},\qquad
 \sigma := \frac{c_B}{U},\qquad
 \sigma_i := \frac{c_B\sqrt{e_i}}{S}.
\]
We use the aperture $\sigma$ for the prime-cyclic steps and $\sigma_i$ for the noncyclic steps. We prepare dyadic nodes for all changes of ring, and we also adjoin the roots of unity whose order is the product of the distinct odd primes $l$ that occur as degrees of prime-cyclic steps. This product divides $D_M$, and $\log(2+S) = O(U)$; hence every root-of-unity order we need has logarithm $O_B(U)$, and after the dyadic preparation we adjoin the odd part in a single step of height zero. Over the compositum with these roots of unity, we have $\log D = O_B(U)$ and $\delta = O_B(E)$. For the noncyclic steps, we use primitive generators of log house $O(E)$ from Section~\ref{sec:lattice}(ii), whose total height is $O_B(q E S^2)$ by Section~\ref{sec:scheduling}. We treat the prime-cyclic steps by the next lemma, which avoids paying their degree factor $l$.

\begin{lemma}[Prime-cyclic Kummer first-row transport and trace clearing]\label{lem:kummer-transport}
Let $K'/K$ be a cyclic step of prime degree $l$ with $\mu_l \subset K$, and put $t = \lceil\log_2 l\rceil$. Then $K'/K$ admits a ring-change transport between small $\OO_K$-boxes and $\OO_{K'}$-boxes with total loss $O_s((1+t)\sigma)$ and joint row height $O_B(q(1+t)E/\sigma)$ in either direction, independent of the factor $l$ in the degree. The transport uses a length-$(t+1)$ sequence of formal first-row Kummer prefixes and a common trace-orthogonality multiplier $\mu \in \OO_K$ of log house $O_B((1+t)E)$.
\end{lemma}

\begin{proof}
We divide the proof into three parts.

\smallskip
\noindent\emph{Part 1: Small Kummer representatives.}
Let $b \in K^\times$. We write $R(b)$ for the mass of the finite support of $b$, we let $I_m$ be the fractional ideal with local valuations $\lfloor\ord_v(b)/m\rfloor$, and we set $B_m := \sum_v \{\ord_v(b)/m\}\omega_v$. By Minkowski's theorem, we find a nonzero $t_m \in I_m$ with
\[
 \log|\tau(t_m)| \le \frac{\log|\tau(b)|}{m} - B_m + c,\qquad
 c := 1 + \frac{\delta_K}{2},
\]
since the archimedean radii have product $NI_m\exp(D_K c)$. By the product formula, the excess orders at the finite places and the deficits at the archimedean places are nonnegative and sum to~$c$. Taking $t_1 = b$, we obtain
\[
 h(t_m) \le h(b)/m + R(b) + c.
\]

Now we write $K' = K(a^{1/l})$. Every finite place $v$ with $\ord_v(a) \not\equiv 0 \pmod{l}$ is totally ramified in $K'/K$, so the total weight $R_0$ of these places satisfies $R_0 \le 2(\delta_{K'} - \delta_K)$. We apply the construction above to $b = a$ and $m = l$, and we set $y := a/t_l^l$; thus we obtain
\[
 R(y) \le R_0 + c,\qquad
 h(y) \le l(R_0 + c).
\]
Next, we apply the same construction to $b = y$ at each $m = 2^j$ with $0 \le j \le t := \lceil\log_2 l\rceil$, and we write $b_j$ for the resulting element $t_{2^j}$, so that $b_0 = y$. We set $z_j := b_j/b_{j+1}^2$ for $0 \le j < t$ and $z_t := b_t$. The product telescopes, and we have
\[
 y = \prod_{j=0}^t z_j^{2^j},\qquad
 h(z_j) = O_B(E).
\]
Indeed, at the finite places, the difference of the floor terms lies in $\{0,1\}$ and is supported on $\supp(y)$, while the excess terms contribute at most $3c$. At infinity, the logarithms of $y$ cancel, leaving an average absolute cost $\le 3R(y) + 4c$; for $z_t$, we use the bound on $h(t_m)$ instead. Finally, we choose $\xi_j$ with $\xi_j^l = z_j$ and set $\theta := \prod_{j=0}^t \xi_j^{2^j}$, so that $K' = K(\theta)$.

\smallskip
\noindent\emph{Part 2: Formal first rows and prefix adjunction.}
For an upper unitriangular block, we let its first-row entries lie in a free $\OO_K$-module carrying a linear evaluation map into the radical compositum, and we retain all lower entries in $\OO_K$. Since each term of a matrix product contains at most one first-row entry, block multiplication induces a group law on the formal coefficients.

We work with boxes defined by the house of each coefficient. At prefix stage $j$, we retain the earlier indices (padded with zeros) together with the tuples $(a_0(h),\dots,a_j(h))$ for $0 \le h < l$, where $a_i(h) \in [0, l-1]$ satisfies $a_i(h) \equiv h\cdot 2^i \pmod{l}$ and we evaluate the tuple by the monomial $\prod_{i=0}^j \xi_i^{a_i(h)}$. The module has rank at most $1 + (j+1)l$, so its log rank is $O(U)$. At the baseline $L = C_B E$, by a coordinatewise union bound over strips, distinct formal indices remain separated even when their evaluations coincide.

For ordinary expansion on a mixed box, let $V$ be a first-row shift whose coefficients have log house $\le r_0 L + O_B(E)$. With $c := \lceil\exp(r_0 L/2)\rceil$, we write $V = V_0 + c V_1$ and apply the node offsets $j V_i$ with the scalar shifts $1$ and $c$. Vectors with zero evaluation give identical packets, and coefficient by coefficient, the conjugated offset at step $w$ satisfies
\[
 \log\house_{\mathrm{coeff}} \;\le\; (w-1)r_0 L + \frac{r_0 L}{2} + O_s\bigl(E_{\mathrm{work}} + \log(2+j)\bigr).
\]
Hence a margin $> 3L/8$ remains before errors occur, and no interpolation matrix depends on the heights of the evaluated module elements.

Now we adjoin a radical $\xi$ with $\xi^l = z$ at a prefix. We represent a new coefficient as a tuple $(V_a)_{0\le a < l}$ in copies of the prior module, and we define
\[
 Q_a(X) := X^a \sum_{j=0}^{s-1} \binom{-a/l}{j}\Bigl(\frac{X^l}{z} - 1\Bigr)^j.
\]
The $(s-1)$-jet of $Q_a$ at $\xi$ is the constant $\xi^a$: since $X^l/z = (X/\xi)^l$, the sum is the truncation of the binomial series of $(X/\xi)^{-a}$ in powers of $X^l/z - 1$, and $X^a (X/\xi)^{-a} = \xi^a$. We clear the rational denominators by $l^s s!$ and the powers of $z^{-1}$ by Minkowski's theorem as in Stage~1 of Lemma~\ref{lem:ring-change}; thus we find a nonzero $\lambda \in \OO_K$ of log house $O_B(E)$ such that every $\lambda Q_a$ is integral with log house $O_B(E)$. We set
\[
 H := \lambda\sum_{a=0}^{l-1} Q_a V_a, \qquad \deg H \le sl,
\]
with values in the old module. At the old nodes, $H$ involves solely offsets from the old module, whereas at the new node it matches the evaluated corner through $e(H(X))$, with no radix needed in step~$1$. Below row~$1$, we use ordinary scalar insertion. The Fourier matrices carry diagonal powers of $\xi$, and $l h(\xi) = h(z)$; we clear their denominators inside $K(\xi)$ alone.

The extension $K(\xi)/K$ is unramified outside $l$ and $\supp(z)$, so from the bound for the different we have
\[
 \delta_{K(\xi)} - \delta_K \le R(z) + 2\log l \le 2 h(z) + 2\log l.
\]
Hence the cost of clearing denominators is bounded, even when the full radical compositum has large degree. At the old nodes, the scalar parameter lies in $K$, so we round no formal coordinate in the compositum. New first-row entries leave the earlier rows unchanged, and lower entries act on the earlier module slots by scalars. Thus each prefix step costs $O_B(qE/\sigma)$ with loss $O_s(\sigma)$, plus one reverse expansion back to the baseline.

\smallskip
\noindent\emph{Part 3: Trace orthogonality and clearing.}
At the final prefix, $B_h := \prod_{j=0}^t \xi_j^{a_j(h)} \in K'$ equals $\theta^h$ up to a scalar in $K$, so by trace orthogonality we have
\[
 v = \sum_{h=0}^{l-1} B_h\,\Tr_{K'/K}\Bigl(\frac{v}{l B_h}\Bigr) \qquad (v \in K').
\]
To clear the denominators in this formula, we note that at every place $w$ of $K$,
\[
 \max_{0 \le h < l} \log^+\Bigl|\frac{1}{l B_h}\Bigr|_w \;\le\; \log^+\Bigl|\frac{1}{l}\Bigr|_w + \sum_{j=0}^t \log^+\Bigl|\frac{1}{z_j}\Bigr|_w,
\]
and the normalized sum of the right-hand side over all $w$ is $O_B((1+t)E)$. We apply Minkowski's theorem to the clearing ideal with negative archimedean log-radii and obtain a nonzero $\mu \in \OO_K$ of log house $O_B((1+t)E)$ such that every $v \in \OO_{K'}$ satisfies
\[
 \log\house_{\mathrm{coeff}}(\mu v) \le \log^+\house(v) + O_B((1+t)E).
\]

We fix an outer scale $L'$ above the baseline, equal to a large fixed multiple of $(1+t)E$. To translate a corner by $\mu v$ with $\log\house(v) \le sL'$, we send a small $\OO_K$-box through all $t+1$ prefix steps, expand to a large multiple of $L'$, insert the formal vector by a corner permutation at loss $\le \sigma$, and reverse the path translated on the left by the physical corner. When we use this shift at scale $L'$ in place of the flat-polynomial move of Lemma~\ref{lem:ring-change}, we obtain a joint row height of $O_B(q(1+t)E/\sigma)$ and a total loss of $O_s((1+t)\sigma)$ for each prime-cyclic step.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:2}]
We sum Lemma~\ref{lem:kummer-transport} over all prime-cyclic steps. Since $\sum (1+t) = O(U)$, we obtain a combined entrance height over the cyclic and noncyclic steps of
\[
 O_B\bigl(q(U+S)^2 E\bigr),
\]
with the required loss in both directions. In the scheme of Section~\ref{sec:scheduling}, we round the final step inside the top working field; we use the larger scalar field only for the matrices, the tensor comparison, and complete splitting, with no rounding there. Since the exceptional loci depend only on the geometry and on polynomial exclusion, we may take the infimum over all towers $M \supseteq k$.

Now let $k$ be an abelian field of conductor $f$. By the conductor--discriminant formula, $\delta_k$ is the mean of the log conductors of the Dirichlet characters of $k$. For each prime $p \mid f$, the characters whose conductor exponent at $p$ is not maximal form a proper subgroup; hence at least half of the characters attain the maximal exponent at $p$, and summing over $p$ gives
\[
 \log f \le 2\delta_k.
\]
We apply Theorem~\ref{thm:1} inside $\QQ(\zeta_f)$ with the single generator $\zeta_f$ of height zero and obtain the abelian cost $1 + \delta_k$.
\end{proof}

We record two properties of $Z(k)$ used in Sections~\ref{sec:log-pairs}--\ref{sec:orbifold}. First, we have $Z(k) \gg E_k$; in the abelian case, this holds as well since $D_k \le f$. Second, when we adjoin a fixed number field $K'$, we increase $Z(k)$ by at most a constant factor: we append a bounded step to each tower containing $k$, whose normalized different is bounded by the derivative at a fixed integral generator of $K'$, and in the abelian case we first pass to the cyclotomic presentation, even when $k K'$ is nonabelian.

\section{Sharpness and endpoint constructions}\label{app:optimality}

\subsection{Two endpoint tests without ample error}\label{sec:endpoint-tests}

Let $m \ge 2$ over $\QQ$. Even with a fixed positive multiplier on $R_F(x)$, no inequality holds with discriminant slope~$1$ everywhere, or with slope~$1/2$ outside an arbitrary proper configuration exception, if the error term is only $O(1)$.

\smallskip
\noindent\emph{(1) Global slope~$1$.}
Let $x$ be a root of $X^m - T(X-1)$ with $T := a u^j/b > 0$, where $b$ is a fixed prime not dividing $m(m-1)$, $p$ and $l$ are distinct large primes with
\[
 v_p(a) = 1,\qquad
 b \nmid a,\qquad
 \frac{a}{b} \equiv T_0 := \frac{m^m}{(m-1)^{m-1}} \pmod{l},
\]
and $u > 1$ satisfies $u \equiv 1 \pmod{pb}$ and $u \equiv 1 + l \pmod{l^2}$. Since $u$ generates the principal units in $\ZZ_l^\times$, for any $i \ge 1$ we find arbitrarily large $j$ with $\ord_l(T - T_0) = 2i + 1$. The polynomial $X^m - T(X-1)$ is Eisenstein at $p$, with discriminant $\pm T^{m-1}(m^m - (m-1)^{m-1}T)$. Modulo $l$, only the double root $m/(m-1)$ repeats, so by Hensel's lemma a quadratic factor of odd discriminant valuation splits off over $\QQ_l$ and contributes valuation~$1$ to $\disc F$ at $l$, while the fixed primes contribute $O_m(1)$. Thus we have
\[
 h(x) = \frac{\log T}{m} + O(1),\qquad
 \delta_F \le \frac{\log T - 2i\log l}{m} + O(1),\qquad
 R_F(x) = O(1).
\]

\smallskip
\noindent\emph{(2) Generic configuration slope~$1/2$.}
We set $b := m - 1$ and $G(Z) := Z^m - Z$. We let $z$ be a root of $G - tQ$ ($\deg Q \le b$, integral) and set $x := z^b$. We fix distinct large primes $l, l'$ such that:
\begin{itemize}
\item modulo $l$, $G - Q$ has one double root off $\{G = 0\}$ and simple roots elsewhere; since $Q \neq 0$ at the double root, over $\FF_l[[t-1]]$ the separated quadratic factor has constant term of valuation~$1$, so the $t$-discriminant vanishes simply at $t \equiv 1 \pmod{l}$;
\item modulo $l'$, $G - Q$ is irreducible.
\end{itemize}
As $Q$ varies, $G - Q$ sweeps out all monic polynomials of degree~$m$, so this congruence class is Zariski-dense. Since coordinatewise $b$-th powering on unordered $m$-tuples is finite and dominant, we choose $Q$ that avoids image coincidences, the given proper exceptional locus, and all zeros of $G$. We set $t = u^j$ with $u \equiv 1 \pmod{l'}$ and $u \equiv 1 + l \pmod{l^2}$. For arbitrarily large $j$, the discriminant has order $2i+1$ at $l$, we have $F = \QQ(x) = \QQ(z)$, and when we evaluate at the roots of $G$, we see that both $z$ and $z^b - 1$ are units outside fixed support. Hence we have
\[
 h(x) = \frac{b\log t}{m} + O(1),\qquad
 \delta_F \le \frac{2b\log t - 2i\log l}{m} + O(1).
\]

In both constructions, we can also obtain full symmetric Galois group $S_m$ for $m > 2$. In family~(1), the reciprocal polynomial at $b$ has a tame inertia block of index $m - 1$. In family~(2), we require squarefree splitting type $(m-1, 1)$ at one extra prime with $u \equiv 1$, so we obtain an $(m-1)$-cycle alongside the transposition at $l$.

\subsection{Optimality}\label{sec:optimality}

Throughout this subsection, $H$ is the hyperplane height on $\PP^n$ and $d := \deg D$. We use one simple fact: along a rational line in $\PP^n$, an effective residual divisor of degree $a$ adds at most $a H + O(1)$ to reduced counting functions.

\begin{claim}[Sharpness of $\beta = 1$ and $\beta = 1 - n/2$]
For every $n \ge 1$ and $m \ge 2$, the discriminant slope $\beta = 1$ in Theorem~\ref{thm:5} and the signed slope $\beta(n) = 1 - n/2$ in Theorem~\ref{thm:6} cannot be lowered for either:
\begin{enumerate}[label=(\alph*)]
\item $D$ a union of $n+2$ rational hyperplanes in general position in $\PP^n$ (already over $k = \QQ$), or
\item $D$ any smooth hypersurface of degree $d \ge n + 2$ in $\PP^n$ (over varying base fields $k$).
\end{enumerate}
\end{claim}

\begin{proof}
\emph{Point scope, $\beta = 1$.} For $n+2$ hyperplanes in general position, we take a general rational line through the intersection point of $n$ of them. Such a line meets $D$ in $3$ points, and these lines sweep out $\PP^n$.

For a smooth hypersurface $D = \{G = 0\}$ of degree $d \ge n + 2$, we choose $P_0 \in \PP^n(\overline{\QQ})$ outside $D$ and outside the given exceptional subset. The $n$ homogeneous equations
\[
 G(Q) = \partial_{P_0} G(Q) = \dots = \partial_{P_0}^{n-1} G(Q) = 0
\]
have a common solution $Q \in \PP^n(\overline{\QQ})$. The line $\overline{P_0 Q}$ has contact order at least $n$ with $D$ at $Q$ and does not lie in $D$, so it meets $D$ in at most $d - n + 1$ distinct points. Let $k$ be a number field over which $\overline{P_0 Q}$ and all points of $\overline{P_0 Q} \cap D$ are defined. We send three of these intersection points to $\{0, 1, \infty\}$, padding if necessary, so that at most $d - n - 2$ further marks remain. Applying family~(1) of Section~\ref{sec:endpoint-tests} with an Eisenstein prime unramified in $k$ (so that $[F:k] = m$), we obtain
\[
 \Delta \le H + O(1),\qquad
 (d - n - 1)H - N_F(D, P) \ge H - O(1).
\]
Since $\overline{P_0 Q}$ meets the exceptional locus in only finitely many points, $\beta = 1$ is sharp.

\emph{Configuration scope, $\beta = 1 - n/2$.} We set $b := m - 1$, and we let $D$ be either a smooth hypersurface of degree $d \ge n + 2$ or a union of $n+2$ hyperplanes in general position. We construct morphisms $f\colon \PP^1 \to \PP^n$ of degree $b$ such that $f^* D$ vanishes to order~$b$ at $0$ and at $\infty$ and has at least $b$ further simple zeros, and such that the evaluation map at $m$ points into $(\PP^n)^m$ is dominant.

To construct $f$, we start with a line meeting $D$ transversely at $d$ smooth points, and we choose coordinates placing three of these points at $[1:0:\dots:0]$, $[0:1:0:\dots:0]$, and $[1:1:0:\dots:0]$. The map
\[
 f_0([U:V]) := [U^b : V^b : 0 : \dots : 0]
\]
sends $0$, $\infty$, and the $b$-th roots of unity to these three points. We now deform all $n+1$ binary forms $(F_0, \dots, F_n)$ of degree $b$ defining $f$, imposing that the first $b$ Taylor coefficients of $f^* G$ vanish at $0$ and at $\infty$. At the point $0 = [0:1]$, whose image is $[0:1:0:\dots:0]$, transversality ensures that $\partial_{F_0}(f^*G)$ is invertible modulo $z^b$, whereas by Euler's identity for homogeneous polynomials $\partial_{F_1}(f^*G)$ vanishes modulo $z^b$. At $\infty = [1:0]$, the roles of $F_0$ and $F_1$ are reversed. Hence these $2b$ equations are independent; we solve them for $(F_0, F_1)$ and let $(F_2, \dots, F_n)$ vary freely. Taking $m = b + 1$ distinct nonzero finite points outside $f^{-1}D$, we see that transverse deformations of $(F_2,\dots,F_n)$ interpolate arbitrary values while moving each source point supplies the remaining tangent direction. Thus the evaluation at $m$ points is dominant on this component, and all open conditions are preserved.

We choose such a morphism $f$ whose variable $m$-tuple generically avoids the given proper exceptional locus in $\Sym^m \PP^n$ and has distinct images off $D$. Let $k$ be a field of definition for $f$ and for all zeros of $f^*D$. Choosing $b$ simple zeros $a_1,\dots,a_b$ of $f^*D$, we set
\[
 B := \{0, \infty, a_1, \dots, a_b\},\qquad
 G_0(Z) := Z\prod_{i=1}^b (Z - a_i).
\]
We add the one-dimensional configuration exception of~\eqref{eq:thm6}, with a small $\eta > 0$, to the excluded source tuples. As $Q$ ranges over the polynomials of degree at most $b$, the difference $G_0 - Q$ runs through all monic polynomials of degree~$m$. We fix a large prime $\mathfrak{p}$ of $k$. The integral polynomials $Q$ for which $G_0 - Q$ is irreducible modulo $\mathfrak{p}$, $Q(a_i) \neq 0$, and the root tuple at $t = 1$ avoids all exclusions form a Zariski-dense congruence class. Letting $t$ run through the powers of an integer $\equiv 1 \pmod{\mathfrak{p}}$, we see that all but finitely many $t$ avoid the exclusions, and for any root $z$ of $G_0 - tQ$ we have $F = k(z) = k(f(z))$. Since $z$ is integral away from a fixed support, we have $N_F(B, z) = O(1)$, and $\deg_t \Disc(G_0 - tQ) \le 2b$. From the proved case $n = 1$ of~\eqref{eq:thm6} and the height bounds for monic polynomials, we obtain
\[
 m h(z) = \log t + O(1),\qquad
 2(b - \eta)h(z) - O(1) \le \Delta \le 2b h(z) + O(1),
\]
\[
 H(f(z)) = b h(z) + O(1),\qquad
 N_F(D, f(z)) \le (d - 3)H(f(z)) + O(1),
\]
where the last bound accounts for the residual divisor of degree $(d - 3)b$. Given any candidate slope $\beta < 1 - n/2$, we choose $\eta, \varepsilon > 0$ with
\[
 \varepsilon + \max(2\beta, 2\beta(1 - \eta/b)) < 2 - n;
\]
then the points $f(z)$ contradict~\eqref{eq:thm6} with slope $\beta$. Note that the \emph{lower} bound on $\Delta$ is essential whenever $\beta < 0$.

For $n+2$ rational hyperplanes, we take $k = \QQ$ and place three of them along the first three coordinate hyperplanes. Consider
\[
 f(z) := \bigl[1 : z^b : c\prod_{i=1}^b (z - a_i) : R_3(z) : \dots : R_n(z)\bigr],\qquad
 \deg R_j \le b.
\]
We hit a general $m$-tuple by taking $b$-th roots of its first affine coordinates and interpolating $R_3, \dots, R_n$. Since rational parameters are dense, the $G_0 - tQ$ construction carries over unchanged; for $n = 1$, we use family~(2) of Section~\ref{sec:endpoint-tests} instead.
\end{proof}

\section{Proofs of the proximity, proper-intersection, and extended \texorpdfstring{$abc$}{abc} bounds}\label{app:proximities}

\subsection{Linear-series proximity bound and \texorpdfstring{Theorem~\ref{thm:7}}{Theorem 7}}\label{sec:subspace-proof}

\begin{proof}[Proof of the linear-series proximity bound]
For each basis $I$ of $V$, let $s_I := \prod_{i \in I} s_i \in H^0(T, L^r)$ be the product of its $r$ sections. On $T \times \PP^1$ we principalize the ideal sums $\mathcal{I}(s_I) + \mathcal{I}(\{0,\infty\})$ simultaneously for all bases $I$, and we resolve their supports to a strict normal crossings divisor $B$. Let $A_I$ be the resulting ideal divisor of $\mathcal{I}(s_I) + \mathcal{I}(\{0,\infty\})$, and set $A := \max_I A_I$, componentwise. Every component of $B$ maps both to a zero of some section and to $\{0,\infty\}$. Up to $O(1)$, the height $h_{A_I}$ equals the sum of the two local height minima. We keep the notation $V$ and $L$ for the pullbacks to this resolution.

In a local frame, we build rows as follows. Starting at order~$0$, we apply ordered products of logarithmic derivations tangent to $B$ to a fixed basis of $V$, and we let $r_j$ be the generic increase of rank at order $j$. We claim that the rank cannot stall before it reaches $r$. Indeed, suppose that it did; then the row span would be closed under all derivations. Since its reduced echelon basis has constant pivot entries, the derivatives of this basis lie in the span and have zero pivot entries, so they vanish. In characteristic zero, since the variety is geometrically integral, the constants are exactly the ground field; thus the span would give a nontrivial constant linear relation on $V$, which is impossible. Hence $r_j \ge 1$ until rank~$r$ is reached, and we have
\[
 \sum_j j r_j \;\le\; \binom{r}{2}.
\]
When we take minors using $r_j$ rows of each order $j$, we obtain a nonzero morphism into the exterior jet bundle
\[
 L^r \otimes \bigotimes_j \bigwedge^{r_j}\bigl(\Sym^j \Omega^1(\log B)\bigr).
\]
By the cumulative rank counts, replacing any row by a lower-order row makes the determinant vanish, so commutator terms and derivatives of frame changes cancel identically; a change of basis in $V$ only multiplies the tensor by its constant determinant. Along each component of $B$, logarithmic derivations preserve every power of the local defining ideal; hence the tensor vanishes to order at least $A_I$ for every $I$, and therefore to order at least $A = \max_I A_I$. Setting $M := \OO(A) \otimes L^{-r}$, we obtain from~\eqref{eq:tensor-height}
\[
 h_A(Q) - r h_L(Q) \le c(N_F(B, Q) + \Delta) + o(H),
\]
along any generic sequence $Q$, with $c = \binom{r}{2}$ in general. When the projective differential rank is $r - 1$, only orders $0$ and $1$ occur, a single exterior power suffices, and we obtain $c = 1$.

To localize to $S$, we build a generic lift $Q$ over $P$ using one auxiliary coordinate $\lambda \in F^\times$. At each finite place $w \in S$, we let $n_w \in \ZZ_{\ge 0}$ be the largest product proximity $\max_I \sum_{i \in I} \ord_w(s_i(P))$, raised by a nonnegative integer at the fixed bad primes; we set $n_w := 0$ for $w \notin S$ and define the ideal
\[
 \mathfrak{a} := \prod_{w \in S} \mathfrak{p}_w^{n_w}.
\]
At the infinite places, we choose numbers $k_\tau \ge 0$, compatible with complex conjugation, that dominate the largest product proximity so that both their mean and $(\log N\mathfrak{a})/D_F$ are $O(H)$. We then pick radii $\exp(k_\tau + c_0)$ whose product is $N\mathfrak{a}$; thus $|c_0| = O(H)$. Also, since $[F:k] \le m$ and $\Delta = O(H)$, we have $E_F = O(H)$.

We now apply the single-ideal avoidance construction of Section~\ref{sec:boundary-transfer} with a parameter $R$: we avoid the primes above rational primes $\le R$ outside $S$, and we use a scaled center $\ge 2\exp(-c_0)$. Thus we obtain $\lambda \in F^\times$ covering every prescribed contact at $0$ and $\infty$, with
\[
 h(\lambda) = O(H) + O_R(1),\qquad
 \mathbb{E}\bigl[\text{extra contacts outside } S\bigr] \;\le\; \frac{O(H)}{R} + O(1),
\]
where the first implied constant is independent of $R$. By multiplying $\lambda$ by an integer $j \in \{1,\dots,J\}$, we avoid any fixed finite list of proper subsets upstairs at a support cost of at most $\log J$. We take a diagonal sequence in which $R$ and $J$ tend to infinity slowly; hence we obtain a generic lift $Q$ of ample height $O(H)$ with
\[
 N_F(B, Q) \le s(S) + o(H),\qquad
 h_A(Q) \ge \sum_{w \in S} \max_I \sum_{i \in I} \lambda_{i,w}(P) - O(1).
\]
This proves~\eqref{eq:lin-series}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:7}]
For $c = 1$, we apply~\eqref{eq:lin-series} directly to the full linear series $V = H^0(\PP^n, \OO(1))$, with $H := h(P)$. For $c = n(n+1)/2$, we consider a sequence of violations avoiding each proper geometric linear subspace in turn. Its minimal geometric locus spans $\PP^n$; hence restriction to a smooth projective resolution $T$ of this locus is injective on the span of the linear forms, so each basis in the maximum stays linearly independent. Let $K' \subseteq F$ be the minimal field of definition of the locus. When we adjoin $K'$ to $k$, we multiply $Z(k)$ by at most a constant (by Section~\ref{sec:cyclic-steps}) and lower $\Delta$. We then apply~\eqref{eq:lin-series} on $T$ to obtain~\eqref{eq:thm7}.

We now check that both constants are sharp.
\begin{itemize}
\item \emph{Case $c = 1$:} We take $n+2$ general hyperplanes and a rational line through the intersection point of $n$ of them that misses the exceptional locus, as in Section~\ref{sec:optimality}, and we place the support of the three marks and the bad places into $S$. Then we have $M_S(P) = (n+2)h(P) + O(1)$. Over $\QQ$, with $x = 2^j$ we have $s(S) \le h(x) + O(1)$, whereas family~(1) of Section~\ref{sec:endpoint-tests} gives $s(S) = O(1)$ and $\Delta \le h(x) + O(1)$ in every exact degree $m \ge 2$.
\item \emph{Case $c = n(n+1)/2$:} We take the rational normal curve $P(x) = [1 : x : \dots : x^n]$ and the two bases restricting to $\{x^i\}_{i=0}^n$ and $\{(x-1)^i\}_{i=0}^n$. At the finite places, we use an integral unimodular change of basis; at infinity, we evaluate in the three neighborhoods of $\{0, 1, \infty\}$. Thus we obtain
\[
 M_S(P) \ge 3c\,h(x) - O(1),\qquad
 (n+1)h(P) = 2c\,h(x).
\]
Since a finite union of proper linear subspaces meets the rational normal curve in only finitely many points, we see from the same two test families that $c = \binom{n+1}{2}$ is optimal separately on $s(S)$ and on $\Delta$. \qedhere
\end{itemize}
\end{proof}

\subsection{Relative Autissier inequality}\label{sec:proper-int-proof}

\begin{proof}[Proof of the relative Autissier inequality]
We use the Autissier filtration of~\cite[\S 4.2]{RV}. Let $\mathbf{a} = (a_1, \dots, a_q) \in \ZZ_{\ge 0}^q$ be a weight vector whose support $\supp(\mathbf{a}) := \{i : a_i > 0\}$ satisfies $\bigcap_{i \in \supp(\mathbf{a})} D_i \neq \emptyset$. For each $t \in \ZZ_{\ge 0}$ we define an ideal sheaf $\mathcal{I}_{\mathbf{a}, t} \subset \OO_X$ by its stalks: at a point $p \in X$,
\[
 \mathcal{I}_{\mathbf{a}, t, p} := \Bigl\langle \prod_{i \in \supp(\mathbf{a})} x_i^{e_i} \;:\; \sum_{i \in \supp(\mathbf{a})} a_i e_i \ge t \Bigr\rangle \subset \OO_{X, p},
\]
where $x_i \in \OO_{X, p}$ is a local equation of $D_i$ at $p$. This gives a decreasing filtration of $V := H^0(X, NL)$, namely
\[
 \mathcal{F}_{\mathbf{a}}^t := H^0(X, \mathcal{I}_{\mathbf{a}, t} \otimes \OO_X(NL)).
\]
Set $\mu(\mathbf{a}) := \sum_{t \ge 1} \dim \mathcal{F}_{\mathbf{a}}^t$. This is the sum of the filtration jumps in any basis of $V$ adapted to $\mathcal{F}_{\mathbf{a}}^\bullet$, and for an arbitrary basis the sum of the jumps is at most $\mu(\mathbf{a})$.

We now show that $\mu(\mathbf{a} + \mathbf{b}) \ge \mu(\mathbf{a}) + \mu(\mathbf{b})$. Fix a point $p \in X$. If some $x_i$ with $a_i + b_i > 0$ is a unit in $\OO_{X,p}$, then $\mathcal{I}_{\mathbf{a}+\mathbf{b}, t+t', p} = \OO_{X,p}$, and there is nothing to prove at $p$. Otherwise, by proper intersection, the local equations $\{x_i : i \in \supp(\mathbf{a} + \mathbf{b})\}$ form a regular sequence in $\OO_{X,p}$. Hence the ring homomorphism $K[T_i] \to \OO_{X,p}$, $T_i \mapsto x_i$, is flat. In $K[T_i]$ the intersection of two monomial ideals is generated by the componentwise maxima of the exponents, and by flatness the same holds after extension to $\OO_{X,p}$. This gives
\[
 \mathcal{I}_{\mathbf{a}, t, p} \cap \mathcal{I}_{\mathbf{b}, t', p}
 \;=\; \Bigl\langle \prod_i x_i^{\max(e_i, e'_i)} : \sum_i a_i e_i \ge t,\; \sum_i b_i e'_i \ge t' \Bigr\rangle
 \;\subseteq\; \mathcal{I}_{\mathbf{a}+\mathbf{b}, t+t', p}.
\]
Hence $\mathcal{F}_{\mathbf{a}}^t \cap \mathcal{F}_{\mathbf{b}}^{t'} \subseteq \mathcal{F}_{\mathbf{a}+\mathbf{b}}^{t+t'}$. Now choose a basis of $V$ that is adapted to both flags $\mathcal{F}_{\mathbf{a}}^\bullet$ and $\mathcal{F}_{\mathbf{b}}^\bullet$ at once. For this basis, each jump for $\mathbf{a}+\mathbf{b}$ is at least the sum of the jumps for $\mathbf{a}$ and for $\mathbf{b}$, and therefore $\mu(\mathbf{a} + \mathbf{b}) \ge \mu(\mathbf{a}) + \mu(\mathbf{b})$. For a coordinate vector $\mathbf{e}_i$ we have $\mu(\mathbf{e}_i) = B_i(N)$. By induction, $\mu(\mathbf{a}) \ge \sum_{i=1}^q a_i B_i(N)$.

Now fix a place $w \in S$. After discarding bounded errors, we may assume that the positive proximities $\lambda_i := \lambda_{D_i, w}(P) > 0$ occur only on divisors that meet at a common point. Fix a large integer $b \ge 1$, and set
\[
 \theta_w := \sum_i \lambda_i > 0,\qquad
 a_i := \lfloor b \lambda_i / \theta_w \rfloor.
\]
Every section $s \in \mathcal{F}_{\mathbf{a}}^t$ satisfies
\[
 \lambda_w(s(P)) \ge t\theta_w / b - O(1),
\]
directly from the definition of $\mathcal{I}_{\mathbf{a}, t}$. Letting $I$ run over the finite collection of adapted bases for all vectors $\mathbf{a} \in \{0, \dots, b\}^q$ supported on intersecting divisors, we obtain
\[
 \max_I \sum_{s \in I} \lambda_w(s(P))
 \;\ge\; \frac{\theta_w}{b}\mu(\mathbf{a}) - O(1)
 \;\ge\; \sum_{i=1}^q B_i(N)\lambda_i - \frac{\theta_w}{b}\sum_{i=1}^q B_i(N) - O(1).
\]
We take $b$ large enough to preserve a factor $(1 - \rho)$, sum over $w \in S$, apply~\eqref{eq:lin-series} to the $r_N$-dimensional space $V = H^0(X, NL)$, and divide by $N r_N (1 - \rho)^2$; thus we obtain~\eqref{eq:autissier}.
\end{proof}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:8}}{Theorem 8}}\label{sec:extended-abc-proof}

\begin{proof}[Proof of Theorem~\ref{thm:8}]
\noindent\emph{Properties of $E(a)$ and reduction to a generic locus.}
We define $c_1 := a_1$ and $c_j := \max(a_j, c_{j-1} + 1)$ for $2 \le j \le s$. Then $c_j = j - 1 + \max_{1 \le i \le j}(a_i - i + 1)$, so we have
\begin{equation}\label{eq:E-binom}
 E(a) = \binom{s}{2} - \sum_{j=1}^s (c_j - a_j).
\end{equation}
From~\eqref{eq:E-weight} and~\eqref{eq:E-binom}, we see that $E(a)$ is invariant under uniform shifts $a_j \mapsto a_j + d$, that $0 \le E(a) \le \binom{s}{2}$, and that $E(a)$ does not decrease when we multiply $a$ by an integer $q \ge 1$. Also, $E$ is superadditive on any partition of $a$ into sorted sublists $a^{(1)}, \dots, a^{(p)}$:
\[
 E(a) \;\ge\; \sum_{\alpha=1}^p E\bigl(a^{(\alpha)}\bigr).
\]
Indeed, suppose $a_j$ lies in $a^{(\alpha)}$, and let $i \le j$ be an index in~\eqref{eq:E-weight}. If we let $i' \ge i$ be the first index of $a^{(\alpha)}$ with $i' \ge i$ (which exists since $j$ is one such index), then we have $a_{i'} \ge a_i$, and the position of $i'$ inside $a^{(\alpha)}$ is at most $i$; hence each summand of $E(a)$ dominates the corresponding summand of $E(a^{(\alpha)})$.

Suppose for contradiction that~\eqref{eq:thm8} fails along a sequence with $h \to \infty$, $Z(k) = o(h)$, and $\Delta = O(h)$. We pass to the minimal geometric locus of this sequence inside the hyperplane $x_0 + \dots + x_n = 0$. As in Section~\ref{sec:subsheaf}, we adjoin to $k$ the fixed field of definition of this locus inside $F$. We may also assume that $F = k(P)$, since over a place $v$ of $k(P)$ the valuation orders are multiplied by $e_w$ and we have
\[
 E(e_w a) + C_n(e_w - 1) \ge e_w E(a).
\]
When we sum this with the residue degrees and the relative different, we see that $R_E + C_n\Delta$ does not decrease as we enlarge $F$. We take a smooth projective resolution $X$ of the minimal locus and let $B \subset X$ be the reduced strict normal crossings preimage of the coordinate boundary. We let $L$ be the pullback of $\OO(1)$, and we write $f_0, \dots, f_n \in H^0(X, L)$ for the pulled-back coordinate sections, which are base-point-free. Then the lifted points form a generic sequence of ample height $O(h)$ on $X$, and also on every fixed birational model we use below.

\smallskip
\noindent\emph{Constant linear relations and the exterior tensor.}
We set $r := \dim \operatorname{span}\{f_0, \dots, f_n\}$. Then the constant linear relations among $f_0, \dots, f_n$ form a space of dimension $t := n + 1 - r$. We choose a basis of this space whose first row is $(1, \dots, 1)$ and write $b_0, \dots, b_n \in K^t$ for its columns, so that
\[
 \sum_{i=0}^n b_i f_i = 0.
\]
We claim that the vector sections $b_i f_i$ satisfy no further scalar linear relation, even over $\overline{K}$. Suppose $\sum_{i=0}^n z_i b_i f_i = 0$; then $\diag(z_0, \dots, z_n)$ preserves the space of relations. If the entries $z_i$ are not all equal, then some polynomial in $\diag(z_0, \dots, z_n)$ projects onto a proper nonempty eigenspace; when we apply it to $(1, \dots, 1)$, we obtain a vanishing proper subsum, which is impossible.

As in Section~\ref{sec:subspace-proof}, we form rows of logarithmic derivatives indexed by pairs $(\nu, \alpha)$, where $\nu \in \{1, \dots, t\}$ is an output coordinate and $\alpha$ is a differential monomial. The rank at order~$0$ is $t$, and by the no-plateau argument of Section~\ref{sec:subspace-proof}, the total rank is $n$. The rank jumps $r_j$ satisfy
\[
 W := \sum_j j r_j \le \binom{r}{2} \le C_n.
\]
Since $\sum_{i=0}^n b_i f_i = 0$, the columns sum to zero, so the $n \times n$ minors with order counts $(r_j)$ that omit a single column all agree up to sign. By the cancellation of lower-order terms from Section~\ref{sec:subspace-proof}, we divide by $\prod_{i=0}^n f_i$ and obtain a nonzero morphism over the field of definition,
\[
 \Psi \colon L \longrightarrow \bigotimes_j \bigwedge^{r_j}\bigl(K^t \otimes \Sym^j \Omega^1_X(\log B)\bigr).
\]
To check that $\Psi$ is regular along any boundary component of $B$, we omit a column that is a local unit there: logarithmic derivatives preserve column valuations, even after any further blow-up along the boundary.

\smallskip
\noindent\emph{Normal-direction valuation bound.}
Let $\eta$ be the generic point of a component $u = 0$ of $B$, and let $\mathcal{R} := \OO_{X,\eta}$ be the corresponding discrete valuation ring with uniformizer $u$. We choose \'etale coordinates $u, y_2, \dots$ and a local frame of $L$, and we write $\delta := u\partial_u$. We omit one unit column and sort the $u$-valuations of the other $n$ columns as $a = (a_1, \dots, a_n)$. Let $\Psi_{\text{comp}}$ be a component of $\Psi$ involving $A$ normal differentiations among its $W$ operators. We claim that
\begin{equation}\label{eq:normal-order}
 \ord_u(\Psi_{\text{comp}}) \;\ge\; \max\bigl(0,\, A - E(a)\bigr).
\end{equation}

To prove~\eqref{eq:normal-order}, we rescale each derivative row containing $i$ applications of $\delta$ by $u^{-i}$. For a fixed total order $j$, we pass over the function field to the quotient of the row span by the rows of order $< j$, and we let $\Lambda_j$ be the $\mathcal{R}$-lattice generated by the scaled rows of order $j$, which has rank $r_j$. We choose a basis of $\Lambda_j$ greedily modulo $u$ for a monomial order compatible with applying any single derivation and with a fixed tie-break on the output coordinates. By Nakayama's lemma, the chosen rows form an $\mathcal{R}$-basis of $\Lambda_j$. Since changes of graded basis are integral over $\mathcal{R}$, lower-order terms vanish in the quotient, and restriction to any $n$ columns is injective (since $\sum b_i f_i = 0$), the scaled determinant of the chosen rows attains the minimum $\ord_u$ among all choices with order counts $(r_j)$.

The chosen set of indices is closed under removing a single derivation. Indeed, modulo lower orders, any skipped row is an $\mathcal{R}$-linear combination of earlier rows of order $j$, plus $u$ times a combination of all rows of order $j$. When we lift this relation with rational coefficients on the lower rows and apply a tangential derivation $\partial_{y_m}$ or $u^{-1}\delta = \partial_u$, we move coefficients and scales only into earlier or lower orders, so every successor of a skipped row is skipped as well.

We now partition the chosen rows by their tangential multi-index and output coordinate. Each group of size $s$ then consists of the normal orders $0, 1, \dots, s - 1$, and we expand the determinant by Laplace expansion along these groups. A single group, placed on its assigned columns $g_1, \dots, g_s$ with $\ord_u(g_j) \ge a_j$, contributes the unscaled determinant
\[
 \det\bigl(\delta^i g_j\bigr)_{0 \le i < s,\; 1 \le j \le s}.
\]
We pass to the $u$-adic completion $\widehat{\mathcal{R}} \cong \kappa[[u]]$, where the coefficient field $\kappa$ lifts the separable residue extension and $\delta$ annihilates $\kappa$, and we write $g_j = \sum_{e \ge a_j} \gamma_{j,e} u^e$ with $\gamma_{j,e} \in \kappa$. Since $\delta^i u^e = e^i u^e$, we have
\[
 \det\bigl(\delta^i g_j\bigr)_{0 \le i < s,\; 1 \le j \le s}
 \;=\; \sum_{e_1 \ge a_1,\dots, e_s \ge a_s} \Bigl(\prod_{j=1}^s \gamma_{j, e_j}\Bigr) \Bigl(\prod_{1 \le j_1 < j_2 \le s} (e_{j_2} - e_{j_1})\Bigr) u^{e_1 + \dots + e_s}.
\]
Every term with a repeated exponent vanishes because of the Vandermonde factor $\prod_{j_1 < j_2}(e_{j_2} - e_{j_1})$. In any surviving term, the exponents are distinct and satisfy $e_j \ge a_j$ for each $j$. Since only $e_1, \dots, e_{j-1}$ can be smaller than $a_j$, the $j$-th smallest exponent is at least $a_j$, and it is strictly larger than the $(j-1)$-st smallest exponent. By induction, the $j$-th smallest exponent is at least $c_j$, with $c_j$ as in~\eqref{eq:E-binom}; hence we obtain
\[
 \ord_u \det\bigl(\delta^i g_j\bigr)
 \;\ge\; \sum_{j=1}^s c_j
 \;=\; \sum_{j=1}^s a_j + \binom{s}{2} - E(a_{\mathrm{grp}}).
\]
We divide by $\prod_{j=1}^s u^{a_j}$ and rescale the $s$ rows by $\prod_{i=0}^{s-1} u^{-i} = u^{-\binom{s}{2}}$, so we have $u$-valuation at least $-E(a_{\mathrm{grp}})$. When we sum over all groups and apply superadditivity of $E$ on partitions, we bound the minimizing scaled determinant, and hence every scaled determinant, below by $-E(a)$. We restore the row scale factor $u^A$ and obtain $u$-valuation at least $A - E(a)$; together with regularity, this proves~\eqref{eq:normal-order}.

\smallskip
\noindent\emph{Arithmetic evaluation.}
We evaluate $\Psi$ via~\eqref{eq:tensor-height} on the resolved conjugate locus. Away from $B$, each differential slot costs at most $e_w - 1$. At a contact of order $q \ge 1$ with a single branch, only the $A$ normal logarithmic slots cost one extra order each; by~\eqref{eq:normal-order}, the total $w$-adic valuation cost is therefore at most
\[
 W(e_w - 1) + A - q\max\bigl(0,\, A - E(a)\bigr) \;\le\; W(e_w - 1) + E(qa).
\]
Indeed, if $A \le E(a)$, then $A \le E(a) \le E(qa)$. If instead $A > E(a)$, then we have
\[
 A - q(A - E(a)) = E(a) - (q - 1)(A - E(a)) \le E(a) \le E(qa).
\]
Outside finitely many primes, generic divisibility spreads to single-branch charts, on which the actual orders are $q$ times the branch orders. At crossings of the boundary, we use the trivial bound $W(e_w - 1) + W$. We also perform $R$ successive blow-ups of the codimension-$\ge 2$ strata of the current reduced total boundary (strict transforms of $B$ together with all exceptional divisors), in increasing order of stratum dimension as in Section~\ref{sec:mod-lattice}. Since generic ranks are birational invariants, the remaining crossings have total weight at most $(h_B(P) + O(1))/R$ on the initial model. Pairing with the small dual basis, we obtain
\[
 h \le R_E + C_n\Delta + O_n(1)\frac{h_B(P) + O(1)}{R} + o_R(h).
\]
Since $h_B(P) = O(h)$, we divide by $h$, take the $\limsup$, and let $R \to \infty$ to contradict the choice of violating sequence; this proves Theorem~\ref{thm:8}.
\end{proof}

\section{Proofs for moving powerful values, common exponents, and generalized Fermat}\label{app:orbifold}

\subsection{Moving squarefree binary forms}\label{sec:moving-forms-proof}

\begin{proof}[Proof of the squarefree-form bound]
For fixed forms, we group the roots of each $f_i$ and apply~\eqref{eq:orbifold} on $\PP^1$. For varying forms, we induct on irreducible closed subvarieties $\mathcal{P}$ of the coefficient space. Over a dense smooth open subset $\mathcal{P}^\circ \subseteq \mathcal{P}$, the marked root divisors remain disjoint and finite \'etale over $\mathcal{P}^\circ$. We take a smooth projective resolution $\widetilde{\mathcal{P}} \to \mathcal{P}$; on $\widetilde{\mathcal{P}} \times \PP^1$, we resolve the closures of the horizontal root divisors to strict normal crossings without modifying the open family over $\mathcal{P}^\circ$. On the generic fibre $\PP^1$, we have $\deg K_{\PP^1} = -2$ and $\deg E_i = d_i$. We subtract the matching multiple of $\{\infty\}$ and trivialize rationally; thus we obtain a vertical divisor whose positive and negative parts are bounded, after passing to large powers, by pullbacks of fixed effective base sections on $\widetilde{\mathcal{P}}$. After shrinking $\mathcal{P}^\circ$ if needed, we have
\[
 h_{\mathrm{vert}} = O\Bigl(1 + \sum_i H_i\Bigr),\qquad
 h_{\mathrm{amp}} = O\Bigl(1 + \sum_i H_i + h(x)\Bigr).
\]
Away from fixed primes and bad parameter reductions, primitive evaluation orders agree with geometric intersection orders. Since the bad reductions lie on a fixed hypersurface missing the generic point of $\mathcal{P}$, they have reduced mass $O(1 + \sum_i H_i)$, and each such prime contributes at most~$1$ to $R_c$. We now apply~\eqref{eq:orbifold} with a small tolerance. Any proper exceptional component dominating $\mathcal{P}$ is generically finite over $\mathcal{P}$, so it imposes an algebraic equation on $x$ over the parameter field; by root-height bounds, we obtain $h(x) = O(1 + \sum_i H_i)$. Every other exceptional component projects into a proper closed subset of $\mathcal{P}$. When we enlarge $k$ and $F$ by a component field, we scale $Z(k)$ by a constant, shift $\Delta$ by $O(1)$ (Section~\ref{sec:cyclic-steps}), and do not increase normalized deficits, which closes the induction. For raw affine values rather than primitive ones, we add primes of nonunit content to $S$ or charge them separately.
\end{proof}

\subsection{Common-exponent bound}\label{sec:powered-proof}

\begin{proof}[Proof of the common-exponent bound]
We set $h_x := h([x_1:\dots:x_N])$, so that $p h_x \le H + (N-1)h_c$. We apply~\eqref{eq:powered-ext-abc} over the subfield $F_0 \subseteq F$ generated over $k$ by all ratios $x_i/x_j$ and $A_i/A_j$, where the common-minimum condition holds automatically. Next, we show that
\[
 \delta_{F_0} - \delta_k \ll_{m,N} 1 + h_x + h_c.
\]
By avoiding at most $\binom{m}{2}$ hyperplanes on a bounded integer grid, we find a generator $\theta$ of $F_0/k$ that is a bounded integer linear combination of these ratios. At every finite place of residue characteristic strictly greater than $m$, some residue value is missed by the conjugates of $\theta$, and we apply a local integral projective transformation to move it to $\infty$. By the monogenic estimate, the primitive binary discriminant then bounds the local field discriminant. Summing via Gauss multiplicativity and the product formula, we obtain $O_m(1 + h(\theta))$, while small residue characteristics contribute $O_m(1)$. For large $p$, we absorb $h_x$ and apply the lower bound $h_x \gg_m 1/B(k)$ of Amoroso--Zannier~\cite[Theorem~1.1]{AZ} for abelian $k$ and Voutier~\cite{Vou} at relative degree at most $m$ for general $k$; we absorb bounded values of $p$ into the implied constant.
\end{proof}

\subsection{Unit lifting and the two discriminant tests}\label{sec:unit-lifting}

We fix the number field $F$ and coefficients $A_i$. By~\eqref{eq:powered-hyperplane} and Northcott's theorem, primitive triples across all hyperbolic signatures $g > 0$ simultaneously yield a single finite set of powered projective points $[T_i]$, extending the fixed-signature finiteness of~\cite{DG}. To classify the lifting fibres, we set $[b_i] := [T_i/A_i]$. Its fractional ideal is principal, so after rescaling we may assume it equals $\OO_F$. Each principal ideal $(b_i)$ is then the $p_i$-th power of a principal ideal, so $b_i = a_i^{p_i} u_i$ with $u_i \in U := \OO_F^\times$. By the generalized Chinese remainder theorem applied to each cyclic summand of the finitely generated abelian group $U$ (replacing $p_i$ by $\gcd(h, p_i)$ on any torsion summand of order~$h$), a lift exists if and only if
\[
 \bigcap_i u_i^{-1} U^{p_i} \neq \emptyset
 \quad\Longleftrightarrow\quad
 \frac{u_i}{u_j} \in U^{\gcd(p_i, p_j)} \quad\text{for all } i, j.
\]

For fixed exponents, $U/U^L$ is finite for $L := \lcm_i p_i$, so lifts are finite modulo $x_i \mapsto v^{L/p_i} x_i$ ($v \in U$). At any unit coordinate, we may replace the exponent by arbitrarily large distinct primes coprime to the remaining exponents; hence an unbounded minimum exponent occurs on a fixed liftable point if and only if all entries are units. For example, over $\QQ(\sqrt{5})$, the golden unit $\varphi = (1+\sqrt{5})/2$ satisfies $\varphi + 1 = \varphi^2$. For pairwise coprime $p, q, r$, we pick arbitrarily large $t \equiv -1, 0, -2 \pmod{p, q, r}$ to obtain nontorsion unit bases
\[
 x = \varphi^{(t+1)/p},\qquad
 y = \varphi^{t/q},\qquad
 z = \varphi^{(t+2)/r}
\]
solving $x^p + y^q = z^r$ with the same powered ratios.

In every exact relative degree $m \ge 2$, both discriminant slopes $\beta = 1$ and $\beta = 1/2$ in~\eqref{eq:powered-hyperplane} ($N = 3$) are necessary even for primitive powers (writing triples before negating the third coordinate; Figure~\ref{fig:fermat-gap}):

\smallskip
\noindent\emph{(1) Unrestricted primitive triples ($\beta = 1$).}
We let $p \to \infty$ run through primes not dividing $m$, and we take $\alpha$ satisfying
\[
 \alpha^m = 2^p(\alpha - 1).
\]
Then $v_2(\alpha) = p/m$, so $F = \QQ(\alpha)$ has degree~$m$ and is totally ramified above~$2$. Since $\alpha$ is a root of $f(X) := X^m - 2^p X + 2^p$, we have
\[
 N_{F/\QQ}(\alpha - 1) = \pm f(1) = \pm 1,
\]
so $\alpha - 1$ is a unit. Hence $(\alpha)^m = (2)^p$, and both the $p$-th and the $m$-th power of the unique prime above~$2$ are principal. Since $\gcd(p, m) = 1$, that prime is principal. By the unit-lifting criterion, $[\alpha : 1 - \alpha : 1]$ lifts to exponents $(p, q, r)$ for any distinct large primes $q, r$, with a nonunit first base and
\[
 R_c = 0,\qquad
 H = \frac{p\log 2}{m} + O_m(1),\qquad
 \Delta \le H + O_m(1).
\]
Here the discriminant bound follows from Section~\ref{sec:endpoint-tests} away from~$2$ and the different bound at~$2$. Letting $g \to 1$, we see that slope~$1$ and field dependence are both necessary even with a nonunit base.

\smallskip
\noindent\emph{(2) Generic primitive triples ($\beta = 1/2$).}
We set $b := m - 1$ and $G(Z) := Z^m - Z$. Working over a number field containing the roots of $G$ and a real quadratic subfield, we choose $L \in \ZZ_{\ge 1}$ clearing denominators in the Lagrange interpolation basis at the $m$ roots of $G$. At a large split rational prime $l \nmid L\disc G$, we pick an irreducible monic degree-$m$ polynomial $f \in \FF_l[Z]$ with $-f(a) \neq \pm 1$ at every root $a$ of $G$; there are asymptotically $l^m/m$ irreducibles and at most $2m l^{m-1}$ are excluded. For each root $a$, we let $u_a$ solve
\[
 U^2 - (2 + L^2 c_a)U + 1 = 0,
\]
with $c_a \in \ZZ$ chosen so that the distinct residual roots modulo $l$ are $-f(a)$ and $-f(a)^{-1}$. These quadratics split in the chosen completion, and we let $k$ be the compositum of the matching roots. Since $(u_a - 1)^2 = L^2 c_a u_a$, each $u_a$ is a global unit satisfying $u_a \equiv 1 \pmod{L}$. By powering a real quadratic unit, we obtain an infinite-order unit $V \equiv 1$ both modulo $L$ and at the chosen prime. We interpolate $Q$ ($\deg Q \le b$) through $u_a V^{j_a}$ ($j_a \ge 0$). Interpolating deviations from~$1$ ensures integrality and $G - Q \equiv f$ at that prime. By invertibility of Lagrange interpolation, such $Q$ are Zariski-dense, so we may fix $Q$ avoiding the proposed configuration exception after $b$-th powering and having distinct images at $t = 1$.

With $t := V^j$ and $z$ a root of $G - tQ$, irreducibility holds for all large $j$, and $F = k(z) = k(z^b)$ avoids the exception. For every root $a$ of $G$, the element $z - a$ is a global unit, since its norm is the unit
\[
 \pm N_{F/k}(z - a) = (G - tQ)(a) = -t\,u_a V^{j_a}.
\]
Since $G(z) = z(z^b - 1) = \prod_a (z - a)$, the elements $x := z^b$ and $1 - x$ are units as well, and we have
\[
 m h(z) = h(t) + O(1),\qquad
 \Delta \le \frac{2m - 2}{m} h(t) + O(1) = 2 h(x) + O(1).
\]
Along this fixed-base family, the unit-lifting criterion realizes $[x : 1 - x : 1]$ by primitive powers of arbitrary pairwise coprime exponents tending to $\infty$, with $R_c = 0$ and $H = h(x) + O(1)$. Hence we have $\beta \ge 1/2$.

\section{Tower-cost specializations for solvable closures and Galois towers}\label{app:tower-bounds}

In this appendix, we deduce the solvable-closure bound $Z(k) \ll u_k^2 E_k$ and the Galois-tower bound $Z(k) \ll D_k^{3/7} E_k$ in~\eqref{eq:Z-specializations} from Theorem~\ref{thm:2}.

\begin{lemma}[Base-extension stability of relative root discriminants]\label{lem:base-ext-disc}
For any finite Galois extension $B/A$ and any finite extension $A'/A$, we have
\[
 \delta_{BA'} - \delta_{A'} \le \delta_B - \delta_A.
\]
\end{lemma}

\begin{proof}
We fix a finite place $v$ of $A$ and a place $w \mid v$ of $B$, and we pick a monogenic integral generator $\alpha$ of $\OO_{B_w}$ over $\OO_{A_v}$. Let $f \in \OO_{A_v}[X]$ be the minimal polynomial of $\alpha$ over $A_v$, and let $g \in \OO_{A'_{v'}}[X]$ be its minimal polynomial over a completion $A'_{v'}$ above $v$. Then $g \mid f$ in $\OO_{A'_{v'}}[X]$, so $g'(\alpha) \mid f'(\alpha)$. Since the local different of $B_w A'_{v'} / A'_{v'}$ divides $(g'(\alpha))$ whereas $\mathfrak{D}_{B_w/A_v} = (f'(\alpha))$, the normalized valuation of the new different in units of $v$ is at most that of the old different. Since $B/A$ is Galois, the old valuation is independent of the choice of place above $v$. Averaging over all places of $A'$ with their local-degree weights, we obtain $\delta_{BA'} - \delta_{A'} \le \delta_B - \delta_A$.
\end{proof}

\begin{proposition}[Solvable normal closure]\label{prop:solvable-cost}
If $k/\QQ$ has solvable normal closure, then $Z(k) \ll u_k^2 E_k$.
\end{proposition}

\begin{proof}
We write $k/\QQ$ as a tower of primitive steps $L/K$ of degree $d$. By the P\'alfy--Wolf bound~\cite[\S 1]{GMP}, each relative Galois closure $C/K$ has degree $[C:K] \le d^4$. Since $L/K$ is primitive and solvable, a minimal normal subgroup of $\operatorname{Gal}(C/K)$ is elementary abelian, transitive, and regular. Hence the permutation action is affine, so every nonidentity element fixes at most $d/2$ letters. Averaging fixed points over any subgroup $J \le \operatorname{Gal}(C/K)$, we obtain
\[
 1 - \frac{\#\mathrm{orbits}(J)}{d} \ge \frac{1}{2}\Bigl(1 - \frac{1}{|J|}\Bigr).
\]
Let $D$ be a decomposition group at a finite prime, with inertia subgroup $I$ and normal lower ramification subgroups $J \trianglelefteq D$. By transitivity, an orbit $D/H$ contributes $[D:H]\sum_J (|J| - |J \cap H|)/|I|$, which equals Hilbert's different formula times the residue degree, including wild inertia. Summing Hilbert's different formula over the lower ramification subgroups $J$ with weights $|J|/|I|$, we obtain $\delta_C - \delta_K \le 2(\delta_L - \delta_K)$. Applying Lemma~\ref{lem:base-ext-disc} repeatedly as we adjoin the Galois closures $C$, we construct a containing field $M \supseteq k$ with $D_M \le D_k^4$ and $\delta_M \le 2\delta_k$ whose tower refines into prime-cyclic steps. Applying Theorem~\ref{thm:2} to $M$, we conclude that $Z(k) \ll u_M^2 E_M \ll u_k^2 E_k$.
\end{proof}

\begin{proposition}[Galois towers]\label{prop:galois-cost}
If $k/\QQ$ admits a tower of Galois extensions, then $Z(k) \ll D_k^{3/7} E_k$.
\end{proposition}

\begin{proof}
We refine the Galois tower into its composition factors. We claim that there is an absolute constant $C > 0$ such that every finite nonabelian simple group $T$ admits a faithful permutation action of degree at most $C |T|^{3/7}$. Combining the classification of finite simple groups with the minimal permutation-degree tables of Guest, Morris, Praeger, and Spiga~\cite[arXiv p.~16]{GMPS} and the standard order formulas for groups of Lie type, we record in Table~\ref{tab:simple-groups} exponents $a$ and $b$ bounding the degree by $O(q^a)$ and the order by $\Omega(q^b)$ up to the projective center (with unitary groups for $j \ge 3$, even orthogonal groups for $j \ge 4$, and rank-one classical groups absorbed into $\PSL_2$).

\begin{table}[ht!]
\centering
\caption{Permutation-degree exponents $a$ (degree $O(q^a)$) and order exponents $b$ (order $\Omega(q^b)$) for finite simple groups of Lie type over $\FF_q$; every family satisfies $a/b \le 3/7$.}\label{tab:simple-groups}
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lcc@{}}
\toprule
\textbf{Simple family} & \textbf{Degree exponent $a$} & \textbf{Order exponent $b$} \\
\midrule
$\PSL_j$, $\PSU_j$ & $j-1$, $2j-3$ & $j^2 - 1$ \\
Symplectic $2j$ and odd orthogonal $2j+1$ & $2j - 1$ & $2j^2 + j$ \\
Even orthogonal $2j$ & $2j - 2$ & $2j^2 - j$ \\
$G_2$, $F_4$, $E_6$, ${}^2 E_6$, $E_7$, $E_8$ & $5, 15, 16, 21, 27, 57$ & $14, 52, 78, 78, 133, 248$ \\
${}^3 D_4$, Suzuki ${}^2 B_2$, small Ree ${}^2 G_2$, ${}^2 F_4$ & $9, 2, 3, 10$ & $28, 5, 7, 26$ \\
\bottomrule
\end{tabular}
\end{table}

The projective center contributes at most a factor $j$ in the first row and a bounded factor in the others, absorbed by the quadratic gap between $a$ and $b$. Alternating groups act naturally on $n$ letters ($n \ll (n!/2)^{3/7}$), and the finitely many sporadic groups are covered by adjusting $C$. Taking a point-stabilizer chain in this action yields step degrees $e_i \le d \le C |T|^{3/7}$ with $\prod_i e_i = |T|$. Since
\[
 \max_{2 \le e \le d} \frac{\sqrt{e}}{\log e} = O\Bigl(\frac{\sqrt{d}}{\log(2d)}\Bigr),\qquad
 \sum_{e_i \text{ in } T} \sqrt{e_i} = O\bigl(|T|^{3/14}\bigr),
\]
and $\prod |T| = D_k$ (with $\sum x_j^c \ll_c (\prod x_j)^c$ for integers $x_j \ge 2$ and fixed $c > 0$), we get $\sum' \sqrt{e_i} = O(D_k^{3/14})$. Inserting this into~\eqref{eq:thm2} with $M = k$ yields $Z(k) \ll (u_k + D_k^{3/14})^2 E_k \ll D_k^{3/7} E_k$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\clearpage
\begin{thebibliography}{GMPS}
\raggedright

\bibitem[ADK]{ADK}
D.~Abramovich, J.~Denef, and K.~Karu, \emph{Weak toroidalization over non-closed fields}, Manuscripta Math.\ \textbf{142} (2013), 257--271, \href{https://arxiv.org/abs/1010.6171}{arXiv:1010.6171}

\bibitem[AVA]{AVA}
D.~Abramovich and A.~V\'arilly-Alvarado, \emph{Campana points, Vojta's conjecture, and level structures on semistable abelian varieties}, J.~Th\'eor.\ Nombres Bordeaux \textbf{30} (2018), no.~2, 525--532, \href{https://jtnb.centre-mersenne.org/article/JTNB_2018__30_2_525_0.pdf}{jtnb.centre-mersenne.org}

\bibitem[ASD]{ASD}
D.~Aggarwal and N.~Stephens-Davidowitz, \emph{An improved constant in Banaszczyk's transference theorem}, preprint (2019), \href{https://arxiv.org/abs/1907.09020}{arXiv:1907.09020}

\bibitem[AZ]{AZ}
F.~Amoroso and U.~Zannier, \emph{A relative Dobrowolski lower bound over abelian extensions}, Ann.\ Scuola Norm.\ Sup.\ Pisa Cl.\ Sci.~(4) \textbf{29} (2000), no.~3, 711--727.

\bibitem[Brox]{Brox}
J.~Brox, \emph{Notes on absolute shtukas and varying-field uniform transport} (notes 50, 51, 55, 62, 79a), online research notes, \href{https://github.com/JoseBrox/Absolute-shtukas-reverse-engineering}{github.com/JoseBrox/Absolute-shtukas-reverse-engineering}

\bibitem[CP]{CP}
F.~Campana and M.~P\u{a}un, \emph{Foliations with positive slopes and birational stability of orbifold cotangent bundles}, Publ.\ Math.\ Inst.\ Hautes \'Etudes Sci.\ \textbf{129} (2019), 1--49, \href{https://doi.org/10.1007/s10240-019-00105-w}{doi:10.1007/s10240-019-00105-w}

\bibitem[DG]{DG}
H.~Darmon and A.~Granville, \emph{On the equations $z^m = F(x,y)$ and $Ax^p + By^q = Cz^r$}, Bull.\ London Math.\ Soc.\ \textbf{27} (1995), no.~6, 513--543, \href{https://doi.org/10.1112/blms/27.6.513}{doi:10.1112/blms/27.6.513}

\bibitem[Gr]{Gr}
A.~Granville, \emph{A sum formula for finite subspaces in function fields and extensions of the $abc$-conjecture}, preprint (November 2026), \href{https://arxiv.org/abs/2611.39170}{arXiv:2611.39170v1}

\bibitem[GKP]{GKP}
D.~Greb, S.~Kebekus, and T.~Peternell, \emph{Movable curves and semistable sheaves}, Int.\ Math.\ Res.\ Not.\ IMRN \textbf{2016} (2016), no.~2, 536--570, \href{https://doi.org/10.1093/imrn/rnv126}{doi:10.1093/imrn/rnv126}

\bibitem[GMPS]{GMPS}
S.~Guest, J.~Morris, C.~E.~Praeger, and P.~Spiga, \emph{On the maximum orders of elements of finite almost simple groups and primitive permutation groups}, Trans.\ Amer.\ Math.\ Soc.\ \textbf{367} (2015), no.~11, 7665--7694, \href{https://arxiv.org/abs/1301.5166}{arXiv:1301.5166}

\bibitem[GMP]{GMP}
R.~M.~Guralnick, A.~Mar\'oti, and L.~Pyber, \emph{Normalizers of primitive permutation groups}, Adv.\ Math.\ \textbf{310} (2017), 1017--1063, \href{https://www.renyi.hu/~maroti/pyber19.pdf}{renyi.hu/\textasciitilde maroti/pyber19.pdf}

\bibitem[ACH]{ACH}
OpenAI, \emph{Adelic comparison for tensors and Hodge filtrations}, preprint (December 11, 2026), \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Adelic-comparison-for-tensors-and-Hodge-filtrations-December-11-2026/paper.pdf}{github.com/openai/math}

\bibitem[W]{W}
OpenAI, \emph{The $abc$ conjecture}, preprint (December 11, 2026), \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/The-abc-conjecture-December-11-2026/paper.pdf}{github.com/openai/math}

\bibitem[V]{V}
OpenAI, \emph{Vojta's conjecture and strong Bombieri--Lang}, preprint (December 11, 2026), \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Vojtas-conjecture-and-strong-Bombieri-Lang-December-11-2026/paper.pdf}{github.com/openai/math}

\bibitem[RV]{RV}
M.~Ru and P.~Vojta, \emph{A birational Nevanlinna constant and its consequences}, Amer.\ J.\ Math.\ \textbf{142} (2020), no.~3, 957--991, \href{https://arxiv.org/abs/1608.05382}{arXiv:1608.05382}

\bibitem[Tu]{Tu}
A.~Turchet, \emph{Consequences of Vojta's conjecture}, online notes, \href{https://amosturchet.github.io/0812-consequences/}{amosturchet.github.io/0812-consequences}

\bibitem[Vo87]{Vo87}
P.~Vojta, \emph{Diophantine Approximations and Value Distribution Theory}, Lecture Notes in Mathematics 1239, Springer-Verlag, Berlin, 1987.

\bibitem[Vou]{Vou}
P.~Voutier, \emph{An effective lower bound for the height of algebraic numbers}, Acta Arith.\ \textbf{74} (1996), no.~1, 81--95, \href{https://doi.org/10.4064/aa-74-1-81-95}{doi:10.4064/aa-74-1-81-95}

\bibitem[WP]{WP}
P.~Wu and Q.~Peng, \emph{High-Dimensional Orbifold Campana--Vojta Inequalities, Strong Orbifold Bombieri--Lang, and Exact Computability of the Intrinsic Exceptional Locus}, preprint v1.1.0 (December 13, 2026), \href{https://zenodo.org/records/25154105}{Zenodo:25154105}

\end{thebibliography}
\end{document}